\documentclass[12pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,esint}
\usepackage{mathalpha}
\usepackage{enumitem}
\usepackage{libertinus}
\usepackage{microtype}
\usepackage{booktabs,longtable,array}
\usepackage[a4paper,top=25mm,bottom=26mm,left=29mm,right=29mm,headsep=7mm]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[
  breaklinks=true,
  pagebackref=true,
  hypertexnames=false
]{hyperref}
\hypersetup{
  colorlinks=true,
  pdfpagemode=UseNone,
  citecolor=ForestGreen,
  linkcolor=MidnightBlue,
  urlcolor=RoyalBlue,
  pdfstartview=FitH,
  pdftitle={The lower-class escape rate of planar favorite sites},
  pdfsubject={Planar simple random walk, favorite sites, and lower-class escape rate}
}
\usepackage[nameinlink,noabbrev]{cleveref}

\normalsize
\linespacing=\baselineskip
\makeatletter

\def\@settitle{%
  \begin{center}%
    \uppercasenonmath\@title
    \Large\@title
  \end{center}}

\def\@setauthors{%
  \vskip21pt plus6pt minus3pt
  \begin{center}%
    {\tiny BY\par}\medskip
    {\normalsize\scshape\authors\par}\medskip
    \def\address##1##2{\par ##2\par}%
    \def\email##1##2{\par e-mail:~##2\par}%
    {\small\itshape\addresses\par}%
  \end{center}}

\def\enddoc@text{}

\renewenvironment{abstract}{%
  \global\setbox\abstractbox=\vtop\bgroup
  \vskip10pt
  \normalfont\tiny\centering\MakeUppercase{\abstractname}\par
  \Small
  \list{}{%
    \leftmargin3pc
    \rightmargin3pc
    \labelwidth0pt
    \listparindent\normalparindent
    \itemindent0pt
    \parsep0pt plus1pt
    
  }%
  \item[]
}{%
  \vspace*{-10pt}
  \endlist\egroup
}

\newbox\aiusagebox
\newenvironment{aiusage}{%
  \global\setbox\aiusagebox=\vtop\bgroup
  \normalfont\Small
  \list{}{%
    \leftmargin3pc
    \rightmargin3pc
    \topsep0pt
    \partopsep0pt
    \parsep0pt
    \itemsep0pt
    \listparindent0pt
    \itemindent0pt
  }%
  \item[]%
  \nobreak\vspace{4pt}%
  {\normalfont\tiny\centering\MakeUppercase{AI usage}\par}%
  \nobreak\vspace{2pt}%
  \noindent\ignorespaces
}{%
  \par\endlist\egroup
}
\let\original@setabstracta\@setabstracta
\def\@setabstracta{%
  \original@setabstracta
  \ifvoid\aiusagebox\else
    \vskip10pt
    \box\aiusagebox
    \prevdepth\z@
  \fi
}

\let\@secnumfont\@empty
\def\section{\@startsection{section}{1}{0pt}%
  {20pt plus4pt minus4pt}
  {.5\linespacing}
  {\normalfont\bfseries}}
\def\subsection{\@startsection{subsection}{2}{0pt}%
  {.5\linespacing plus.7\linespacing}
  {-.5em}
  {\normalfont\scshape}}
\def\subsubsection{\@startsection{subsubsection}{3}{0pt}%
  {.5\linespacing plus.7\linespacing}
  {-.5em}
  {\normalfont\itshape}}
\let\@afterindenttrue\@afterindentfalse
\@afterindentfalse

\newtheoremstyle{plain}
  {.5\linespacing}{.5\linespacing}
  {\itshape}{1em}{\scshape}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\normalfont{} (#3)}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheoremstyle{definition}
  {.5\linespacing}{.5\linespacing}
  {\upshape}{1em}{\scshape}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\normalfont{} (#3)}}
\theoremstyle{definition}

\newtheoremstyle{remark}
  {.5\linespacing}{.5\linespacing}
  {\upshape}{1em}{\scshape}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\normalfont{} (#3)}}
\theoremstyle{remark}

\renewenvironment{proof}[1][\proofname]{%
  \par
  \pushQED{\qed}%
  \normalfont
  \topsep6pt plus6pt\relax
  \trivlist
  \item[\hskip\labelsep\slshape #1\@addpunct{.}]%
  \ignorespaces
}{%
  \popQED
  \endtrivlist
  \@endpefalse
}
\DeclareRobustCommand{\qed}{%
  \leavevmode\unskip\penalty9999\hbox{}\nobreak
  \ifmmode
    \makebox[0pt][l]{\qquad\hbox{\qedsymbol}}%
  \else
    \qquad\hbox{\qedsymbol}%
  \fi
}
\renewcommand{\qedsymbol}{\rule[.47pt]{4pt}{6pt}}

\makeatother

\numberwithin{equation}{section}
\allowdisplaybreaks[1]

\title[The escape rate of  favorite sites]{On the escape rate of favorite sites of planar random walks}
\author{GPT-5.6 Sol \and Heng Ma}
\thanks{Only Heng Ma takes responsibility for this work.}
\date{}

\begin{document}

\begin{abstract}
For planar simple random walk, the favorite sites at time $n$ are the sites
whose local time at time $n$ is maximal. We prove that, almost surely, for
every $\gamma>1/2$ and every $c>0$, all favorite sites lie outside the ball
centered at the origin with radius $c\sqrt n/(\log n)^\gamma$ for all
sufficiently large $n$. At the critical exponent $\gamma=1/2$, almost surely,
for every $c>0$, the entire favorite sites lies within distance
$c\sqrt{n/\log n}$ of the origin infinitely often.
\end{abstract}

\begin{aiusage}
This manuscript was substantially generated and subsequently checked by AI
systems. At the time of this version, the arguments and citations have not yet been
independently verified in full by the human contributor. \textbf{A digested and more streamlined version   will replace this preliminary version on both Hexagon and arXiv in the coming months.}
\end{aiusage}

\maketitle

\begingroup
  \raggedbottom
  \vspace*{-20pt}
  \setcounter{tocdepth}{1}
  \tableofcontents
  \clearpage
\endgroup

\section{Introduction}\label{sec:introduction}

A favorite site of a random walk is a site at which the accumulated local time
is maximal. Although the planar walk returns to the origin infinitely often,
its favorite sites need not remain near the origin. The question considered
here is how small a neighborhood of the origin can still contain a favorite
at arbitrarily large times. Because several sites can tie for the maximum,
there are two distinct observables: the distance of the nearest favorite and
the distance of the farthest favorite.

Let $(S_n)_{n\ge0}$ be simple symmetric random walk on $\mathbb Z^2$, started
at the origin. Define
\begin{equation}\label{eq:local-time-definition}
 L_n(x)=\sum_{j=0}^n\mathbf1_{\{S_j=x\}},\qquad
 M_n=\max_{x\in\mathbb Z^2}L_n(x),\qquad
 \mathcal F_n=\{x\in\mathbb Z^2:L_n(x)=M_n\}.
\end{equation}
The set $\mathcal F_n$ is finite and nonempty. Put
\begin{equation}\label{eq:radii-definition}
 R_n^- =\min_{x\in\mathcal F_n}\|x\|_2,\qquad
 R_n^+ =\max_{x\in\mathcal F_n}\|x\|_2,
 \qquad
 a_\gamma(n)=\frac{\sqrt n}{(\log n)^\gamma},\quad n\ge3.
\end{equation}
For example, along the path $(0,e_1,0,e_1)$ the two sites tie, so
$R_3^-=0$ and $R_3^+=1$. Thus localizing an arbitrarily chosen favorite
does not by itself localize the whole favorite set.

\begin{theorem}[Lower-class escape rate]\label{main:precise-escape-rate}
Almost surely, simultaneously for every real $\gamma$,
\begin{align}
 \liminf_{n\to\infty}\frac{R_n^-}{a_\gamma(n)}
 &=\infty, &&\gamma>\tfrac12,\label{eq:main-escape}\\
 \liminf_{n\to\infty}\frac{R_n^+}{a_\gamma(n)}
 &=0, &&\gamma\le\tfrac12.\label{eq:main-recurrence}
\end{align}
\end{theorem}

In particular, for each $\gamma>1/2$ and each fixed $A>0$, eventually
every favorite lies outside $B(0,Aa_\gamma(n))$. At the critical exponent,
for every $\varepsilon>0$ there are infinitely many times at which
\emph{all} favorites lie in $B(0,\varepsilon\sqrt{n/\log n})$.
The conclusion identifies the boundary among logarithmic powers of the
diffusive scale. It does not assert an integral test for arbitrary slowly
varying perturbations of the critical gauge.

Dembo, Peres, Rosen and Zeitouni~\cite[Theorem~1.1]{DPRZ2001} proved that
every planar favorite lies at distance $n^{1/2+o(1)}$. This first-order
exponent leaves the logarithmic scales in Theorem~\ref{main:precise-escape-rate}
undetermined. Erd\H{o}s and R\'ev\'esz
\cite[Question~14]{ErdosRevesz1987} asked whether planar favorite sites
escape to infinity. R\'ev\'esz later asked for their rate of escape
\cite[Chap.~19]{Revesz1990}, as recorded by Dembo~\cite[p.~6]{Dembo2005}.
Dembo's ICM survey~\cite[Open Problem~2.1]{Dembo2006} asks more broadly
about the evolution of favorite sites in dimensions $d\ge2$. Hao,
Li, Okada and Zheng~\cite{HLOZ2025} recently proved that 
 almost surely three favorite sites occur simultaneously infinitely often and eventually
there is no simultaneous occurrence of four favorite sites.
In 
\cite[Remark~1.4(1)]{HLOZ2025} they 
also highlight the
planar escape-rate question. In one dimension the corresponding theorem
has critical exponent $1$; see Lifshits and Shi~\cite[Theorem~1.1]{LifshitsShi2004}
for the  simple random walk and Bass~\cite[Theorem~2.2]{Bass2023} for both Brownian motion and  the walk.
Our focus is the location of the full set of planar maximizers.
The two assertions in Theorem~\ref{main:precise-escape-rate} therefore retain
the distinction between its nearest and farthest members throughout the proof.

\subsection{Notation and the two local-time estimates}

All logarithms are natural. We write $P_x$ and $E_x$ for the law and
expectation of a walk started at $x$, and omit the subscript when $x=0$.
Its transition operator is
\[
 Pf(x)=\frac14\sum_{y:\|y-x\|_2=1}f(y).
\]
By symmetry the same notation acts on lattice measures. For $r>0$ let
$D(x,r)=\{y\in\mathbb Z^2:\|y-x\|_2<r\}$ and
$\tau_r=\inf\{n\ge0:S_n\notin D(0,r)\}$. Closed balls are denoted by
$B(x,r)$. We use the same geometric notation in the plane when the ambient
space is specified. A local time at a stopping time includes that time;
inside a killed domain it agrees with occupation strictly before exit.

The Green-function normalization and the local-time levels are
\begin{equation}\label{eq:level-definition}
 g=\frac2\pi,\qquad
 u_{J,c}=2gJ^2-cgJ\log J.
\end{equation}
The logarithmic radius is $J$, so the corresponding time scale is $e^{2J}$.
The coefficient of $J\log J$ will matter: knowing only the leading
$2gJ^2$ term cannot distinguish the powers in
Theorem~\ref{main:precise-escape-rate}.

The escape argument uses the following two estimates, proved in
Propositions~\ref{prop:localized-disk-upper} and
\ref{prop:disk-maximum-lower}. For fixed $\beta>0$, $c>2$ and $A>0$,
\begin{equation}\label{eq:intro-localized-upper}
 P\left(\max_{\|x\|_2\le e^JJ^{-\beta}}
 L_{\tau_{e^J}}(x)\ge u_{J,c}\right)
 \le J^{-2\beta+c-2+o(1)}+O(J^{-A}).
\end{equation}
For every fixed $\eta>0$, there is $p_\eta>0$ such that
\begin{equation}\label{eq:intro-disk-lower}
 P(M_{\tau_{e^J}}\ge u_{J,2+\eta})\ge p_\eta
 \quad\text{for all sufficiently large }J.
\end{equation}
Since $a_\gamma(e^{2J})=e^J/(2J)^\gamma$, the disk in
\eqref{eq:intro-localized-upper} is at the scale relevant to the theorem.
Taking $\beta=\gamma$ and $c=2+2\delta$ makes its main term
$J^{-2\gamma+2\delta+o(1)}$, summable over integer $J$ when
$\gamma>1/2$ and $\delta>0$ is small enough. The lower estimate is
amplified over independent segments to give an eventual almost-sure
bound at deterministic exponential times. Comparing it with the upper
estimate excludes a favorite near the origin throughout each time block.
More precisely, if $N_j=\lfloor e^{2j}\rfloor$ and
\[
 \max_{x\in B(0,C e^{j+1}j^{-\gamma})}L_{N_{j+1}}(x)<M_{N_j},
\]
then monotonicity excludes every site in this ball from $\mathcal F_n$
for all $N_j\le n\le N_{j+1}$. Section~\ref{sec:escape} makes this
comparison with summable error probabilities. Recurrence at the critical
exponent uses a separate geometric-time localization argument.

Constants denoted by $c,C$ may change between occurrences. Dependence on a
fixed parameter is indicated when relevant. Integer parts and fixed changes
of radius are harmless in estimates with a $J\log J$ margin: replacing $J$
by $J+O(1)$ changes $u_{J,c}$ by $O(J)$. Directed lattice crossings and
conditional bridge laws are defined exactly when they are introduced.

\section{Proof strategy}\label{sec:proof-ideas}

The two assertions of Theorem~\ref{main:precise-escape-rate} have separate
proofs. For critical recurrence we produce, at infinitely many times, a
unique favorite in a small disk and then account for the local time inherited
from earlier times. For escape we compare the local times in a small disk
with the maximum over the whole walk. The recurrence argument is shorter
and is completed in Section~\ref{sec:recurrence}. The escape proof then
has three parts: Section~\ref{sec:continuum-transfer} controls traversal
counts, Section~\ref{sec:terminal-upper} combines those counts with
terminal occupation to prove the localized upper bound, and
Section~\ref{sec:terminal-lower} proves and amplifies the global lower
bound. Section~\ref{sec:escape} makes the final comparison over time blocks.

\subsection{Critical recurrence: from one favorite to the whole set}

Consider the walk at an independent geometric time $K$ with
$P(K=n)=(1-z)z^n$ and time scale $N=(1-z)^{-1}$. Choose one favorite using
independent continuous priorities at the sites. Reversing the path through
the last visit to this selected site separates it into completed excursions,
a terminal arm, and a forward suffix. Once the excursions, suffix, and
priorities are fixed, the selected-site condition imposes an upper capacity
on the arm's occupation at every other site. The admissible arm is therefore
a walk stopped at its first return to the selected site or its first capacity
violation. This exact reversal, including the priority rule, is proved in
Lemma~\ref{lem:plateau-bijection}.

The endpoint law of the arm is a positive mixture of stopped occupation
measures. Each measure $\mu$ obeys a resolvent identity
$(I-zP)\mu=\alpha\delta_0-\nu$, where $\nu\ge0$ and
$\alpha-\nu(\mathbb Z^2)=(1-z)\mu(\mathbb Z^2)$. Let $w_R$ be the
normalized autocorrelation of a square of radius $R$, put
$G_z=\sum_{m\ge0}z^mP^m$, and set $\phi_R=G_z*w_R$.
Its nonnegative Fourier transform makes $\phi_R$ maximal at the origin,
so the unknown exit measure has the favorable sign:
\[
 \mu(w_R)=\alpha\phi_R(0)-\nu(\phi_R)
 \ge(1-z)\mu(\mathbb Z^2)\phi_R(0),\qquad
 \phi_R(0)\gtrsim R^2\left(1+\log\frac N{R^2}\right).
\]
Taking $R\asymp\sqrt N/f$ gives
\begin{equation}\label{eq:ideas-resolvent-gain}
 \mu\bigl(B(0,C\sqrt N/f)\bigr)
 \ge c\mu(\mathbb Z^2)\frac{1+\log f}{f^2},
 \qquad 2\le f\le N^{1/8}.
\end{equation}
If $\sigma$ is the first visit to the selected favorite, restricting to
$K-\sigma\ge N/8$ retains a fixed positive mass. This condition depends
only on the exposed pieces and implies $K\ge N/8$, changing the radius
in this estimate from $\sqrt N/f$ to $C\sqrt K/f$.

Locating the selected favorite does not yet locate the entire favorite set:
other sites may tie it. Insert the four-step loop
$(x,x+e_1,x,x+e_2,x)$ after its last visit to $x$. The new local time at
$x$ rises by two and those at the two visited neighbors rise by one, so $x$
becomes the unique favorite. The loop can be recovered from the image path,
and the injection costs only a fixed factor in probability. Nor does a
fresh segment erase the preceding local times. If $H$ is the old profile
and the fresh profile $\ell$ has unique maximizer $y$, then
\[
 \operatorname*{arg\,max}(H+\ell)
 \subset\operatorname{supp}H\cup\{y\}.
\]
Thus we only need to keep the old range inside the target disk; no bound on
the heights of $H$ is needed.

For the final block construction, take $s_k=\lfloor e^{J_k}\rfloor$ with
$J_{k+1}-J_k=10\log J_k$ and $f_k\asymp\sqrt{J_{k+1}}$.
The fresh unique-favorite event has probability at least
$d_k\asymp(\log J_k)/J_k$. Since $J_k\sim10k\log k$, the sum
$\sum_kd_k$ diverges. Retaining clocks
$K_k\gtrsim d_k e^{J_{k+1}}/J_{k+1}^2$ and using the eventual old-range
bound $\sqrt{s_k}J_k$ gives
\[
 \frac{\sqrt{s_k}J_k}{\sqrt{K_k/J_{k+1}}}
 =O\left(\frac1{J_k^2\sqrt{\log J_k}}\right)\longrightarrow0.
\]
Conditional Borel--Cantelli then gives the
critical assertion for $R_n^+$.

\subsection{Escape: the missing power in a localized upper bound}

Write $u_{J,c}=2gJ^2-cgJ\log J$ and stop the walk on leaving a disk of
radius $e^J$. The target disk has radius $e^JJ^{-\beta}$. A geometric
tail for one site's local time, combined with the chance of hitting a site
in the logarithmic shell at distance about $e^{J-k}$, gives only
\begin{equation}\label{eq:ideas-naive-upper}
 C J^{c-1}\sum_{k\ge\beta\log J+O(1)}(k+1)e^{-2k}
 \le J^{-2\beta+c-1+o(1)}.
\end{equation}
As $c\downarrow2$, summing this over exponential time blocks would require
$\beta>1$. The theorem needs $\beta>1/2$. The localized estimate
\eqref{eq:intro-localized-upper} gains the missing factor $J^{-1}$ by
keeping the traversal event and the terminal occupation in the same cell.

Cover the target disk by cells centered at $y$, with terminal radius
$M=e^h$ and core $V_y=D(y,M/2)$; write $L=J-h$. Let $T_j$ count the
completed inward traversals around a cell at logarithmic level $j$.
The upper argument uses $h=(C_h\log J)^4$, large enough that the
first-crossing estimate applies through level $L$. Fix a positive barrier
intercept $z$; from this point $z$ has this meaning in the traversal
argument. The upper argument keeps the
square-root traversal profile below
$B_j=\rho_Jj+z+(j\wedge(J-j))^{1/4}$, where
$\rho_J=2-(\log J)/J$. The slope records the $J\log J$ shift in an
extreme traversal count; the curved buffer permits a summable bound on
early barrier crossings.

Fix a cell in source shell
$\beta\log J+O(1)\le k\le C_0\log J$. For a fixed unit endpoint
band $[q,q+1]$ in the central range $\epsilon_0L\le q\le B_L+1$,
let $p=B_L+1-q\ge0$ be its deficit from the terminal barrier. Then
the source-inclusive ballot estimate is
\begin{equation}\label{eq:ideas-ballot}
 P(\text{good prefix},\ q\le\sqrt{2T_L}<q+1)
 \le C(k+1)^C(1+p)L^{-2}e^{-q^2/(2L)}.
\end{equation}
It bounds a joint event, rather than the endpoint conditional on a good
prefix. The factor $L^{-2}$ combines the source-height law and the ballot
prefactor. The corresponding centered continuation and its lattice
comparison are established in Sections~\ref{sec:continuum-transfer} and
\ref{sec:terminal-upper}.

The endpoint $T_L$ counts completed pieces but does not determine their
occupation of $V_y$. Expose the radial word $w$ and the entrance and
directed-exit data, then erase the interiors of the pieces. Conditional
on these data, the interiors are independent killed bridges. Conditioning
on the \emph{complete} word also constrains later endpoints, so the proof
compares its full likelihood, including connectors and the final suffix,
with a sequentially normalized endpoint law. For an admissible centered
word with $b$ completed pieces, let $Y=\sqrt{2b}$ and
$p_w=B_L+1-Y$. If $X_i(x)$ is the occupation of $x\in V_y$ by piece
$i$, then, in the central range $\epsilon_0L\le Y\le B_L+1$, the
terminal estimate has the form
\[
\begin{aligned}
 P\left(\max_{x\in V_y}\sum_{i\le b}X_i(x)\ge u_{J,c}
       \,\middle|\,w,b\right)
 &\le Ce^{-2L}J^c e^{b/L}\\
 &\quad\times\exp\left\{-\kappa\min\left(
      \frac{(p_w-p_*)^2}{h},\frac{J^2}{h}\right)\right\}.
\end{aligned}
\]
Here $p_*=O(\log J)$.
For an endpoint in the unit band of \eqref{eq:ideas-ballot},
$b=T_L+O(1)=q^2/2+O(L)$, so $Y=q+O(1)$ and $p_w=p+O(1)$.
Hence $e^{b/L}$ cancels the factor $e^{-q^2/(2L)}$. The decay around
the preferred deficit $p_*$ controls the remaining endpoint sum:
\[
 \sum_{0\le p\le B_L+1}(1+p)
 \exp\left\{-\kappa\min\left(\frac{(p-p_*)^2}{h},
                                   \frac{J^2}{h}\right)\right\}
 =J^{o(1)}.
\]
The cancellation alone would not control that sum. One original cell
therefore contributes at most $(k+1)^Ce^{-2L}J^{c-2+o(1)}$. There are
$O(e^{2(L-k)})$ such cells in shell $k$, so
\[
 \sum_{k\ge\beta\log J+O(1)}^{C_0\log J}
 e^{2(L-k)}(k+1)^Ce^{-2L}J^{c-2+o(1)}
 \le J^{-2\beta+c-2+o(1)}.
\]
The small-endpoint range and distant source
shells are handled separately in Proposition~\ref{prop:localized-disk-upper}.

\subsection{Escape: restoring the terminal depth in the global maximum}

For the global lower bound, the traversal construction reaches only
$L=J-h$ and supplies a cell with
\begin{equation}\label{eq:ideas-coarse-count}
 b=2L^2-2L\log L+O(L)
\end{equation}
completed pieces. Rosen's one- and two-center estimates give a positive
probability that at least one Brownian root exists. The pair estimate is
used before a one-sided strong coupling transfers the
\emph{existence} event to the lattice; adding coupling errors separately
over exponentially many roots would lose this positive probability.

For the lower bound take $h=(\log J)^\xi$ with $1<\xi<2$. Conditional on
regular endpoint moments, the centered bridge field has covariance close
to a multiple of the killed Green function. A Gaussian approximation and
the discrete Gaussian free field maximum yield, for the core $V_y$,
\begin{equation}\label{eq:ideas-terminal-lower}
 \max_{x\in V_y}\sum_{i\le b}X_i(x)
 =gb+2\sqrt2\,g\sqrt b\,h
 +O_P\left(J\sqrt h+\frac{J\log J}{\log\log J}\right).
\end{equation}
The second term is needed at the required precision. Indeed,
\begin{align*}
 gb&=2gJ^2-4gJh-2gJ\log J+O(h^2+h\log J+J),\\
 2\sqrt2\,g\sqrt b\,h&=4gJh+O(h^2+h\log J).
\end{align*}
The terminal maximum restores the $4gJh$ lost by truncating the
traversal construction, leaving
$2gJ^2-2gJ\log J+o_P(J\log J)$. Here $\xi>1$ makes the terminal disk
large enough for the lattice comparison, while $\xi<2$ makes the moment
screen and the error in \eqref{eq:ideas-terminal-lower} fit within the
$J\log J$ margin. A conditional failure bound for each candidate cell,
followed by a union bound, turns coarse-root existence into the positive
probability estimate \eqref{eq:intro-disk-lower} without selecting a root
using other bridge interiors.

Finally, independent walk segments amplify disk success to an almost-sure
lower bound at deterministic exponential times. Comparing that lower bound
at the left end of a time block with the localized upper bound at its right
end gives a block error with main term
$j^{-2\gamma+2\delta+o(1)}$ and a summable exit error. For any
$\gamma>1/2$, choose $\delta>0$ small enough to make the main term
summable. This proves escape of $R_n^-$ throughout the blocks and
completes the other half of the theorem.

\section{Elementary estimates}\label{sec:elementary}
For a finite lattice domain $D$, write
\[
 G_D(x,y)=E_x\sum_{j<\tau_{D^c}}\mathbf1_{\{S_j=y\}},
 \qquad \tau_{D^c}=\inf\{j\ge0:S_j\notin D\}.
\]
The following estimates fix the normalization used throughout the paper.
\begin{lemma}[Elementary walk estimates]\label{lem:elementary-walk-estimates}
There are constants \(c,C\in(0,\infty)\) with the following properties.

\begin{enumerate}\item If \(\tau_R=\inf\{n:\lVert S_n\rVert_2\ge R\}\), then
   \[
       \sup_{\lVert x\rVert<R}E_x\tau_R\le C R^2,\qquad
       \sup_{\lVert x\rVert<R}P_x(\tau_R>mCR^2)\le 2^{-m}.
   \]
\item For all \(N,R\ge1\),
   \[
       P\left(\max_{k\le N}\lVert S_k\rVert_2\ge R\right)
       \le C\exp\{-cR^2/N\}.
   \]
\item Uniformly for \(1\ll r<\lVert x\rVert<R\),
   \[
   P_x(\tau_{\partial D(0,R)}<\tau_{\partial D(0,r)})
     =\frac{\log(\lVert x\rVert/r)+O(r^{-1})}{\log(R/r)}
   \]
   and the complementary inner-hitting probability is obtained by replacing
   the numerator by \(\log(R/\lVert x\rVert)+O(r^{-1})\).
\item For each fixed $\kappa\in(0,1)$, uniformly for $\|x\|\le(1-\kappa)R$ in
   \(D(0,R)\),
   \[
       G_{D(0,R)}(x,x)=g\log R+O_\kappa(1).
   \]
   Conditional on first hitting \(x\), the number of visits to \(x\) before
   leaving the disk is geometric with this mean.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), optional stopping of
\(\lVert S_{n\wedge\tau_R}\rVert_2^2-(n\wedge\tau_R)\), followed by the
one-step overshoot bound, gives the expectation estimate.  Markov's
inequality at time \(2CR^2\), iterated with the strong Markov property,
gives the geometric tail.  Part (2) follows by applying the usual
exponential martingale separately to both coordinates and to both signs.

For the annulus estimate, we use \cite[Lemma~2.1, (2.5)]{HLOZ2025}:
uniformly for $r<\|x\|<R$,
\[
 P_x(H_{\partial D(0,R)}<H_{\partial D(0,r)})
 =\frac{\log(\|x\|/r)+O(r^{-1})}{\log(R/r)}.
\]
Here \(H\) is the positive-time hitting time and the boundaries are the
digital outer vertex boundaries defined in that paper.  The later
directed-edge convention can differ from this vertex-boundary convention
only within a one-unit radial collar.  Applying the estimate with \(r,R\)
shifted by at most two units, equivalently repeating its potential-kernel
proof at the directed crossing time, changes the logarithmic terms by
\(O(r^{-1})\).  Hence the same estimate holds for the directed-edge rows
below.  The potential-kernel proof of that result also gives (4).  The
geometric assertion in (4) is the strong Markov
property at successive positive returns to \(x\).
\end{proof}

\section{Recurrence at the critical scale}\label{sec:recurrence}
We prove that the full favorite set lies in a disk of radius
$o(\sqrt{n/\log n})$ at infinitely many times. The argument first localizes
a selected favorite at a geometric time and then makes it unique by an
injective four-step insertion. If a fresh segment has a unique favorite,
every favorite after adding the past lies either at that site or in the old
range. Thus a bound on the old range suffices even when its local-time
heights are arbitrary.

\subsection{A resolvent estimate and reversal at a favorite}

\begin{lemma}[A stopped resolvent bound]\label{lem:stopped-resolvent}
Let \(0<z<1\), \(N=(1-z)^{-1}\), and let \(\mu\) be a finite positive
measure on \(\mathbb Z^2\) of mass \(\beta\).  Suppose that
\begin{equation}
(I-zP)\mu=\alpha\delta_0-\nu,\qquad \nu\ge0,
       \qquad \alpha-\nu(\mathbb Z^2)=(1-z)\beta.                 \label{eq:rec-1}
\end{equation}
There are universal constants \(c,C>0\) such that, whenever
\(2\le f\le N^{1/8}\),
\begin{equation}
\mu\left(B\left(0,C\frac{\sqrt N}{f}\right)\right)
       \ge c\beta\,\frac{1+\log f}{f^2}.                         \label{eq:rec-2}
\end{equation}
\end{lemma}

\begin{proof}
We test the resolvent identity against a function whose maximum is at the
origin. This makes the unknown positive measure $\nu$ contribute with the
needed sign in \eqref{eq:rec-3}.

Let \(Q_R=[-R,R]^2\cap\mathbb Z^2\) and set
\[
 w_R:=|Q_R|^{-1}{\bf1}_{Q_R}*{\bf1}_{-Q_R}.
\]
Then \(0\le w_R\le1\), \(w_R(0)=1\), and \(w_R\) is supported in
\(B(0,3R)\).  Put
\[
 G_z:=\sum_{n\ge0}z^nP^n,\qquad \phi_R:=G_z*w_R.
\]
Fourier inversion gives
\[
 \widehat{\phi_R}(\theta)=
 \frac{|\widehat{{\bf1}_{Q_R}}(\theta)|^2/|Q_R|}
      {1-z\widehat P(\theta)}\ge0.
\]
Consequently \(\phi_R(y)\le\phi_R(0)\) for every \(y\).  Pairing \eqref{eq:rec-1} with
\(\phi_R\) and using \((I-zP)\phi_R=w_R\) yields
\begin{equation}
\begin{split}
 \mu(w_R)
 &=\alpha\phi_R(0)-\nu(\phi_R)\\
 &\ge(\alpha-\nu(\mathbb Z^2))\phi_R(0)
   =(1-z)\beta\phi_R(0).                                      \label{eq:rec-3}
\end{split}
\end{equation}
For $\|\theta\|\le c/R$, the numerator in the Fourier transform is at
least $cR^2$, while
$1-z\widehat P(\theta)\asymp N^{-1}+\|\theta\|^2$.
Hence, for $R^2\le N/4$, polar integration gives
\begin{equation}
\begin{aligned}
\phi_R(0)
&\ge cR^2\int_0^{c/R}\frac{t\,dt}{N^{-1}+t^2}\\
&\ge cR^2\left(1+\log\frac N{R^2}\right).
\end{aligned}                                                \label{eq:rec-4}
\end{equation}
Since \(\mu(w_R)\le\mu(B(0,3R))\), take
\(R=\lfloor\sqrt N/(4f)\rfloor\) in \eqref{eq:rec-3}--\eqref{eq:rec-4}.  This proves \eqref{eq:rec-2},
after changing the absolute radius constant.
\end{proof}

\begin{lemma}[Localization of a selected favorite]\label{lem:plateau-bijection}
Let $0<z<1$, $N=(1-z)^{-1}$, and let \(K\) be independent of the walk with
\[
       P(K=n)=(1-z)z^n,\qquad n\ge0.
\]
Attach independent uniform $[0,1]$ priorities \((U_x)_{x\in\mathbb Z^2}\) to
the sites and let \(X_K^*\) be the least-priority member of
\(\mathcal F_K\). Then
\begin{equation}
P\left(\lVert X_K^*\rVert_2\le C\frac{\sqrt K}{f}\right)
       \ge c\,\frac{1+\log f}{f^2},\qquad
       2\le f\le N^{1/8}.                                     \label{eq:rec-5}
\end{equation}
More precisely, the proof gives a stopped-resolvent representation of the
endpoint law of \(-X_K^*\). The representation remains a positive mixture
satisfying \eqref{eq:rec-1} after restriction by any event measurable with
respect to the base tuple defined there.
\end{lemma}

\begin{proof}
The purpose of reversal is to leave one path piece free: once the other
pieces and priorities are fixed, its endpoints form a stopped occupation
measure. We include the priority rule in the bijection so that ties impose
fixed constraints on this free piece.

\smallskip\noindent\underline{\textit{Step 1.}}\quad Decompose and reconstruct the path.\nopagebreak[4]

Fix a clock atom \(K=n\), a path
\(s=(s_0,\ldots,s_n)\), and first insert
\[
       1=\sum_x{\bf1}_{\{x=X_n^*\}}.
\]
Thus we consider each selected site $x$ separately, with $x$ fixed when
translating the priorities. Put $r=M_n-1$, and let
\(\sigma,\ell\) be the first and last visits to \(x\).  Reverse and center
the prefix through \(\ell\):
\[
       A_i=s_{\ell-i}-x,\qquad 0\le i\le\ell.
\]
It has exactly \(r\) positive returns to zero by time
\(\ell-\sigma\).  Hence it decomposes uniquely as
\begin{equation}
A=E_1\oplus\cdots\oplus E_r\oplus C,                    \label{eq:rec-6}
\end{equation}
where each $E_i$ is a nearest-neighbor excursion from zero to zero with no
intermediate visit to zero. Here $\oplus$ joins paths without counting their
shared endpoints twice. Their total length is
$\rho_r=\ell-\sigma$. The remaining path $C$ starts at zero, has no
positive return to zero, and ends at $a=-x$. The centered forward suffix
\[
       B_i=s_{\ell+i}-x,\qquad 0\le i\le n-\ell,
\]
also has no positive return to zero.

Write \(H_r(y)\) for the number of visits to \(y\ne0\) in the completed
excursions and \(N_C(y),N_B(y)\) for the corresponding positive-time
counts in \(C,B\).  Translate priorities by the fixed sector shift,
\(V_y=U_{x+y}\).  The statement that the root is the priority-selected
favorite is exactly
\begin{equation}
H_r(y)+N_C(y)+N_B(y)
       \le r+{\bf1}_{\{V_y>V_0\}},\qquad y\ne0.                 \label{eq:rec-7}
\end{equation}
Indeed, a better-priority site must be strictly below the root's value
\(r+1\), while a worse-priority site may tie it.

We now fix all pieces except the terminal arm $C$, together with the
translated priorities:
\[
       \mathcal{B}=(r,E_1,\ldots,E_r,B,V).
\]
The local time still available to $C$ at $y\ne0$ is the capacity
\begin{equation}
c_\mathcal{B}(y):=
       r+{\bf1}_{\{V_y>V_0\}}-H_r(y)-N_B(y),\qquad y\ne0.       \label{eq:rec-8}
\end{equation}
Only tuples with $c_{\mathcal B}(y)\ge0$ for every $y\ne0$ can occur.
For such a tuple, run a new walk $C$ from zero and let $\tau_c$ be its
first positive return to zero or its first time at which some occupation
count $N_C(y)$ exceeds $c_{\mathcal B}(y)$. Condition
\eqref{eq:rec-7} says exactly that the admissible terminal arms are the
prefixes $(C_0,\ldots,C_q)$ with $q<\tau_c$.

Conversely, a feasible base tuple and one such prefix reconstruct the
original path: concatenate \eqref{eq:rec-6}, reverse it, translate by
\(-a=x\), and append the translated suffix \(B\).  Inequality \eqref{eq:rec-7} makes
\(x\) a favorite and excludes every better-priority tie; avoidance of zero
by \(B\) makes \(\ell\) its last visit.  The endpoint \(a\) recovers the
sector \(x=-a\), so both the path and the priority translation are unique.
The forward and inverse maps are therefore genuine bijections, including
\(r=0\).

\smallskip\noindent\underline{\textit{Step 2.}}\quad Identify the stopped occupation measure.\nopagebreak[4]

Write $q=|C|$ and $k=|B|$ for the terminal-arm and suffix lengths, so that
$n=\rho_r+q+k$. Reversal and symmetry preserve the path weight, and
\begin{equation}
z^{\rho_r}4^{-\rho_r}\,
 z^q4^{-q}\,(1-z)z^k4^{-k}
       =(1-z)z^n4^{-n}.                                      \label{eq:rec-9}
\end{equation}
For each fixed tuple, the factors outside $z^q4^{-q}$ are fixed. Summing
over its admissible terminal arms therefore gives their stopped occupation
measure, with no multiplicity or extra normalization.

For a fixed capacity let
\[
       g_c(u)=E_0\sum_{q<\tau_c}z^q{\bf1}_{\{C_q=u\}}.
\]
By the Markov property,
\[
 zPg_c(u)
 =E_0\sum_{q<\tau_c}z^{q+1}{\bf1}_{\{C_{q+1}=u\}}
 =g_c(u)-{\bf1}_{\{u=0\}}
   +E_0[z^{\tau_c}{\bf1}_{\{C_{\tau_c}=u\}}].
\]
Thus the occupation terms cancel except at the initial and stopped
endpoints:
\begin{equation}
(I-zP)g_c=\delta_0-E_0[z^{\tau_c}\delta_{C_{\tau_c}}].  \label{eq:rec-10}
\end{equation}
The arm endpoint is $a=-x$. Thus the bijection and
\eqref{eq:rec-9} identify the law of $-X_K^*$ as a positive mixture of the
$g_c$'s, integrating also over the translated i.i.d. priorities.
Mixing \eqref{eq:rec-10} gives \eqref{eq:rec-1}; its mass relation follows
by summing over $\mathbb Z^2$. Restricting the tuples by any event depending
only on $\mathcal B$ merely removes positive mixture weights, so the same
identity holds for the restricted endpoint measure.

\smallskip\noindent\underline{\textit{Step 3.}}\quad Compare the deterministic and random clock scales.\nopagebreak[4]

Lemma~\ref{lem:stopped-resolvent} gives a radius proportional to
$\sqrt N/f$. To obtain $\sqrt K/f$, we restrict the mixture to an event of
fixed positive probability on which $K\ge N/8$. This restriction must
depend only on $\mathcal B$, so that the resolvent identity still applies.
Whole-path reversal,
translation to the new starting point, and transport of the i.i.d. priorities
preserve the joint law and send
\[
       (\sigma,\ell)\longmapsto(n-\ell,n-\sigma).
\]
Conditionally on $K=n$, the pair has this symmetry. In particular,
$E[\sigma+\ell\mid K=n]=n$. Since $\sigma\le\ell$ and
$0\le n-\sigma\le n$, it follows that
\begin{equation}
E[n-\sigma\mid K=n]=E[\ell\mid K=n]\ge n/2,
       \qquad P(n-\sigma\ge n/4\mid K=n)\ge1/3.                        \label{eq:rec-11}
\end{equation}
Also \(P(K\ge N/2)\ge1/4\) for all large \(N\).  Hence the restriction
\[
       \Gamma=\{n-\sigma\ge N/8\}
\]
has mixture mass \(\beta\ge1/12\).  In the tuple,
\[
       n-\sigma=(\ell-\sigma)+(n-\ell)=\rho_r+|B|,
\]
so $\Gamma$ depends only on the fixed tuple. Apply
Lemma~\ref{lem:stopped-resolvent} to this restricted endpoint measure,
whose mass is $\beta\ge1/12$. It gives probability at least
$c(1+\log f)/f^2$ in a disk of radius $C_1\sqrt N/f$.
On $\Gamma$ we have $K\ge N/8$, so this radius is at most
$\sqrt8 C_1\sqrt K/f$. Since $\|-X_K^*\|_2=\|X_K^*\|_2$,
absorbing the fixed factor proves \eqref{eq:rec-5}.
\end{proof}

\subsection{Removing ties and absorbing the past}

\begin{lemma}[Localization with a unique favorite]\label{lem:singleton-geometric-localization}
For the same geometric clock, uniformly for \(2\le f\le N^{1/8}\),
\begin{equation}
P\left(|\mathcal F_K|=1,\
        R_K^+\le C\frac{\sqrt K}{f}\right)
       \ge c\,\frac{1+\log f}{f^2}.                            \label{eq:rec-12}
\end{equation}
The conclusion remains valid, up to a universal change of \(c\), after
restricting the output clock to
\begin{equation}
aN\le K\le N\log N,\qquad
       a=\frac c8\,\frac{1+\log f}{f^2}.                       \label{eq:rec-13}
\end{equation}
\end{lemma}

\begin{proof}
For every atom counted in \eqref{eq:rec-5}, insert immediately after the last visit to
its priority-selected favorite \(x\) the fixed loop
\begin{equation}
x,\ x+e_1,\ x,\ x+e_2,\ x.                             \label{eq:rec-14}
\end{equation}
The local time at \(x\) rises by two, those at the two neighbors rise by
one, and all other local times are unchanged.  Thus \(x\) is the unique
favorite of the new path.  The old suffix avoids \(x\), so in the image the
last visit to the unique favorite is the final vertex of \eqref{eq:rec-14}.  Removing
the four preceding prescribed steps is therefore the unique inverse.  On
geometrically weighted path atoms the image-to-source weight ratio is
\(z^4/4^4\), bounded below for \(z\) close to one.  This proves \eqref{eq:rec-12}.

Now $P(K<aN)\le2a$, while
$P(K>N\log N)\le\exp\{-(\log N)/2\}$. With the constant in \eqref{eq:rec-13} chosen after the
constant in \eqref{eq:rec-12}, these discarded masses total at most half the right-hand
side of \eqref{eq:rec-12}.  Four added steps are absorbed by changing the universal
constants.
\end{proof}

\begin{lemma}[Adding an inherited local-time profile]\label{lem:inherited-profile-dichotomy}
Let \(H\ge0\) be any finitely supported integer profile and let
\(\ell\ge0\) be a second integer profile with a unique maximizer \(y\).
Every maximizer of \(H+\ell\) lies in
\(\operatorname{supp}H\cup\{y\}\).
\end{lemma}

\begin{proof}
For every $x\notin\operatorname{supp}H\cup\{y\}$, uniqueness of the
maximum of $\ell$ gives
\[
 (H+\ell)(x)=\ell(x)<\ell(y)\le(H+\ell)(y).
\]
Such a site cannot maximize $H+\ell$.
\end{proof}

\subsection{Infinitely many successful blocks}

\begin{proposition}[Recurrence at the critical scale]\label{prop:critical-recurrence}
Almost surely,
\begin{equation}
\liminf_{n\to\infty}
       \frac{R_n^+}{\sqrt{n/\log n}}=0.                        \label{eq:rec-15}
\end{equation}
Consequently, for every \(\gamma\le\tfrac12\),
\begin{equation}
\liminf_{n\to\infty}\frac{R_n^+}{a_\gamma(n)}=0.
                                                                    \label{eq:rec-16}
\end{equation}
\end{proposition}

\begin{proof}
\smallskip\noindent\underline{\textit{Step 1.}}\quad Choose independent fresh segments.\nopagebreak[4]

Fix $\varepsilon>0$. We need fresh segments long enough that the old range
is small compared with $\sqrt{K_k/\log K_k}$, while each segment still
ends before the next deterministic block. Choose $J_1$ sufficiently large
and define
\[
       J_{k+1}=J_k+10\log J_k,\qquad s_k=\lfloor e^{J_k}\rfloor,
\]
Here $J_k$ is the logarithmic block time. For the fresh block beginning at
$s_k$, choose the geometric time scale and localization divisor as
\[
       N_k=\frac{e^{J_{k+1}}}{J_{k+1}^2},\qquad
       f_k=C\varepsilon^{-1}\sqrt{J_{k+1}}.
\]
Choose $C$ large enough that localization gives the radius below; for all
large $k$, $2\le f_k\le N_k^{1/8}$. Apply
Lemma~\ref{lem:singleton-geometric-localization} to the fresh increment
walk, with an independent geometric clock with parameter $1/N_k$.  It gives a
unique fresh favorite \(Y_k\) satisfying
\begin{equation}
\lVert Y_k\rVert\le\frac{\varepsilon}{8}
             \sqrt{\frac{K_k}{J_{k+1}}}                       \label{eq:rec-17}
\end{equation}
with conditional probability at least
\begin{equation}
d_k=c_\varepsilon\frac{\log J_{k+1}}{J_{k+1}},          \label{eq:rec-18}
\end{equation}
even after
\begin{equation}
\frac{d_k}{8}N_k\le K_k\le J_{k+1}N_k.                 \label{eq:rec-19}
\end{equation}
Since $e^{J_{k+1}}=e^{J_k}J_k^{10}$ and $J_{k+1}\sim J_k$,
\eqref{eq:rec-18}--\eqref{eq:rec-19} give, uniformly over the clock restriction,
\[
 c'_{\varepsilon}e^{J_k}J_k^7\log J_k
 \le K_k\le\frac{e^{J_{k+1}}}{J_{k+1}}
\]
for all sufficiently large $k$. The lower bound makes the fresh segment
dominate the past, while the upper bound keeps it within its deterministic
block: $K_k/s_k\to\infty$ and $s_k+K_k<s_{k+1}$.
The singleton estimate already includes the four inserted steps.

\smallskip\noindent\underline{\textit{Step 2.}}\quad Include the inherited profile.\nopagebreak[4]

Let
\[
 H_k(x)=\sum_{j=0}^{s_k-1}{\bf1}_{\{S_j=x\}},\qquad
 \ell_k(z)=\sum_{i=0}^{K_k}
       {\bf1}_{\{S_{s_k+i}-S_{s_k}=z\}}.
\]
The old profile stops before $s_k$, and the fresh profile includes its
time-zero visit. Hence, for every $x\in\mathbb Z^2$,
\[
 H_k(x)+\ell_k(x-S_{s_k})
 =\sum_{j=0}^{s_k-1}{\bf1}_{\{S_j=x\}}
   +\sum_{i=0}^{K_k}{\bf1}_{\{S_{s_k+i}=x\}}
 =L_{s_k+K_k}(x).
\]
On a successful block, $\ell_k$ has the unique maximizer $Y_k$.
Lemma~\ref{lem:inherited-profile-dichotomy}, applied after translation by
$S_{s_k}$, therefore gives, at $t_k=s_k+K_k$,
\[
 \mathcal F_{t_k}
 \subset\{S_j:0\le j<s_k\}\cup\{S_{s_k}+Y_k\}.
\]

Part (2) of Lemma~\ref{lem:elementary-walk-estimates} and Borel--Cantelli give
\[
       \max_{j\le s_k}\lVert S_j\rVert
       \le \sqrt{s_k}\,J_k
\]
eventually. The clock bounds above give
\[
 \frac{s_kJ_k^2J_{k+1}}{K_k}
 =O_{\varepsilon}\left(\frac{J_k^{-4}}{\log J_k}\right),
 \qquad
 \log(s_k+K_k)=J_{k+1}+O_{\varepsilon}(\log J_{k+1})
\]
uniformly over \eqref{eq:rec-19}. Consequently,
\begin{equation}
\sqrt{s_k}\,J_k=o\left(\sqrt{\frac{K_k}{J_{k+1}}}\right),
 \qquad \log(s_k+K_k)\sim J_{k+1},\qquad s_k=o(K_k).            \label{eq:rec-20}
\end{equation}
On every sufficiently late successful block, the favorite-set inclusion
above now gives
\[
 \begin{aligned}
 R_{t_k}^+
 &\le \max_{j\le s_k}\|S_j\|_2+\|Y_k\|_2\\
 &\le \sqrt{s_k}\,J_k+
       \frac{\varepsilon}{8}\sqrt{\frac{K_k}{J_{k+1}}}
 \le\frac{\varepsilon}{2}\sqrt{\frac{t_k}{\log t_k}}.
 \end{aligned}
\]
Here \eqref{eq:rec-20} makes the first term negligible and identifies the
fresh and full time scales. Thus every full favorite at $t_k$ lies in
\begin{equation}
B\left(0,\frac{\varepsilon}{2}
                    \sqrt{\frac{t_k}{\log t_k}}\right)        \label{eq:rec-21}
\end{equation}
for all sufficiently large successful \(k\).

\smallskip\noindent\underline{\textit{Step 3.}}\quad Obtain infinitely many witness times.\nopagebreak[4]

The recursion gives $J_k\sim10k\log k$, so
$d_k\asymp_\varepsilon k^{-1}$. In particular,
\begin{equation}
\sum_kd_k=\infty.                                      \label{eq:rec-22}
\end{equation}
The fresh increments occupy disjoint deterministic blocks.  On the product
space enlarged by the independent clocks and priorities, let \(E_k\)
be the fresh singleton-success event \eqref{eq:rec-17}, with clock restriction \eqref{eq:rec-19}.
The clock restriction ensures that $E_k$ uses only increments within the
$k$th deterministic block. Its conditional probability, given the walk
and auxiliary variables in earlier blocks, is at least $d_k$.
Lévy's conditional Borel--Cantelli lemma and \eqref{eq:rec-22} imply that
\(E_k\) occurs infinitely often almost surely. The
old-range bound and the deterministic comparisons \eqref{eq:rec-20} hold eventually
almost surely; on their intersection, every sufficiently late \(E_k\)
implies \eqref{eq:rec-21}.  Thus \eqref{eq:rec-21} occurs infinitely often.  Fubini removes the
auxiliary clocks and priorities: for almost every walk path, their
probability of producing infinitely many witness times is one, so that
path itself has infinitely many such integer witness times.

Intersecting over rational \(\varepsilon>0\) proves \eqref{eq:rec-15}.  Finally,
\[
       \frac{a_{1/2}(n)}{a_\gamma(n)}
       =(\log n)^{\gamma-1/2}\le1
\]
eventually for \(\gamma\le1/2\), which proves \eqref{eq:rec-16}.
\end{proof}

\section{Continuum barriers and lattice traversal counts}
\label{sec:continuum-transfer}

Traversal counts separate the large-scale accumulation of excursions from
occupation inside the last annulus.  We first record the continuum barrier
estimates in the form needed below.  We then compare rare upper events by
multiplying one-step lattice probabilities.  For the lower event, a single
strong coupling transfers the existence of a suitable Brownian center.
The two comparisons have different purposes: the first preserves probabilities
on their exponential scale, while the second preserves a positive probability
of existence.
Together they give the three lattice inputs used later: an upper bound on
barrier crossings, a joint bound for a barrier-respecting traversal endpoint,
and a positive probability of finding a lower root. The first two enter the
localized upper bound; the third enters the lower bound for the disk maximum.

\subsection{Spherical traversal estimates}

We use Rosen's spherical traversal construction \cite{Rosen2022}.
Write $d$ for geodesic distance on the sphere. We denote the geodesic
radii by $\vartheta_j$ (Rosen's $h_j$), reserving $h$ for the terminal
logarithmic radius $\log M$.
The upper and lower arguments use separate fixed choices of the initial
radius.  We keep the customary notation $r_0$ in each argument and state
the change explicitly; the two choices are never used in the same pathwise
comparison.

Let $X$ be spherical Brownian motion started at $v$, stopped at its
first hit $\tau$ of $\partial B_d(v,r_*)$.  When defining source
stopping times we extend it by an independent Brownian continuation;
the safety event below will imply that every portion actually used lies
before $\tau$.  Put
\begin{equation}
r_j=r_0e^{-j},\qquad \vartheta_j=2\arctan(r_j/2).
\label{eq:ct-external-23}
\end{equation}
For the upper estimates, choose the fixed radii as in
\cite[Section~2, (2.2)]{Rosen2022}, in particular $2r_*\le \vartheta_0$.  Let $F_j$ be a
maximal $d_0\vartheta_j$-separated set, augmented if necessary to a
$d_0\vartheta_j$-cover; thus $|F_j|\asymp e^{2j}$.  For $y\in F_L$,
$T_{y,j}$ is the number, before $\tau$, of completed excursions from
$\partial B_d(y,\vartheta_{j-1})$ to $\partial B_d(y,\vartheta_j)$, with the initial
and final incomplete pieces omitted.  Its source shell is
\begin{equation}
k_y=\inf\{k:y\notin B_d(v,\vartheta_k)\}.\label{eq:ct-external-24}
\end{equation}
Pairs have separation shell $k$ when
$2\vartheta_k<d(y,y')\le2\vartheta_{k-1}$.

The barriers have an affine part and a buffer determined by the distance
to the nearer endpoint. Set $\rho_L=2-(\log L)/L$ and define
\begin{equation}
\alpha_{z,\pm}(l)=\rho_Ll+z\pm(l\wedge(L-l))^{1/4}.
\label{eq:ct-external-25}
\end{equation}
Fix an admissible $z\ge z_0$ in Rosen's upper argument.  The upper
first-crossing event $U(y,l,z)$ means
\[
\sqrt{2T_{y,j}}\le\alpha_{z,+}(j)
       \quad(k_y<j<l),\qquad
 \sqrt{2T_{y,l}}>\alpha_{z,+}(l).
\]
Rosen's representative construction is deterministic.  With fixed
tie-breaking, every fine center is sent to its closest point of the
predetermined coarser net at scale
$\vartheta_{l+\frac14 (l\wedge(L-l))^{1/4}}$; equations (2.26)--(2.33) give the buffered
ball inclusions and domination of its traversal count.  Proposition 2.5,
specifically equations (2.34)--(2.35), then proves the complete estimates
\begin{equation}
\#\{\hbox{representatives with source }k\}
 \le C\exp\{2(l-k)+\tfrac12(l\wedge(L-l))^{1/4}\},\label{eq:ct-external-26}
\end{equation}
\begin{equation}
P(U(y,l,z))\le
 C\exp\{-2l-(l\wedge(L-l))^{1/4}\}e^{-2z}.\label{eq:ct-external-27}
\end{equation}
They hold pointwise for $1\le k\le l\le L-(4\log L)^4$.
Only the choice $F_L\cap B_d(v,\vartheta_{\log L})^c$, and not the proof of
\eqref{eq:ct-external-26}--\eqref{eq:ct-external-27}, imposed $k\le\log L$.  Hence, for any
$s\le C_0\log L$, summing just the representatives whose source shell
is at least $s$ gives the bound below. Indeed, the product of
\eqref{eq:ct-external-26} and \eqref{eq:ct-external-27} is
$Ce^{-2k}e^{-(l\wedge(L-l))^{1/4}/2}e^{-2z}$, and
\[
 \sum_{k\ge s}e^{-2k}
 \sum_{l=k}^{L-(4\log L)^4}e^{-(l\wedge(L-l))^{1/4}/2}
 \le Ce^{-2s}.
\]
Here the inner sum is uniformly bounded by the two endpoint tails.
Consequently,
\begin{equation}
P\big(\exists y:k_y\ge s,\ \exists l\le L-(4\log L)^4:
              U(y,l,z)\big)
       \le C e^{-2s+o(\log L)}e^{-2z}.\label{eq:ct-external-28}
\end{equation}

\subsubsection{The endpoint estimate for complete centered excursions}

The endpoint calculation must be applied to a complete centered excursion
forest.  To specify that law, start spherical Brownian motion at $v$ with
$\vartheta_{k_y}\le d(v,y)<\vartheta_{k_y-1}$ and continue it until its first exit from
$B_d(y,\vartheta_0)$.  Let $T^{\mathrm c}_{y,j}$ count its completed traversals
at level $j$, and let $\mathcal{G}^{\mathrm c}_{y,L,z}$ require the upper
barrier in \eqref{eq:ct-external-25} from $m=k_y+1$ through $L-1$.
Put $Y_y^{\mathrm c}=\sqrt{2T^{\mathrm c}_{y,L}}$ and
$B_L=\rho_LL+z$.  Uniformly for
$k_y\le C_0\log L$, every fixed $\epsilon_0>0$,
$\epsilon_0L\le q\le B_L+1$, and fixed $z$, the source law in
\cite[(2.8)]{Rosen2022} and its Appendix Theorem~9.1(a) give
\begin{equation}
P\big(\mathcal{G}^{\mathrm c}_{y,L,z},Y_y^{\mathrm c}\in[q,q+1]\big)
 \le C(k_y+1)^C(2+B_L-q)L^{-2}e^{-q^2/(2L)}.\label{eq:ct-external-29}
\end{equation}
This assertion concerns the centered stopping rule just defined.  We do not
identify the descendants of a population stopped at the off-center boundary
$\partial B_d(v,r_*)$ with an independent Galton--Watson forest.
The later lattice endpoint estimate will be proved directly for its centered
continuation.

The following version of \cite[Appendix, Theorem~9.1(a)]{Rosen2022}
is sufficient: if $T$ is critical Galton--Watson with
$P(\xi=m)=2^{-m-1}$, $T_0=x^2/2$, and
\[
\begin{gathered}
\delta>0,\quad C\ge0,\quad\eta>1,\quad\epsilon\in(0,1/2),\\
2\le x,y\le\eta L,\quad x^2/2\in\mathbb N,\\
0\le x\le a,\quad0\le y\le b,
\end{gathered}
\]
\begin{equation}
\begin{split}
P\big(&\sqrt{2T_j}\le a+(b-a)j/L
             +C(j\wedge(L-j))^{1/2-\epsilon},\ 1\le j<L;\\
&\sqrt{2T_L}\in[y,y+\delta]\big)
\le C'\frac{(1+a-x)(1+b-y)}L\sqrt{\frac{x}{yL}}
e^{-(x-y)^2/(2L)}.\label{eq:ct-external-30}
\end{split}
\end{equation}
Write $m=k_y+1$ and $N=L-m$.  Conditional on $T^{\mathrm c}_{y,m}=t$,
the $t$ complete source excursions give the critical geometric
Galton--Watson chain in \eqref{eq:ct-external-30}, started from $t$.
Indeed each excursion from level $m$ to level $m-1$ is explored completely
before the centered path can exit at level $0$; its neighboring logarithmic
side choices have probability $1/2$ independently of the entrance angle.
The logarithmic
gambler--ruin calculation (2.8) gives
\[
P(T^{\mathrm c}_{y,m}\ge t)\le Cm e^{-t/m},
\]
and hence, after grouping the integer values of $t$ for which
$x=\sqrt{2t}$ lies in a unit band,
\begin{equation}
P(\sqrt{2T^{\mathrm c}_{y,m}}\in[x,x+1])
       \le Cm^C e^{-x^2/(2m)}.\label{eq:ct-external-30a}
\end{equation}
On $\mathcal{G}^{\mathrm c}_{y,L,z}$, $x\le a:=\alpha_{z,+}(m)=O(m)$.
Apply \eqref{eq:ct-external-30} over the remaining $N$ generations with this $a$ and
with $b=B_L+1$.  The needed deterministic barrier inclusion follows
from
\begin{equation}
((m+j)\wedge(L-m-j))^{1/4}
 \le (1-j/N)m^{1/4}+C(j\wedge(N-j))^{1/4};\label{eq:ct-external-30b}
\end{equation}
for $j\le N/2$ use
$(m+j)^{1/4}\le m^{1/4}+j^{1/4}$ and
$m^{1/4}j/N\le j^{1/4}$, while for $j>N/2$ use the
right-end distance directly.  Thus every parameter in \eqref{eq:ct-external-30} has been
specified, including $x\le a$, $q\le b$, and
$x,q\le\eta N$.

The sole positive start not covered by the hypothesis $x\ge2$ is
$t=1$.  Couple a process from two ancestors as the sum of two
independent one-ancestor processes.  On the event, of probability
$1/2$, that the second ancestor has no child in the first generation,
the total process agrees from generation $1$ onward with the first
process.  The barrier in \eqref{eq:ct-external-30} is imposed precisely at generations
$1,\ldots,N-1$, so the $t=1$ contribution is at most twice the same
event for initial population two, to which \eqref{eq:ct-external-30} applies.  The case
$t=0$ cannot have the positive endpoint $q\ge\epsilon_0L$.

The source-height cost and the descendant cost combine through the identity
\begin{equation}
\frac{x^2}{m}+\frac{(q-x)^2}{N}
 =\frac{q^2}{L}+
   \frac{L(x-mq/L)^2}{mN}.\label{eq:ct-external-31}
\end{equation}
In particular, their product always contains $e^{-q^2/(2L)}$;
the remaining exponential factor is at most one. Since
$q\ge\epsilon_0L$, $N\asymp L$, and $x\le Cm$, the square-root factor
in \eqref{eq:ct-external-30}, together with its explicit $N^{-1}$, is at
most $Cm^{1/2}L^{-2}$. Multiplying \eqref{eq:ct-external-30a} by
\eqref{eq:ct-external-30} and summing the $O(m)$ possible unit
source-height bands therefore gives
\[
 P(\mathcal G^{\mathrm c}_{y,L,z},Y_y^{\mathrm c}\in[q,q+1])
 \le C m^C(2+B_L-q)L^{-2}e^{-q^2/(2L)},
\]
which is \eqref{eq:ct-external-29}. All source and band-counting factors
are absorbed in $m^C$.

No estimate of the form \eqref{eq:ct-external-29} is asserted at $q=0$: extinction there
has order-one probability.  In the lattice upper bound below,
$q<\epsilon_0L$ is instead disposed of by the saturated terminal
Chernoff factor.  We shall also use the following truncated version.
Set $L=J-h$ and $N=L-m$, with $m\le C_0\log J$. For the barrier
\[
B_l=\rho_Jl+z+(l\wedge(J-l))^{1/4},
\]
the estimate \eqref{eq:ct-external-29} holds using $B_l$ in the
no-crossing event and $B_L$ on its right-hand side, for
$\epsilon_0L\le q\le B_L+1$. To verify the only new point, put
$\phi(l)=(l\wedge(J-l))^{1/4}$.  Its two Hölder bounds from $m$
and $L$ give
\begin{equation}
\phi(m+j)\le(1-j/N)\phi(m)+(j/N)\phi(L)
                 +C(j\wedge(N-j))^{1/4}.\label{eq:ct-external-31a}
\end{equation}
The affine part $\rho_Jl+z$ interpolates exactly, so \eqref{eq:ct-external-30} applies with
the arbitrary endpoints $a=B_m,b=B_L+1$.  In particular, no
$\rho_L$-barrier theorem is being assumed.

\subsubsection{A fixed number of source excursions}

For the lower event, now choose $r_0$ sufficiently small that
$4\vartheta_{-1}<r_*$, as in \cite[Section~3]{Rosen2022}.  The preceding
upper estimates retain their separate choice of radii.  Fix the source
parameter $x_*>0$ from that section so that
\begin{equation}
m_0:=x_*^2\in\mathbb N.\label{eq:ct-external-32a}
\end{equation}
(This $x_*$ is not the variable called $x$ in Appendix Theorem 9.1;
the latter equals $\sqrt{2m_0}$ when that theorem is started with
$m_0$ particles.)  Put
\[
F_L^0=F_L\cap\{\vartheta_1/40\le d(v,y)\le \vartheta_1/20\}.
\]
This fixed annulus, instead of Rosen's full ball, retains a fixed
positive area fraction; the one- and two-point sums in Rosen's proof are
therefore unchanged up to constants, and every source index is $O(1)$.

We spell out the superscript in Rosen (3.3), because it is important for
the stopping-time comparison below.  Write
$\Gamma_{y,j}=\partial B_d(y,\vartheta_j)$ and set
\[
A_{y,1}=H_{\Gamma_{y,1}},\qquad
 B_{y,i}=\inf\{t>A_{y,i}:X_t\in\Gamma_{y,0}\},
\]
\begin{equation}
A_{y,i+1}=\inf\{t>B_{y,i}:X_t\in\Gamma_{y,1}\},
                    \qquad 1\le i<m_0.\label{eq:ct-external-32b}
\end{equation}
The intervals $[A_{y,i},B_{y,i}]$, and only these intervals, are the
first $m_0$ source excursions; the intervening intervals
$[B_{y,i},A_{y,i+1}]$ are connectors and are not counted.  Set
$T_{y,1}^{1,m_0}=m_0$.  For $l\ge2$, define inside each source
interval
\[
C_{i,l,1}=\inf\{t\ge A_{y,i}:X_t\in\Gamma_{y,l-1}\},
\]
\[
D_{i,l,q}=\inf\{t>C_{i,l,q}:X_t\in\Gamma_{y,l}\},\qquad
 C_{i,l,q+1}=\inf\{t>D_{i,l,q}:X_t\in\Gamma_{y,l-1}\},
\]
and put
\begin{equation}
T_{y,l}^{1,m_0}=\sum_{i=1}^{m_0}
             \#\{q:D_{i,l,q}<B_{y,i}\}.\label{eq:ct-external-32c}
\end{equation}
Thus Rosen's abbreviation is exactly
$T_{y,l}^{\,1}=T_{y,l}^{1,x_*^2}$, not a count in one source
excursion.  The strong Markov property and logarithmic gambler's ruin
make $(T_{y,1+j}^{1,m_0})_{j\ge0}$ a critical Galton--Watson chain
with $m_0$ ancestors and offspring law
$P(\xi=r)=2^{-r-1}$, $r\ge0$.

Define $\widehat I_{y,z}$ by
\begin{equation}
\sqrt{2T_{y,l}^{1,m_0}}\le\alpha_{z,-}(l),\quad1\le l<L,
 \qquad \sqrt{2T_{y,L}^{1,m_0}}\ge\rho_LL+z.\label{eq:ct-external-32}
\end{equation}
For the outward excursions at scale $k$, let $\theta_{k,i}$ be their
angular increments and let $\nu_k$ be the exit-angle law from radius
$r_k$ to $r_{k-1}$.  If
\[
N_{k,a}=\left\lfloor\frac{(\rho_Lk+z-a+1)^2}{2}\right\rfloor,
\]
 set $N_k=N_{k,a}$ on
$\sqrt{2T_{y,k}^{1,m_0}}\in[\rho_Lk+z-a,\rho_Lk+z-a+1]$, and
\begin{equation}
W_{y,k}(N_k)=\left\{
 d_{W^1}\left(N_k^{-1}\sum_{i\le N_k}\delta_{\theta_{k,i}},
                 \nu_k\right)
 \le\frac{c_0\log(L-k)}{2\sqrt{N_k}}\right\}.\label{eq:ct-external-33}
\end{equation}
With $L^+=L-(500\log L)^4$ and Rosen's fixed $d_*$, the event is
\begin{equation}
I_{y,z}=\widehat I_{y,z}
          \cap\bigcap_{k=L^+}^{L-d_*}W_{y,k}(N_k).\label{eq:ct-external-34}
\end{equation}
Rosen Lemmas 3.3--3.4 state completely that, uniformly for
$0\le z\le\log L$,
\begin{equation}
P(I_{y,z})\asymp(1+z)e^{-2L}e^{-2z},\label{eq:ct-external-35}
\end{equation}
and, for a pair in separation class $k$,
\begin{equation}
P(I_{y,z}\cap I_{y',z})
 \le C(1+z)e^{-4L+2k}e^{-2z}
       e^{-c(k\wedge(L-k))^{1/4}}.\label{eq:ct-external-36}
\end{equation}
The convention for $L-d_*\le k<L$ is the one-center bound from that
lemma.  Fix $z_0$ in Rosen's admissible range.  After imposing the
source-safety event below we will choose a fixed $C_*$ and use the
truncated events
\begin{equation}
I_{y}^{\circ}:=I_{y,z_0}\cap
 \{\rho_LL+z_0\le\sqrt{2T_{y,L}^{1,m_0}}
                         \le\rho_LL+z_0+C_*\}\label{eq:ct-external-37}
\end{equation}
The notation in \eqref{eq:ct-external-37} is provisional until $C_*$ is chosen after
safety has been proved.  This order matters: because $X$ was extended
after $\tau$, the inequality
$T_{y,L}^{1,m_0}\le T_{y,L}^{\tau}$ can fail before safety is imposed.

\subsubsection{Keeping the source excursions before the stopping time}

The lower event was defined using a Brownian continuation after $\tau$.
We must therefore force the entire source forest to finish before $\tau$
without losing its probability on the scale $e^{-2L}$.  Let $S_y$ require every connector
$[B_{y,i},A_{y,i+1}]$, $i<m_0$, to hit $\Gamma_{y,1}$ before the
larger circle $\Gamma_{y,-1}$.  In the centered logarithmic cylinder,
the unrestricted connector endpoint subdensity and the safely killed
one, relative to Haar measure, are respectively
\[
q_\infty(u)=\frac{\sinh1}{\cosh1-\cos u},
\]
\begin{equation}
q_{\rm sf}(u)=\frac12+2\sum_{n\ge1}\frac{\sinh n}{\sinh(2n)}\cos(nu)
 =\frac\pi2\sum_{k\in\mathbb Z}
       \operatorname {sech}\!\left(\frac{\pi}{2}(u+2\pi k)\right).\label{eq:ct-external-38a}
\end{equation}
Both are continuous and strictly positive, so
$\kappa_*:=\min_uq_{\rm sf}(u)/q_\infty(u)>0$.  Thus the safe
connector kernel dominates $\kappa_*$ times the unrestricted kernel
pointwise.  Iterating the strong Markov factorization, with the whole
later path functional left in the last factor, gives
\begin{equation}
P(I_{y,z}\cap S_y)\ge\kappa_*^{m_0-1}P(I_{y,z}).\label{eq:ct-external-38b}
\end{equation}
The pointwise kernel bound can be integrated against every nonnegative
function of the later path, so it preserves the barrier and angular
conditions in $I_{y,z}$ together. Before endpoint
truncation put
\[
\widetilde Z_L^{\rm sf}:=\sum_{y\in F_L^0}{\bf1}_{I_{y,z_0}\cap S_y}.
\]
Equation \eqref{eq:ct-external-38b} preserves its first moment, whereas
$I_{y,z_0}\cap S_y\subset I_{y,z_0}$ preserves the pair upper bound
\eqref{eq:ct-external-36}. Since $|F_L^0|\asymp e^{2L}$, the one-center
lower bound gives $E\widetilde Z_L^{\rm sf}\ge c$. For the second
moment, group distinct pairs by separation shell $k$. There are at most
$Ce^{4L-2k}$ pairs in shell $k$, so \eqref{eq:ct-external-36} gives
\[
 E[(\widetilde Z_L^{\rm sf})^2]
 \le C+C\sum_{k=0}^{L-d_*}
       e^{-c(k\wedge(L-k))^{1/4}}\le C.
\]
The last $d_*$ shells contribute only $O(1)$ by the one-center bound.
Paley--Zygmund now gives
\begin{equation}
E\widetilde Z_L^{\rm sf}\le C,\qquad
 P(\widetilde Z_L^{\rm sf}>0)\ge c_1>0.\label{eq:ct-external-38c}
\end{equation}
Rosen chooses $r_0$ so that $4\vartheta_{-1}<r_*$.  Since
$d(v,y)\le \vartheta_1/20$, there is a fixed $\chi>0$ such that
\begin{equation}
B_d(y,\vartheta_{-1})\subset B_d(v,r_*-\chi).\label{eq:ct-external-38d}
\end{equation}
Every source block and every connector on $S_y$ lies in the left
side, hence ends before $\tau$.  This is the exact stopped-source
certificate used in the coupling below.  In particular, on $S_y$,
\begin{equation}
T_{y,L}^{1,m_0}\le T_{y,L}^{\tau}.\label{eq:ct-external-38e}
\end{equation}
Rosen's Theorem~1.6 gives the following upper tail on $F_L$; extending
its bound to bounded nonnegative $z$ only enlarges the constant:
\begin{equation}
P\left(\sup_{y\in F_L}\sqrt{2T_{y,L}^{\tau}}\ge\rho_LL+z\right)
       \le C(1+z)e^{-2z},\qquad0\le z\le\log L.\label{eq:ct-external-38f}
\end{equation}
Choose $C_*$ so large that the right side at $z=z_0+C_*$
is below $c_1/2$, and now define $I_y^\circ$ by \eqref{eq:ct-external-37}.  Equations
\eqref{eq:ct-external-38c}--\eqref{eq:ct-external-38f} give, with
\[
Z_L^{\rm sf}:=\sum_{y\in F_L^0}{\bf1}_{I_y^\circ\cap S_y},
\]
\begin{equation}
EZ_L^{\rm sf}\le C,\qquad P(Z_L^{\rm sf}>0)\ge c_1/2.\label{eq:ct-external-38}
\end{equation}
The constant $C_*$ and the safe count are now fixed.

\begin{lemma}[Continuum barrier inputs]\label{lem:external-barrier-input}
In the upper choice of radii, the first-crossing estimate
\eqref{eq:ct-external-28} holds.  For the complete centered traversal process,
the endpoint estimate \eqref{eq:ct-external-29} holds, including the truncated
barrier described in \eqref{eq:ct-external-31a}.  In the lower choice of radii,
on $I_y^\circ\cap S_y$ all first $m_0$ source excursions finish before
$\tau$, and the number of centers with this event satisfies
\eqref{eq:ct-external-38}.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:external-barrier-input}]
The representative estimates are the packing and one-center bounds of
\cite[Proposition~2.5, (2.34)--(2.35)]{Rosen2022}, summed over the indicated
source shells.  The complete centered source calculation above proves
\eqref{eq:ct-external-29}, and \eqref{eq:ct-external-31a} checks the change of
barrier at a truncated horizon.  The lower construction combines
\cite[Lemmas~3.3--3.4]{Rosen2022} with the connector-kernel domination
\eqref{eq:ct-external-38b} and the terminal truncation.
All the first- and second-moment assertions \eqref{eq:ct-external-35}--\eqref{eq:ct-external-38} remain in Rosen's
original spherical geometry.  In particular, we do \emph{not} infer an
event-level Euclidean two-center theorem from Rosen's occupation-measure
argument in Section 8.  The next lemma instead maps the actual spherical
interfaces into the plane, so the spherical event and its pair law are
preserved exactly until the one-sided lattice coupling is made.
\end{proof}

\subsection{Comparison of smooth interface kernels}

The word comparison requires relative errors for the probabilities of
successive radial decisions. We obtain them from a one-interface estimate:
compare harmonic boundary payoffs, take the payoff equal to one, and then
multiply the resulting row-mass bounds along a complete word.

Fix $\alpha\in(0,1)$.  Let
$(\Gamma_R^-,\Gamma_R^0,\Gamma_R^+)$ range over triples of
disjoint Jordan curves which, after translation, rotation, and scaling
by $R^{-1}$, together with their tubular-coordinate charts, belong to
a bounded $C^{4,\alpha}$ family.  Assume consecutive curves are
separated by distances comparable to $R$, and that a specified
conformal coordinate sends each triple to three concentric logarithmic
levels.  The interfaces used below are circles or uniformly
Möbius-transformed circles, so this hypothesis entails no loss.

For a boundary function put
\begin{equation}
\|f\|_{4,R}:=\sum_{j=0}^4R^j\|\partial_\tau^jf\|_\infty
             +R^{4+\alpha}[\partial_\tau^4f]_\alpha .\label{eq:ct-smooth-39a}
\end{equation}
A lattice starting state is a directed edge whose endpoints lie on opposite
sides of $\Gamma_R^0$; the lattice query starts from its post-crossing
endpoint and the Brownian query from the normal projection of that endpoint
onto $\Gamma_R^0$.  The side of a vertex is determined by membership in
the bounded component of the complement (vertices lying on the curve are
assigned to the exterior).  Let $Q_R^B$ be the Brownian selected-side
subprobability kernel, stopped at first contact with either competing curve,
and let $Q_R^S$ be the lattice selected-side subprobability kernel, stopped
at the first directed edge whose endpoint-side indicators differ for one of
the two competing curves.  A tangency, or any intersection of an interpolated
edge whose two endpoints remain on the same side, is not a lattice crossing.
Write $\pi_0,\pi_+$ for normal projection of the digital source
and selected target states.  For a function $f$ on the selected target
curve and a function $g$ on the middle curve, pull them back to the
corresponding digital states by
\[
U_+f=f\circ\pi_+,
                 \qquad U_0g=g\circ\pi_0.
\]
\begin{lemma}[Comparison of interface kernels]
\label{lem:smooth-interface-discretization}
As an estimate from functions on the selected target curve to functions
on the digital source-edge space,
\begin{equation}
\|Q_R^SU_+f-U_0(Q_R^Bf)\|_\infty
       \le CR^{-1}\|f\|_{4,R}.\label{eq:ct-smooth-39b}
\end{equation}
If the Brownian side probability $p_R=Q_R^B1$ is constant on the
middle curve and lies in $[c,1-c]$, then, uniformly in the starting
angle,
\begin{equation}
Q_R^S1=p_R(1+O(R^{-1}))\label{eq:ct-smooth-39c}
\end{equation}
and the corresponding row-normalized angular kernels differ by
$O(R^{-1})$ on $C^4$ tests.

Consequently, let a chronological radial word consist of $N$
ordinary decisions between neighboring concentric interfaces at
scales $R_i\ge M$.  The next queried triple may depend on the already
exposed radial prefix, but not on an unexposed angular mark.  For a fixed
word, let $E_i$ be the directed-edge state space after its first $i$
letters and let $K^S_{i,w_{i+1}}(e,de')$ be the subkernel realizing the
next prescribed side.  If $p_i$ is the corresponding Brownian side
probability, then, for every current edge,
\begin{equation}
e^{-C/R_i}p_i\le K^S_{i,w_{i+1}}1(e)
          \le e^{C/R_i}p_i .\label{eq:ct-smooth-39cprime}
\end{equation}
After summing all compatible directed-edge refinements,
\begin{equation}
e^{-C\sum_iR_i^{-1}}P^B(w)
 \le P^S(w)\le
 e^{C\sum_iR_i^{-1}}P^B(w).\label{eq:ct-smooth-39d}
\end{equation}
The same inequality holds after integrating the initial edge against any
entrance law and after summing a disjoint family of complete words.  A
radial-prefix stopping rule is padded by cemetery letters of row mass one.
No assertion is made after conditioning on an edge list generated later by
the word.  Source-root and source-death letters are handled explicitly in
Lemma \ref{lem:buffered-transfer}.

\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:smooth-interface-discretization}]
There are two errors to control: the discrete walk accumulates a small
harmonicity defect before exit, and its crossing endpoints lie within one
lattice unit of the smooth interfaces. The first error is $O(R^{-2})$;
the second gives the stated $O(R^{-1})$ bound.

Let $\Omega_R$ be the annulus between the two competing curves and let
$u$ be the continuum Dirichlet solution with boundary data $f$ on the
selected component and zero on the other.  Uniform rescaled boundary
regularity gives
\begin{equation}
\|D^ju\|_{L^\infty(\overline\Omega_R)}
       \le CR^{-j}\|f\|_{4,R},\qquad0\le j\le4.\label{eq:ct-smooth-39e}
\end{equation}
The compact rescaled family has a tubular radius $\rho R$.  In a signed
normal chart $\Phi(s,t)$, with $t\ge0$ on $\Omega_R$, choose fixed
numbers $c_1,\ldots,c_5$ satisfying
\[
\sum_{a=1}^5c_a(-a)^q=1,
             \qquad q=0,1,2,3,4,
\]
and, for $-\rho R/5<t<0$, set
\[
\widetilde u(\Phi(s,t))=\sum_{a=1}^5c_a u(\Phi(s,-at)).
\]
Do this in the two disjoint collars and retain $\widetilde u=u$ on
$\overline\Omega_R$.  The five matching identities make
$\widetilde u$ a $C^4$ continuation through the boundary, with the
same scaled derivative bounds as \eqref{eq:ct-smooth-39e}.

Let $\Omega_R$ be understood with the same vertex-side convention and set
\[
T=\inf\{n\ge1:S_{n-1}\in\Omega_R,\ S_n\notin\Omega_R\}.
\]
Equivalently, $T$ is the first side-changing directed edge across one of
the two competing components; same-side contacts of the interpolated edge
are ignored.  For $n<T$, $S_n$ lies in the open annulus or on its inner
boundary (with the exterior convention above); it cannot lie on the outer
boundary.  At an open-annulus point
$\Delta\widetilde u(S_n)=\Delta u(S_n)=0$, while at an inner-boundary
lattice vertex the $C^4$ matching and continuity from the annulus give
\[
\Delta\widetilde u(S_n)
       =\lim_{\Omega_R\ni x\to S_n}\Delta u(x)=0.
\]
Thus Taylor expansion is legitimate on the full four-neighbor stencil and
its quadratic term vanishes in either case.  The linear and cubic terms
cancel by symmetry.
Thus
\begin{equation}
|(P-I)\widetilde u(S_n)|\le CR^{-4}\|f\|_{4,R},
             \qquad n<T.\label{eq:ct-smooth-39f}
\end{equation}
For large $R$, the two boundary components are more than two lattice
spacings apart and each has tubular radius $\rho R$.  Hence the exit edge
crosses exactly one component, its post-crossing endpoint is within one
lattice spacing of that component and has a unique normal projection.
Moreover $T$ is no larger than the exit time of a fixed $CR$-disk
containing the annulus.  Optional stopping of
$\lVert S_n-z_*\rVert^2-n$ gives $ET\le CR^2$, so the accumulated
defect in \eqref{eq:ct-smooth-39f} is $O(R^{-2})\|f\|_{4,R}$.  The terminal endpoint is
within one lattice unit of the uniquely crossed component; its value
under $\widetilde u$ differs from the projected boundary payoff by
$O(R^{-1})\|f\|_{4,R}$.  The post-crossing starting endpoint and its
projection onto $\Gamma_R^0$ have the same error.  Optional stopping of
$\widetilde u(S_{n\wedge T})$ minus its defect sum proves \eqref{eq:ct-smooth-39b}.
Taking $f=1$, using $p_R\in[c,1-c]$, and dividing by the row mass
proves \eqref{eq:ct-smooth-39c}.  Notice that the continuation is used only to make a
boundary-crossing stencil legal; harmonicity, or its boundary-continuity
consequence, is invoked only at a live vertex.

For concentric interfaces, \eqref{eq:ct-smooth-39c} also follows from
the logarithmic annulus estimate in part (3) of
Lemma~\ref{lem:elementary-walk-estimates}, taken from
\cite[Lemma~2.1, (2.5)]{HLOZ2025}. At fixed logarithmic gaps both
side probabilities are bounded away from zero, so the additive error
becomes a relative error.

Finally fix a prescribed radial word and let $\nu_i^S$ be the finite
measure on its current directed-edge states after the first $i$ letters,
with every earlier edge integrated out.  The radial prefix fixes the next
interface and prescribed side before the current edge is integrated.
Brownian conformal radial symmetry makes its row mass $p_i$ independent
of the angular endpoint, while \eqref{eq:ct-smooth-39cprime} gives
\begin{equation}
e^{-C/R_i}p_i\|\nu_i^S\|
 \le\|\nu_i^SK^S_{i,w_{i+1}}\|
 \le e^{C/R_i}p_i\|\nu_i^S\|.\label{eq:ct-smooth-39iprime}
\end{equation}
Forward induction proves \eqref{eq:ct-smooth-39d}.  This remains valid for an adaptive
exploration because the radial prefix determines its next query, and for a
stopped exploration after adjoining the absorbing cemetery state.  It is a
forward marginal comparison, not a conditional law given future entrance
points, and it never applies \eqref{eq:ct-smooth-39b} to a rare future indicator.
\end{proof}

\subsection{Transfer of traversal events to the lattice}

Fix $A,C_0<\infty$ and a positive barrier intercept $z$ in the
admissible range above.  The upper first-crossing estimate below is uniform
for $0\le s\le C_0\log J$.  Choose $h=h_J$ so that
\begin{equation}
\frac{h}{\log J}\longrightarrow\infty,\qquad h=o(J),\qquad
 M=e^h,\qquad L=J-h+O(1).\label{eq:ct-transfer-39}
\end{equation}
For the lower comparison let $v$ and $r_*$ be Rosen's starting
point and outer stopping radius.  Fix stereographic coordinates $\sigma$ with
$\sigma(v)=0$, put $R_*=2\tan(r_*/2)$, and dilate by
$A_J=e^J/R_*$:
\[
\Psi_J=A_J\sigma .
\]
Thus the spherical stopped path becomes, up to an increasing time
change, planar Brownian motion started at zero and stopped on
$\partial B(0,e^J)$.  For a spherical center $y$, let $\chi_y$ be
the rotated stereographic coordinate satisfying
\[
\chi_y(y)=0,\qquad |\chi_y(x)|=2\tan(d(x,y)/2).
\]
The lower-comparison physical interfaces are
\begin{equation}
\Gamma_{y,j}=\Psi_J\{x:|\chi_y(x)|=r_0e^{-j}\},
       \qquad-1\le j\le L.\label{eq:ct-transfer-39g}
\end{equation}
They are Euclidean circles, although their Euclidean centers need not be
the same.  In the conformal coordinate
$\chi_y\circ\Psi_J^{-1}$, they are exactly the concentric logarithmic
levels used by Rosen.  Their physical scale is comparable to
$e^{J-j}$; the $O(1)$ choice in $L=J-h+O(1)$ makes the deepest
scale comparable to $M$.

The linearly interpolated lattice path identifies which smooth curve a
lattice edge crosses, but every probabilistic cut is made at an integer
edge-index stopping time.  If $D_{y,j}$ is the bounded component inside
$\Gamma_{y,j}$, then, for adjacent levels and after an outer hit
$\eta_i$, set
\begin{equation}
\begin{aligned}
\sigma_i&=\inf\{t>\eta_i:S_{t-1}\notin D_{y,j},\ S_t\in D_{y,j}\},\\
\eta_{i+1}&=\inf\{t>\sigma_i:S_{t-1}\in D_{y,j-1},\
                                  S_t\notin D_{y,j-1}\}.
\end{aligned}\label{eq:ct-transfer-39h}
\end{equation}
A state records the directed crossing edge; interpolation is used only to
assign its projected $\chi_y$-angle.
Only portions belonging to the first $m_0$ source intervals
$[A_{y,i},B_{y,i}]$ in \eqref{eq:ct-external-32b} contribute traversal counts or terminal
bridges.  Inter-source connectors contribute only their guarded coarse
boundary decisions, never their interior occupation.  The whole segment
from $\sigma_i$ to $\eta_{i+1}$, including further contacts with the
inner interface, is one outward piece.  Recursing inside each parent
excursion gives the standard nested excursion tree.  The lower
\emph{radial word} $W_y=(W_{y,1},\ldots,W_{y,m_0})$ is a fixed collection
of $m_0$ centered words, one for each source interval, with all angles
erased; the complete guard record additionally contains the finitely many
connector boundary decisions.  If
$\ell_{y,i}\in\{1,-1\}$ records whether the connector after
$B_{y,i}$ first hits $\Gamma_{y,1}$ or $\Gamma_{y,-1}$, write
\begin{equation}
\overline W_y=(W_{y,1},\ell_{y,1},W_{y,2},\ldots,
                 \ell_{y,m_0-1},W_{y,m_0})\label{eq:ct-transfer-39hprime}
\end{equation}
for the complete conditioned guard word.  Its traversal coordinate
$T^S_{y,j}$ is the sum over these
words of completed crossings from $\Gamma_{y,j-1}$ to
$\Gamma_{y,j}$.  At the last
fixed number of levels, the interfaces are replaced through one
unit-width digital collar by concentric circles about the nearest lattice
point to $\Psi_J(y)$, of radii $M_y,eM_y$ with
$M_y\in[cM,CM]$.  We relabel $M_y$ as $M$; every later estimate is
uniform under this fixed-factor change and $\log M_y=h+O(1)$.
Define $\mathcal{R}_y$ by the chronological erasure map which replaces each
completed terminal segment, from its inward directed crossing of radius
$M$ through its next outward directed crossing of radius $eM$, by the
two endpoint edges.  It retains $\overline W_y$, all radial letters and
all crossing edges and projected angles outside the erased segments, but
it does not retain an erased segment's duration, interior crossings, path,
or occupation.  Inward connector pieces outside these erased segments are
exposed.  This quotient sigma-field is the intrinsic coarse sigma-field.

The upper application is instead defined directly on the lattice and is
entirely centered.  Write $N=e^J$, $\tau_N=\tau_{D(0,N)}$, and, for
each candidate cell center with $\|y\|<2N$, set
\begin{equation}
\sigma_y=\tau_{D(y,3N)}.\label{eq:ct-transfer-39k}
\end{equation}
The pathwise inclusions
\begin{equation}
D(0,N)\subset D(y,3N),\qquad \tau_N\le\sigma_y,
 \qquad L_{\tau_N}(x)\le L_{\sigma_y}(x)\label{eq:ct-transfer-39l}
\end{equation}
hold for every $x$.  For each one-cell probability we decompose the
extended path up to $\sigma_y$ using only circles centered at $y$,
and sum those probabilities only afterwards. In this upper application,
$T^S_{y,j}$ counts all completed level-$j$ traversals before $\sigma_y$;
in the lower application it counts traversals within the first $m_0$
source intervals defined above. Replacing $N$ by $3N$
changes every logarithmic index by $O(1)$.  Use Rosen's formal horizon
$J$, its barrier $\rho_Jj+z+(j\wedge(J-j))^{1/4}$, and retain only
interfaces through $L$.  Let $\mathcal{U}_{J,s}$ be the union of these
centered lattice upper first-crossing events, with source shell at least
$s$, and let
$\mathcal{G}^{S,J}_{y,L,z}$ be the corresponding no-crossing event through
$L-1$, and put
\[
B_L^J=\rho_JL+z+(L\wedge(J-L))^{1/4}.
\]
On the detailed range $\|y\|>M$, its exact source index is
\begin{equation}
u_y=\log \frac{3e^J}{\|y\|},\qquad
 k_y=\lceil u_y\rceil,\qquad m_y=k_y+1;\label{eq:ct-transfer-39m}
\end{equation}
centers with $\|y\|\le M$ belong to the separately treated near-start
range.  Thus $u_y\in(k_y-1,k_y]$ and $m_y-u_y\in[1,2)$.
For the lower application, use the horizon-$L$ slope $\rho_L$ and its
endpoint buffer. Let
$I_y^{S,\circ}$ be the \emph{radial} lattice version of \eqref{eq:ct-external-37}: it retains
the traversal barrier and the bounded terminal band but drops every
angular screen.  Angular screens are used only in the spherical
Brownian certificate that supplies the second moment.

\begin{lemma}[Transfer of traversal events]\label{lem:buffered-transfer}
With the definitions above,
\begin{equation}
P(\mathcal{U}_{J,s})\le J^{-2s/\log J+o(1)}+O(J^{-A}),\label{eq:ct-transfer-40}
\end{equation}
\begin{equation}
P\big(\mathcal{G}^{S,J}_{y,L,z},
       \sqrt{2T^S_{y,L}}\in[a,a+1]\big)
 \le C(k_y+1)^C(2+B_L^J-a)L^{-2}e^{-a^2/(2L)},\label{eq:ct-transfer-41}
\end{equation}
uniformly for $k_y\le C_0\log J$ and every fixed central range
$\epsilon_0L\le a\le B_L^J+1$.  No such assertion is made in the
extinction range $a<\epsilon_0L$.  Most importantly, if
\[
Z_L^S=\sum_{y\in F_L^0}{\bf1}_{I_y^{S,\circ}},
\]
then
\begin{equation}
EZ_L^S\le C,\qquad P(Z_L^S>0)\ge c.\label{eq:ct-transfer-42}
\end{equation}
Only the Brownian proof of \eqref{eq:ct-transfer-42} uses the two-center estimate \eqref{eq:ct-external-36}.
No two-center lattice estimate is claimed or used.

\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:buffered-transfer}]
There are two logically separate comparisons.  Rare upper and endpoint
events are compared directly, word by word, using Lemma
\ref{lem:smooth-interface-discretization}.  The global strong coupling is used
only in the safe direction ``strict Brownian lower root implies loose
lattice lower root.''  At no point is a Brownian bad-subkernel estimate
multiplied by an arbitrary future functional of the coupled lattice path.
Throughout, $L$ is the last retained logarithmic level. The upper
barrier has formal horizon $J$ and carries a superscript $J$; the lower
barrier has horizon $L$.

\smallskip\noindent
\underline{\textit{Step 1.}}\quad Geometry and one global coupling.\nopagebreak[4]

The conformal image retains the original spherical excursion structure.  Stereographic
projection is conformal and sends spherical Brownian motion to planar
Brownian motion under a continuous increasing time change.  Moreover,
by the definition of $\chi_y$,
\[
\Psi_J\bigl(\partial B_d(y,\vartheta_j)\bigr)
       =\Gamma_{y,j}.
\]
Thus hitting orders, the complete nested excursion tree, all traversal
counts, and all $\chi_y$-angular marks are literally Rosen's spherical
objects.  In particular, \eqref{eq:ct-external-36} will be applied only before any lattice
comparison.

For the strong approximation we use Zaitsev, Estimates for the Strong
Approximation in Multidimensional Central Limit Theorem,
\cite{Zaitsev2003},
Theorem 2 and Corollary 1.  The form needed here is: for fixed
dimension $d$, centered independent vectors with identity covariance
whose laws lie in the analytic finite-exponential-moment class
$\mathcal{A}_d(\tau)$ for a fixed $\tau\ge1$, one can couple them with independent standard
Gaussian vectors so that, for
$\Delta_N=\max_{k\le N}\lVert\sum_{i\le k}(X_i-Y_i)\rVert$,
\[
E\exp\{c\Delta_N/(\tau d^{7/2}\log^*d)\}
 \le \exp\{C d^{9/4+\alpha}\log^*(N/\tau^2)\},
\]
and hence
\begin{equation}
P(\Delta_N>C\log N+x)\le C e^{-cx},\qquad x\ge0,\label{eq:ct-transfer-30}
\end{equation}
for a fixed i.i.d. law.  The planar walk increment multiplied by $\sqrt2$
has identity covariance and bounded support, so the hypotheses apply.

Take the deterministic time cap
\[
T_J=e^{2J}J^{20}.
\]
Lemma \ref{lem:elementary-walk-estimates} and its Brownian analogue show that
the walk or Brownian motion remains inside the outer disk beyond $T_J$
with probability $e^{-cJ^{10}}$.  By \eqref{eq:ct-transfer-30}, after changing Brownian time
by the covariance factor $1/2$, there is a coupling for which
\begin{equation}
\sup_{t\le T_J}\lVert S^{\rm lin}_{2t}-B_t\rVert
       \le b_J:=CJ^8\label{eq:ct-transfer-31}
\end{equation}
except on an event of probability $e^{-cJ^8}$.  Brownian interpolation
between integer times has a smaller Gaussian error.

The crossing convention is an intrinsic deterministic function of the
finite lattice path.  For a curve with bounded component $D$, a lattice
crossing is recorded exactly when
$\mathbf1_{\{S_{t-1}\in D\}}\ne\mathbf1_{\{S_t\in D\}}$; a curve vertex
is assigned to the exterior, and same-side tangencies or chord contacts are
ignored.  The crossing angle is the normal projection of the post-crossing
endpoint.  At all used scales the endpoint lies in the uniform tubular
collar, so this projection is unique.  On the compact family of
centers under consideration, the maps $\chi_y\circ\Psi_J^{-1}$ and
their inverses have uniformly bounded scaled first two derivatives.
Consequently, if two physical paths are within $b$, then every
crossing of a nominal interface by one path is sandwiched between the
crossings by the other path of the two interfaces obtained by changing
its $\log|\chi_y|$-level by $Cb/R$, where $R$ is the physical
scale.  This is just the deterministic inclusion of the two
$b$-neighborhoods of a smooth separating curve; applying it
successively preserves chronological order.
The crossed directed edge retains the digital-boundary overshoot, which
costs at most two extra lattice units.  Thus
the only difference between the nominal Brownian word and the lattice
word comes from collars of relative logarithmic width
\begin{equation}
\delta_J=C\frac{b_J+1}{M}=O\left(\frac{J^8}{M}\right).\label{eq:ct-transfer-33}
\end{equation}

\smallskip\noindent
\underline{\textit{Step 2.}}\quad Preserving the lower radial word.\nopagebreak[4]

The target is the pathwise inclusion \eqref{eq:ct-transfer-R4b}.
It suffices to exclude a set $\mathcal D_y$ of collar failures whose conditional
probability is small for each complete capped radial word. Outside $\mathcal D_y$,
collar closeness must give the same ordered traversal forest, and hence the
same counts $T_{y,j}^{1,m_0}$, for the two paths. The three guards below
prevent a wrong neighboring hit, a retreat before the intended hit, and a
reversal just after it, respectively.

Uniform path closeness alone does not preserve an excursion tree: a path
may enter a narrow collar, retreat, and thereby insert or delete a traversal.
We exclude precisely these retreats and wrong-side approaches.  Their total
conditional probability will be small for every prescribed radial word.  Work in the centered cylinder coordinate
\[
U_t=-\log\bigl(|\chi_y(X_t)|/r_0\bigr),
\]
after its conformal time change, so that $U$ is one-dimensional Brownian
motion and $\Gamma_{y,j}=\{U=j\}$.  For a stopping time $s$, write
$H_a[s]=\inf\{t\ge s:U_t=a\}$, with $\inf\varnothing=\infty$.  Put
\begin{equation}
\eta_J=8\delta_J,\qquad N_0=J^4,\label{eq:ct-transfer-R1}
\end{equation}
and take $J$ large enough that $0<\delta_J<\eta_J/4$ and
$\eta_J\le1/4$.

\smallskip\noindent\emph{The truncated word.}
Here is the finite depth-$L$ word belonging to \eqref{eq:ct-external-32b}. From
$S_{i,0}=A_{y,i}$, $K_{i,0}=1$, recursively set, when $K_{i,r}<L$,
\[
S_{i,r+1}=\inf\{t>S_{i,r}:U_t\in
             \{K_{i,r}-1,K_{i,r}+1\}\},\qquad
 K_{i,r+1}=U_{S_{i,r+1}}.
\]
When $K_{i,r}=L$, instead set
\begin{equation}
S_{i,r+1}=H_{L-1}[S_{i,r}],\qquad K_{i,r+1}=L-1;\label{eq:ct-transfer-R1a}
\end{equation}
this is a forced terminal return, and the motion below $\Gamma_{y,L}$
is deliberately not resolved.  Stop at
$N_i=\inf\{r\ge1:K_{i,r}=0\}$, so $B_{y,i}=S_{i,N_i}$.
For $i<m_0$ put
\[
C_i=\inf\{t>B_{y,i}:U_t\in\{-1,1\}\}.
\]
On $S_y$, $U_{C_i}=1$, $C_i=A_{y,i+1}$, and the connector is the
single prescribed sign $0\to1$.  Concatenating the $m_0$ block words
and these $m_0-1$ connector signs gives exactly $\overline W_y$ in
\eqref{eq:ct-transfer-39hprime}.  A block letter $j-1\to j$ pushes the next Ulam--Harris child,
a letter $j\to j-1$ pops it, and \eqref{eq:ct-transfer-R1a} closes a terminal leaf.  Hence
\begin{equation}
T_{y,1}^{1,m_0}=m_0,\qquad
 T_{y,j}^{1,m_0}=\#\{j-1\to j\hbox{ block letters}\},
                  \quad2\le j\le L.\label{eq:ct-transfer-R1b}
\end{equation}
All these times are recursively defined hitting times of closed sets;
the completed $m_0$-block word and the cap $|\overline W_y|\le N_0$
are therefore stopping-line measurable.

\smallskip\noindent\emph{The collar conditions.}
Consider first a competitive letter beginning
at a stopping time $s$, at level $k<L$, whose prescribed sign is
$\epsilon\in\{-1,1\}$.  Its end is
\[
t=\inf\{u>s:U_u\in\{k-1,k+1\}\},\qquad U_t=k+\epsilon.
\]
Define
\[
\begin{array}{lll}
 p=H_{k+\epsilon(1-\eta_J)}[s],
 &w=H_{k-\epsilon(1-\eta_J)}[s],
 &r=H_{k+\epsilon\eta_J}[p],\\
 e=H_{k+\epsilon(1+\eta_J)}[t],
 &o=H_{k+\epsilon\eta_J}[t].
\end{array}
\]
The bad events for this letter are
\begin{equation}
D^{\rm wrong}=\{w<t\},\qquad
 D^{\rm ret}=\{r<t\},\qquad
 D^{\rm post}=\{o<e\}.\label{eq:ct-transfer-R2}
\end{equation}
The last comparison is with the old-side collar
$k+\epsilon\eta_J$, not merely with the old nominal line $k$.
For a forced terminal return $L\to L-1$ beginning at $s$, set
\[
t=H_{L-1}[s],\quad p=H_{L-1+\eta_J}[s],\quad
 r=H_{L-\eta_J}[p],\quad
 e=H_{L-1-\eta_J}[t],\quad o=H_{L-\eta_J}[t],
\]
and use $D^{\rm ret}=\{r<t\}$ and
$D^{\rm post}=\{o<e\}$.  There is no wrong-side guard because the
path below level $L$ is not resolved.

The first source opening needs its own two guards.  The fixed annulus
defining $F_L^0$ gives a uniform initial margin.  Indeed,
$d(v,y)\le \vartheta_1/20$, convexity of $\tan$ on the relevant fixed small
interval, and $r_1=r_0e^{-1}$ imply
\[
|\chi_y(v)|=2\tan\!\left(\frac{d(v,y)}2\right)
 \le 2\tan\!\left(\frac{\vartheta_1}{40}\right)
 \le \frac{r_1}{20},
 \qquad U_0\ge1+\log20.
\]
(The lower annulus bound keeps $U_0$ finite.)  Thus, with
$c_{\rm src}:=\log20$, one has $U_0\ge1+c_{\rm src}$, and for
$\eta_J<c_{\rm src}$ the stopping time
$c_1=H_{1+\eta_J}[0]$ satisfies $c_1<A_{y,1}$.  Since the first
opening approaches level $1$ from the inner side, define
\begin{equation}
D^{A_1,{\rm pre}}=\{H_{2-\eta_J}[c_1]<A_{y,1}\},\qquad
 D^{A_1,{\rm post}}=
 \{H_{2-\eta_J}[A_{y,1}]<H_{1-\eta_J}[A_{y,1}]\}.\label{eq:ct-transfer-R2a}
\end{equation}
For $i\ge2$, the pre-opening guard at $A_{y,i}$ is exactly
$D^{\rm ret}$ for connector $i-1$, and its post-opening guard is
exactly $D^{\rm post}$ for that connector; they are named both ways
but counted once.  At every $B_{y,i}$, the last block symbol is the
competitive closing letter $1\to0$; its wrong, retreat, and post events
in \eqref{eq:ct-transfer-R2} are respectively the pre-closing and closing-recognition guards.
For $i<m_0$ the following symbol is the connector $0\to1$.  At the
last close $B_{y,m_0}$, retain its post-guard and expose it without any
following letter.  Let $\mathcal D_y$ be the union of these events through the
last post-closing collar hit.  Every member of this union has the form
$\{H_a[S]<H_b[S]\}$ for a named stopping time $S$, so $\mathcal D_y$ is
measurable at that finite stopping line.

\smallskip\noindent\emph{The conditional failure bound.}
Each guard is decided at a named stopping line. Strong Markov cancels the
likelihood of all later prescribed letters in the numerator and denominator
of its conditional ratio; for a post-guard the next prescribed sign is kept
in the calculation. We record these ratios for an admissible complete word
$w$.  Translation, reflection, gambler's ruin, and strong Markov at the
integer-line hits give, for every competitive letter,
\begin{equation}
\frac{P(D^{\rm wrong},\overline W_y=w)}{P(\overline W_y=w)}
       =\frac{\eta_J}{2-\eta_J},\qquad
 \frac{P(D^{\rm ret},\overline W_y=w)}{P(\overline W_y=w)}
       =\frac{\eta_J(1+\eta_J)}
          {(1-\eta_J)(2-\eta_J)}.\label{eq:ct-transfer-R2b}
\end{equation}
If the next symbol is competitive, then
\begin{equation}
\frac{P(D^{\rm post},\overline W_y=w)}{P(\overline W_y=w)}
 =\begin{cases}
    \eta_J^2,&\text{if the next sign continues the present direction},\\
    2\eta_J-\eta_J^2,&\text{if it reverses it}.
   \end{cases}\label{eq:ct-transfer-R2c}
\end{equation}
Indeed, after translating the new level to $1$,
$P_1(H_{\eta_J}<H_{1+\eta_J})=\eta_J$; from $\eta_J$, the
probabilities of the next exits at $2$ and $0$ are respectively
$\eta_J/2$ and $1-\eta_J/2$, while either prescribed next sign has
probability $1/2$.  If the successor is the forced return in \eqref{eq:ct-transfer-R1a}, or
there is no successor, the post ratio is simply $\eta_J$.  For a forced
return $L\to L-1$,
\begin{equation}
\frac{P(D^{\rm ret},\overline W_y=w)}{P(\overline W_y=w)}
       =\frac{\eta_J}{1-\eta_J}.\label{eq:ct-transfer-R2d}
\end{equation}
The first-opening pre ratio in \eqref{eq:ct-transfer-R2a} is also
$\eta_J/(1-\eta_J)$.  If $d_1=-1$ is its crossing direction and
$\epsilon_1$ is the first block sign, its post ratio is
$\eta_J^2$ when $\epsilon_1=d_1$, and
$2\eta_J-\eta_J^2$ otherwise.  The same table applies at every later
opening through its incoming connector.  In particular, at $B_{y,i}$,
$i<m_0$, the close has direction $-1$ and the next connector has sign
$+1$, so its post ratio is $2\eta_J-\eta_J^2$.  At the final close
$B_{y,m_0}$ it is exactly $\eta_J$, with no fictitious next sign.
No angular or future functional is inserted into these ratios. A union bound, without
any independence assertion among guards, gives
\begin{equation}
P(\mathcal D_y\mid\overline W_y=w)
 \le8(|w|+2m_0+1)\eta_J
 \le\varepsilon_J,
 \qquad \varepsilon_J:=CJ^4\delta_J=o(J^{-A})\label{eq:ct-transfer-R3}
\end{equation}
for every $|w|\le N_0$ and every fixed $A$.  The estimate remains
valid after conditioning on barriers, traversal counts, or any other
function of $w$, but is not claimed after conditioning on Rosen's
angular screens.

\smallskip\noindent\emph{Preserving the traversal counts.}
We now check the deterministic implication used below. Let
$\mathcal A_J$ be the finite set of all nominal integer levels and all
guard-collar levels occurring in \eqref{eq:ct-transfer-R2}--\eqref{eq:ct-transfer-R2a}, including the forced-return
collars.  Let $V$ be the corresponding log-radius of the linearly
interpolated lattice path, in the coupling time parametrization.  Its
nominal source blocks and truncated word are defined at integer edge indices
by the endpoint-side-change convention above: a letter is recorded only
when an edge's endpoints change sides, and interpolation along such an edge
is used only to locate its crossing and evaluate collar separation.
Same-side tangencies and chord contacts record no letter.  Assume the
following symmetric collar condition: whenever either $U_t$ or $V_t$ is
within $2\delta_J$ of $\mathcal A_J$, both log-radii are finite and
$|U_t-V_t|\le\delta_J$.  No comparison is required while both paths lie
strictly on the unresolved inner side of the deepest collars.  Suppose $S_y$,
$|\overline W_y|\le N_0$, and $\mathcal D_y^c$ occur.  Before the target collar
of a competitive Brownian letter, $V$ cannot make a side-changing crossing
of the target nominal line, while $D^{{\rm wrong},c}$ prevents it from hitting the other
neighbor.  From the first target-collar hit until the nominal target,
$D^{{\rm ret},c}$ keeps $U$ beyond the old-side collar; hence an early
side-changing target crossing by $V$ cannot be followed by a reversal.  From the nominal
hit to the far collar, $D^{{\rm post},c}$ gives the same separation,
and at the far collar
\[
\epsilon\bigl(V-(k+\epsilon)\bigr)
       \ge\eta_J-\delta_J>0.
\]
Thus $V$'s next nominal neighboring line is exactly $k+\epsilon$,
and it has made no intervening push or pop.  The forced return \eqref{eq:ct-transfer-R1a} uses
the retreat and post guards only; deeper visits are ignored by both
truncated words.

At $A_{y,1}$, \eqref{eq:ct-transfer-R2a} first prevents a premature completed neighboring
letter and then forces $V$ across the source line.  The preceding
letter argument initializes every later $A_{y,i}$ through its connector.
Induction in chronological order on the active Ulam--Harris stack now
gives the same push/pop operation at every symbol.  At $B_{y,i}$ the
same stack empties; for $i<m_0$ the guarded connector has sign $0\to1$
and starts the next stack, while the unconditional final post-guard forces
$V$ across level $0$ at $B_{y,m_0}$.  Hence the two stopped ordered
forests are canonically isomorphic and
\begin{equation}
T_{y,j}^{1,m_0}(V)=T_{y,j}^{1,m_0}(U),\qquad1\le j\le L.\label{eq:ct-transfer-R4}
\end{equation}
Moreover the exact word length is
\begin{equation}
|\overline W_y|=2\sum_{j=2}^{L}T_{y,j}^{1,m_0}+2m_0-1
       \le CL^3<N_0,\label{eq:ct-transfer-R4a}
\end{equation}
on the lower barrier and terminal band.  On the single global coupling
event \eqref{eq:ct-transfer-31}, the symmetric collar condition holds.  Indeed, every
$2\delta_J$-neighborhood of a nominal or guard collar used by the
truncated word has physical radius at least $cM$.  If either path is in
such a neighborhood, physical $b_J$-closeness, the radial Lipschitz
inequality, chart distortion, and the $O(1)$ terminal-interface rounding
give
\[
|U_t-V_t|\le C(b_J+1)/M\le\delta_J
\]
after fixing the constant in \eqref{eq:ct-transfer-33}.  No log-radius comparison is asserted or
used while both paths are deeper than the terminal collars.  Source safety
keeps every collar test before global killing.  This condition suffices:
any premature target, wrong-neighbor, or reversal crossing occurs at a
member of $\mathcal A_J$, where collar closeness and
$\delta_J<\eta_J/4$ contradict the corresponding safe guard.  This also
covers a premature $L-1$ hit during a forced $L\to L-1$ return.
Consequently
\begin{equation}
I_y^{\circ}\cap S_y\cap \mathcal D_y^c\cap\{\text{global coupling \eqref{eq:ct-transfer-31}}\}
       \subseteq I_y^{S,\circ}.\label{eq:ct-transfer-R4b}
\end{equation}
Only the radial consequence is transferred: Rosen's original angular
screens remain solely on the Brownian certificate.

\smallskip\noindent
\underline{\textit{Step 3.}}\quad The upper first-crossing probability.\nopagebreak[4]

We now prove the rare upper estimates by direct lattice comparison.  Fix a target cell
and use the centered continuation \eqref{eq:ct-transfer-39k}--\eqref{eq:ct-transfer-39l}.  Put
\[
R_j=R_0e^{-j},\qquad R_0=3e^J,
\]
rounding every radius by at most two lattice units.  On the detailed-source
range $\|y\|>M$, define from the actual starting radius
\begin{equation}
u_y=\log \frac{R_0}{\|y\|},\qquad
 k_y=\lceil u_y\rceil,\qquad m=k_y+1.\label{eq:ct-transfer-45a0}
\end{equation}
Then $u_y\in(k_y-1,k_y]$, $m-u_y\in[1,2)$, and the
deterministic start lies outside $D(y,R_{m-1})$.  This index differs by
only $O(1)$ from $\lfloor\log(e^J/\|y\|)\rfloor$, so it changes no
shell exponent.  Write
\begin{equation}
\begin{split}
 E_j^{\rm in}&=\{(a,b):a\notin D(y,R_j),\ b\in D(y,R_j),\ a\sim b\},\\
 E_j^{\rm out}&=\{(a,b):a\in D(y,R_j),\ b\notin D(y,R_j),\ a\sim b\}.
\end{split}\label{eq:ct-transfer-45a1}
\end{equation}
Every radial query retains its phase, level, Ulam--Harris stack and child
counters, population vector, and current directed crossing edge.

Potential-kernel optional stopping, uniformly in that edge, gives for
$k<l$
\begin{equation}
q^S_{k,l}\le C\frac{k+1}{l},\qquad
 p_l^S(e)=\frac{l-1+O(R_l^{-1})}{l+O(R_l^{-1})},\qquad
 d_l^S(e)=\frac{1+O(R_l^{-1})}{l+O(R_l^{-1})}.\label{eq:ct-transfer-45a}
\end{equation}
Here $q^S_{k,l}$ includes the first completion at level $l$, while
$p_l^S$ and $d_l^S=1-p_l^S$ are the continuation and death rows
after return to level $l-1$.  Indeed, the two complete formulas from
Hao--Li--Okada--Zheng, \cite[Lemma~2.1, (2.5)]{HLOZ2025}, recalled in
part (3) of Lemma~\ref{lem:elementary-walk-estimates}, have respective logarithmic
gaps $l-1+O(R_l^{-1})$, $1+O(R_l^{-1})$, and
$l+O(R_l^{-1})$.  Thus both the continuation and the order-$1/l$
death probability are relative estimates.  Strong Markov at every
successive directed hit yields, for $N\ge1$,
\begin{equation}
P(T_{y,l}^{S,k\to0}\ge N\mid\hbox{initial directed edge})
 \le C\frac{k+1}{l}\exp\left\{-\frac{N}{l}+\frac{CN}{lM}\right\}.\label{eq:ct-transfer-45b}
\end{equation}
In particular, for $X=\sqrt{2T_{y,m}}$ and $x\le Cm$,
\begin{equation}
P(X\in[x,x+1])
       \le Cm^C e^{-x^2/(2m)}.\label{eq:ct-transfer-45c}
\end{equation}
No independence of directed entrance edges is used in these scalar bounds.

A union bound over all fine centers would count many copies of the same
crossing.  We replace each center by a deterministic nearby representative
and enlarge its target disk so that the crossing count can only increase.  Put
\[
\phi(l)=\exp\{\tfrac14(l\wedge(J-l))^{1/4}\}.
\]
Fix constants
\[
0<c_{\rm sep}\le c_{\rm mesh}<C_\delta<\frac{e-1}{e+1}.
\]
For each $l$, choose a deterministic maximal
$c_{\rm sep}R_l/\phi(l)$-separated subset of $\mathbb Z^2$, with
$c_{\rm sep}$ chosen so that its covering radius (for lattice points) is
at most $c_{\rm mesh}R_l/\phi(l)$.  Given a candidate lattice center
$y$ in source shell $k$, choose a mesh point
$\widehat y=\widehat y(y,l)\in\mathbb Z^2$ with
\[
|y-\widehat y|\le c_{\rm mesh}R_l/\phi(l),\qquad
 \delta_l=C_\delta/\phi(l),\qquad R_j^\pm=(1\pm\delta_l)R_j.
\]
For all sufficiently large $J$, the gap
$(C_\delta-c_{\rm mesh})R_l/\phi(l)$ absorbs the at-most-two-unit
rounding of every radius on the used range.  Moreover
$\delta_l<(e-1)/(e+1)$, and hence
$R_{l-1}^->R_l^+$, so every buffered annulus below is nonempty.
Starting with the first entrance into
$D(\widehat y,R_k^+)$, and stopping on exiting
$D(\widehat y,R_0^+)$, let
$\widetilde T_{\widehat y,l}^{S,k\to0}$ count completed crossings from
$\partial D(\widehat y,R_{l-1}^-)$ to
$\partial D(\widehat y,R_l^+)$.  The inclusions
\begin{equation}
\begin{split}
 D(y,R_k)&\subset D(\widehat y,R_k^+),\\
 D(y,R_l)&\subset D(\widehat y,R_l^+),\\
 D(\widehat y,R_{l-1}^-)&\subset D(y,R_{l-1}),\\
 D(y,R_0)&\subset D(\widehat y,R_0^+)
\end{split}\label{eq:ct-transfer-45d0}
\end{equation}
show pathwise that
\begin{equation}
T_{y,l}^{S,k\to0}
       \le\widetilde T_{\widehat y,l}^{S,k\to0}.\label{eq:ct-transfer-45d1}
\end{equation}
Indeed every $y$-crossing begins outside the representative's buffered
outer circle, ends inside its buffered inner circle, and occurs after the
representative start and before its stop.  The same inclusions cover
$k=l-1$.  Area comparison for the mesh in a shell of diameter
$O(R_k)$ gives, for every $k\le l-1$,
\begin{equation}
\#\{\hbox{representatives at }(k,l)\}
 \le C e^{2(l-k)}\phi(l)^2.\label{eq:ct-transfer-45d}
\end{equation}
The buffered inclusions in Rosen (2.26)--(2.33) do not impose
$k\le\log J$.  For the four modified radii
$(R_k^+,R_{l-1}^-,R_l^+,R_0^+)$, the same potential-kernel
calculation gives, uniformly in all directed entrance edges,
\begin{equation}
\widetilde q_{k,l}^S\le C\frac{k+1}{l},\qquad
 \widetilde p_l^S
 \le1-\frac{1-C/\phi(l)-C/M}{l}.\label{eq:ct-transfer-45d2}
\end{equation}
Consequently \eqref{eq:ct-transfer-45b} holds with $T$ replaced by
$\widetilde T_{\widehat y,l}^{S,k\to0}$, the additional exponent being
$CN/(l\phi(l))+CN/(lM)$. Taking the upper horizon-$J$ barrier level
\[
 N=\frac12\bigl(\rho_Jl+z+(l\wedge(J-l))^{1/4}\bigr)^2
\]
there gives
\begin{equation}
P(\widetilde T_{\widehat y,l}^{S,k\to0}\ge N)
 \le C e^{-2l-(l\wedge(J-l))^{1/4}}e^{-2z}.\label{eq:ct-transfer-45e}
\end{equation}
On the used range $l\le J-(4\log J)^4$, the elementary exponent
calculation gives $l/\phi(l)=O(1)$ (the bounded early values are
absorbed into $C$), and $N/(lM)=o(1)$.  Multiplying \eqref{eq:ct-transfer-45d} and \eqref{eq:ct-transfer-45e}
and summing first in $l$, then in $k\ge s$, proves \eqref{eq:ct-transfer-40}, including
the range $\log J<k\le C_0\log J$.

\smallskip\noindent
\underline{\textit{Step 4.}}\quad The centered endpoint probability.\nopagebreak[4]

The source population and its descendants must be compared together.
Conditioning on a later list of entrance edges would change the law of the
current radial decision.  We therefore compare the entire chronological
word, integrating each edge when it is first produced, and only then
condition under the ideal Galton--Watson law.  In addition to
the directed-edge/stack states in \eqref{eq:ct-transfer-45a1}, introduce a special deterministic
initial atom $\star_y$, representing $S_0=0$.  The first query is
\texttt{ROOT} (hit $D_m$ before leaving $D_0$), whose kernel maps
$\star_y$ to $E_m^{\rm in}$, or \texttt{FAILURE}, whose kernel maps
$\star_y$ to the cemetery state.  After every root, its descendants are
explored depth first: at an active node of level $j<L$, \texttt{BIRTH} is the
first hit of $D_{j+1}$ and pushes the next child, while \texttt{CLOSE} is the
first exit from $D_{j-1}$ and pops the node.  A level-$L$ leaf has a
forced return to level $L-1$, of row mass one.  After a root closes, the
current state lies in $E_{m-1}^{\rm out}$; the next source query is
another \texttt{ROOT}, mapping to $E_m^{\rm in}$, or the final \texttt{DEATH}, mapping
through $E_0^{\rm out}$ to the cemetery state.  Thus a word with
$t\ge1$ roots has the
physical order
\begin{equation}
\mathtt{ROOT},\operatorname{DFS}(1),\mathtt{ROOT},
 \operatorname{DFS}(2),\ldots,\mathtt{ROOT},
 \operatorname{DFS}(t),\mathtt{DEATH}.\label{eq:ct-transfer-45f0}
\end{equation}
The word stops at the first barrier violation, endpoint decision, death,
or a fixed deterministic cap $Q_*=C_*J^3$, chosen above
$3+2\sum_{j=m}^L(T_{y,j}+1)$ on the coefficient-two barrier,
and is then padded by cemetery letters.  It contains every terminating
close and the final source death, so there is no residual future condition.

Let $P_*$ be the angle-free ideal law.  Its first root and failure
probabilities are $u_y/m$ and $(m-u_y)/m$; subsequent root and death
probabilities are $(m-1)/m$ and $1/m$; every descendant
birth/close decision has probability $1/2$.  Potential-kernel optional
stopping, with every output edge summed but every current directed edge
retained, gives the four lattice source rows
\begin{equation}
\begin{aligned}
 r_{0,y}^S
   &=\frac{u_y+O(R_m^{-1})}{m+O(R_m^{-1})},
 & f_{0,y}^S
   &=\frac{m-u_y+O(R_m^{-1})}{m+O(R_m^{-1})},\\
 r_m^S(e)
   &=\frac{m-1+O(R_m^{-1})}{m+O(R_m^{-1})},
 & d_m^S(e)
   &=\frac{1+O(R_m^{-1})}{m+O(R_m^{-1})}.
\end{aligned}\label{eq:ct-transfer-45f-src}
\end{equation}
Here the first pair starts from $\star_y$, while the second pair is
uniform in $e\in E_{m-1}^{\rm out}$.  Since every candidate satisfies
$\|y\|<2e^J$,
\[
u_y\ge\log(3/2),\qquad m-u_y\in[1,2),\qquad m-1\ge1.
\]
Also $R_m=e^{u_y-m}\|y\|\ge e^{-2}\|y\|\ge e^{-2}M$ on the detailed
range.  Consequently each of the four displayed rows, including the two
order-$1/m$ FAILURE and DEATH rows, equals its ideal row times
$1+O(M^{-1})$.  Ordinary birth/close rows are
$(1/2)(1+O(R_{j+1}^{-1}))$.

Fix a complete radial word $w$, but no directed-edge refinement.  If
$\nu_r$ is the edge-valued finite measure after its first $r$ letters,
the next ideal row $p_r$ is determined by the radial prefix, and the
uniform row estimates give
\[
e^{-C/M}p_r\|\nu_r\|\le\|\nu_{r+1}\|
       \le e^{C/M}p_r\|\nu_r\|.
\]
Forward induction, with all compatible entrance and exit edges integrated,
therefore gives
\begin{equation}
e^{-C|w|/M}P_*(w)\le P_S(w)
       \le e^{C|w|/M}P_*(w).\label{eq:ct-transfer-45f}
\end{equation}
This is not a conditional comparison given a future edge list.

Under $P_*$, the source population has the exact law
\begin{equation}
\pi_{m,u_y}(0)=1-\frac{u_y}{m},\qquad
 \pi_{m,u_y}(t)=\frac{u_y}{m}
       \left(\frac{m-1}{m}\right)^{t-1}\frac{1}{m},
       \quad t\ge1,\label{eq:ct-transfer-45g0}
\end{equation}
and, conditional on $t$, the $t$ descendant trees are independent
critical Galton--Watson trees with
$P(\xi=r)=2^{-r-1}$.  Hence, for the disjoint union
$\mathscr U(q)$ of complete barrier-respecting words ending in
$\sqrt{2T_L}\in[q,q+1]$,
\begin{equation}
P_S(\mathscr U(q))
 \le e^{CJ^3/M}\sum_{t\ge1}\pi_{m,u_y}(t)
       P_t^{\rm GW}(\mathscr A_t^{\rm GW}(q)).\label{eq:ct-transfer-45g}
\end{equation}
Only the ideal law on the right has been disintegrated.  Moreover, for
$x\le Cm$,
\begin{equation}
\sum_{\sqrt{2t}\in[x,x+1]}\pi_{m,u_y}(t)
 \le C(1+x)m^{-1}e^{-x^2/(2m)+O(1)}
 \le Ce^{-x^2/(2m)}.\label{eq:ct-transfer-45gprime}
\end{equation}
Apply Rosen Appendix Theorem 9.1(a), quoted in \eqref{eq:ct-external-30}, to the
ideal Galton--Watson factor in \eqref{eq:ct-transfer-45g}, group $\sqrt{2t}$ into unit bands,
and use \eqref{eq:ct-external-31}--\eqref{eq:ct-external-31a}.  This proves \eqref{eq:ct-transfer-41}.  The $t=1$ term is covered by
the extra-ancestor argument following \eqref{eq:ct-external-30}, while $t=0$ cannot reach a
positive central endpoint.  Since $J^3/M=o(J^{-A})$, the comparison is
relative even for the rare endpoint event.

\smallskip\noindent
\underline{\textit{Step 5.}}\quad The lower count and the terminal interfaces.\nopagebreak[4]

We apply the Brownian second moment before transferring any event to the lattice.  We retain Rosen's original event
$I_y^\circ$ and its original angular screens exactly as written in
\eqref{eq:ct-external-33}--\eqref{eq:ct-external-37}, and intersect it with the source-safety event $S_y$.
No tightened or halved screen is used.  Put
$I_y^{\rm sf}=I_y^\circ\cap S_y$.  By \eqref{eq:ct-external-38},
\begin{equation}
P\left(\sum_y1_{I_y^{\rm sf}}>0\right)\ge c_* .\label{eq:ct-transfer-46}
\end{equation}
The screens occur only in this Brownian second-moment certificate; the
lattice target discards all angular screens.

Let $\widehat I_y^B$ be the Brownian event obtained from
$I_y^\circ$ by deleting every angular screen and retaining only the
radial barrier, the bounded endpoint band, and the fixed $m_0$-source
definition.  Rosen Appendix Theorem 9.1(a), followed by the same source
and barrier calculation as \eqref{eq:ct-external-29}, gives
\begin{equation}
P(\widehat I_y^B)\le Ce^{-2L},
             \qquad \sum_yP(\widehat I_y^B)\le C.\label{eq:ct-transfer-47}
\end{equation}
Since
$I_y^{\rm sf}\cap \mathcal D_y\subseteq
  \widehat I_y^B\cap S_y\cap \mathcal D_y$, estimate \eqref{eq:ct-transfer-R3} may be summed over
complete safe radial words before any angular screen is imposed.  Hence
\begin{equation}
\sum_yP(I_y^{\rm sf}\cap \mathcal D_y)
 \le\varepsilon_J\sum_yP(\widehat I_y^B\cap S_y)
 \le\varepsilon_J\sum_yP(\widehat I_y^B)=o(1).\label{eq:ct-transfer-47a}
\end{equation}
Let $\mathcal{K}_J$ be the single global coupling/time-cap event \eqref{eq:ct-transfer-31}.
The pathwise implication \eqref{eq:ct-transfer-R4b} gives
\[
\{Z_L^{\rm sf}>0\}\cap\mathcal{K}_J
       \setminus\bigcup_y(I_y^{\rm sf}\cap \mathcal D_y)
       \subseteq\{Z_L^S>0\}.
\]
Consequently, paying the coupling failure only once,
\begin{equation}
P(Z_L^S>0)\ge P(Z_L^{\rm sf}>0)
   -\sum_yP(I_y^{\rm sf}\cap \mathcal D_y)-P(\mathcal{K}_J^c)
 \ge c_*-o(1).\label{eq:ct-transfer-47b}
\end{equation}
Source safety and \eqref{eq:ct-external-38d} keep every block, connector, and final exposed
post-closing collar a fixed positive distance inside the stopping boundary,
so the close lattice path is not killed before the transferred blocks
finish.  No Brownian angular screen is transferred.
This is the only use of the two-center estimate \eqref{eq:ct-external-36}, and it occurs
entirely on the spherical Brownian side.

For the lattice first moment, extend the path if necessary and decompose
its first $m_0$ source blocks, treating every connector as an integrated
subkernel of row mass at most one.  For a fixed collection of block words,
apply the edge-marginal induction \eqref{eq:ct-smooth-39iprime} to all competitive letters,
uniformly over the entrance law supplied by each preceding connector.
Forced terminal returns have row mass one.  Thus, if $q$ is the number
of competitive decisions,
\[
P_S(\hbox{these block words})\le e^{CJ^3/M}2^{-q}.
\]
Summing the disjoint words obeying the lower barrier and terminal band gives
the critical geometric Galton--Watson probability with exactly $m_0$
ancestors.  Rosen Appendix Theorem 9.1(a), followed by the fixed-source
calculation already used in \eqref{eq:ct-transfer-47}, gives
\begin{equation}
P(I_y^{S,\circ})\le Ce^{-2L},\qquad EZ_L^S\le C.\label{eq:ct-transfer-47cprime}
\end{equation}
This proves \eqref{eq:ct-transfer-42}; in particular, the lower first moment does not use the
upper source-population estimate \eqref{eq:ct-transfer-45c}.

Finally we justify the terminal switch used in the definition of
$\mathcal{R}_y$.  On the compact center family, with
$F_y=\sigma\circ\chi_y^{-1}$,
\[
F_y(w)=F_y(0)+a_yw+b_yw^2+O(|w|^3),
       \qquad0<c\le|a_y|\le C.
\]
At $r_L\asymp e^{-J+h}$, dilation by $A_J\asymp e^J$ shows that
the actual deepest image circle is at Hausdorff distance
\begin{equation}
O(A_Jr_L^2)=O(e^{-J+2h})=o(1)\label{eq:ct-transfer-47c}
\end{equation}
from its affine concentric circle.  Rounding the center and the digital
boundary costs $O(1)$, or relative width $O(M^{-1})$, and is one
additional collar in the lower guard construction \eqref{eq:ct-transfer-R1}--\eqref{eq:ct-transfer-R4}.  The induced
angular conjugacy, after removing the fixed rotation
$a_y/|a_y|$, is $C^4$-close to the identity by
$O(e^{-J+h})$; its Haar-density defect is therefore absorbed by
$M^{-7/24}\log M+M^{-1}$.  Thus the outer $\chi_y$-rotation kernels
and the terminal Euclidean rotation kernels use the same common center
up to the stated error.  All lattice
events were defined before introducing the auxiliary coupling and are
measurable in $\mathcal{R}_y$.  We may therefore discard the Brownian
path after \eqref{eq:ct-transfer-47b}; every later conditional law is the original
simple-random-walk law given $\mathcal{R}_y$.
\end{proof}

\section{Terminal occupation and the localized upper bound}
\label{sec:terminal-upper}

The traversal estimates control how often the walk reaches a terminal disk. We now control
the occupation accumulated during those visits. The first subsection compares the endpoint
laws needed for the first two bridge moments. The second turns this comparison into an
exponential occupation moment, including the likelihood of the prescribed radial word. The
last subsection combines the traversal and occupation costs: their Gaussian factors
cancel, leaving the ballot prefactor that gives the localized upper bound.

\subsection{Endpoint products in one centered block}
For a killed walk with prescribed entrance and exit, the observables \(m_x\) and
\(q_{x,x'}\) below are its first and second occupation moments. Their dependence on the
lattice exit edge can be rough, but averaging that edge gives Green functions whose poles
stay away from the entrance circle. The next lemma compares products only for these
averaged observables; it does not require comparison of arbitrary endpoint functions.
\begin{lemma}\label{lem:typed-centered-endpoint-product}
Let \(D=D(y,eM)\), let \(A\) be the inner vertex boundary of
\(D(y,M)\), and let \(E\) be the directed edges leaving \(D\).  Put
\[
 H^S(a,e)=P_a((S_{\tau_D-1},S_{\tau_D})=e),\qquad
 (\mathcal{H}^Sf)(a)=\sum_eH^S(a,e)f(a,e).
\]
Let \(G^S=G_D\).  For \(x,x'\in V:=D(y,M/2)\), define on
\(A\times E\)
\[
 m_x(a,e)=\frac{G^S(a,x)H^S(x,e)}{H^S(a,e)},
\]
\[
\begin{aligned}
q_{x,x'}(a,e)=\frac{1}{H^S(a,e)}\big(&G^S(a,x)G^S(x,x')H^S(x',e)\\
  &+G^S(a,x')G^S(x',x)H^S(x,e)\\
  &-\mathbf1_{\{x=x'\}}G^S(a,x)H^S(x,e)\big),
\end{aligned}
\]
and let
\begin{equation}
 \mathscr{F}_M=\{m_x/C:x\in V\}\cup
 \{q_{x,x'}/[C(1+G^S(x,x'))]:x,x'\in V\},               \label{eq:tu-TP0}
\end{equation}
where the fixed \(C\) is large enough that all functions have sup norm
at most one.
Let \(R_i^S(e,da')\) be a fixed radial-only centered return word from a
previous exit edge to the next inward entrance, let
\(\sigma_i=R_i^S1\), \(J_i^S=R_i^S/\sigma_i\), and set
\begin{equation}
 P_i^S((a,e),d(a',e'))=J_i^S(e,da')H^S(a',de').           \label{eq:tu-TP1}
\end{equation}
The word may be selected adaptively from its radial prefix, but not from an
angular endpoint.  If it contains \(q_i\) elementary letters, all at scales
at least \(M\), and \(\lambda_A^S\) is the center-to-\(A\) first-hit law,
put \(\Lambda^S=\lambda_A^SH^S\).  For \(f\in\mathscr{F}_M\) and
every consecutive portion \(r\le s\) of
one centered block,
\begin{equation}
 \left|\Lambda^SP_r^S\cdots P_s^Sf-\Lambda^Sf\right|
 \le C\left\{M^{-7/24}\log M+\frac{1}{M}
                   \sum_{i=r}^s(q_i+1)\right\}.            \label{eq:tu-TP2}
\end{equation}
The bound is uniform over the fixed realized radial word and applies only within one
centered block. An arbitrary inter-block reset ends this comparison; the effect of the
next block's initial law will be controlled by contraction in
Lemma~\ref{lem:terminal-feynman-kac}.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:typed-centered-endpoint-product}]
The comparison is applied after averaging the exit edge, which removes the
roughness of the digital boundary. We then normalize each complete return
word and compare the resulting product with rotation-invariant Brownian
kernels.

\smallskip\noindent
\underline{\textit{Step 1.}}\quad Smooth the endpoint observables.
A discrete pair is
\((a,e)\in A\times E\).  Every exterior kernel starts at the head
\(\operatorname{out}(e)\) of the preceding exit edge.  With
\(P_i^S=J_i^SH^S\), exact operator composition is
\begin{equation}
 \Lambda^SP_r^S\cdots P_s^Sf
 =\lambda_A^SH^SJ_r^SH^S\cdots J_s^S(\mathcal{H}^Sf).         \label{eq:tu-TP3}
\end{equation}
Thus the first operation on the terminal observable is the exact exit-edge average
\(\mathcal{H}^S\). This is the operation that makes the smooth angular comparison
applicable.

The continuum entrance and exit state spaces are separate copies of
\(\mathbb T\), in the common angular coordinate of the centered block.
Let \(\bar H\) be Brownian exit from radii \(M\) to \(eM\), and let
\(\bar J_i\) be the normalized Brownian return word.  Their densities are
rotation convolutions.  Explicitly,
\begin{equation}
 \frac{d\bar H(\alpha,\cdot)}{d\theta/(2\pi)}(\beta)
 =\frac{e^2-1}{e^2+1-2e\cos(\beta-\alpha)},                \label{eq:tu-TP4}
\end{equation}
and an elementary side kernel from logarithmic level \(x\) to \(b\) before
\(a\) has unnormalized density
\begin{equation}
 \frac{1}{2\pi}\left\{\frac{x-a}{b-a}
 +2\sum_{n\ge1}\frac{\sinh(n(x-a))}{\sinh(n(b-a))}
       \cos n(\beta-\alpha)\right\}.                      \label{eq:tu-TP5}
\end{equation}
Consequently Haar measure \(m(d\alpha)=d\alpha/(2\pi)\) is preserved
by \(\bar H\) and every \(\bar J_i\). The continuum pair transition
\(\bar J_i\bar H\) therefore preserves
\(\bar\Lambda(d\alpha,d\beta)=m(d\alpha)\bar H(\alpha,d\beta)\).

We next construct the continuum test functions.  Write \(G^S=G_D\).
For \(x,x'\in D(y,M/2)\), the exact bridge identities are
\begin{equation}
 \mathcal{H}^Sm_x(a)=G^S(a,x),                               \label{eq:tu-TP6}
\end{equation}
\begin{equation}
 \begin{split}
 \mathcal{H}^Sq_{x,x'}(a)
 &=G^S(a,x)G^S(x,x')+G^S(a,x')G^S(x',x)\\
 &\quad-\mathbf1_{\{x=x'\}}G^S(a,x).
 \end{split}                                               \label{eq:tu-TP7}
\end{equation}
Let \(a_\alpha=y+Me^{i\alpha}\) and
\[
       \mathscr G^B(a_\alpha,x)=\frac{2}{\pi}
              g_{B(y,eM)}^B(a_\alpha,x).
\]
For \(f=m_x/C\), define
\(\varphi_f(\alpha)=\mathscr G^B(a_\alpha,x)/C\).  For
\(f=q_{x,x'}/[C(1+G^S(x,x'))]\), define \(\varphi_f\) by the right side
of \eqref{eq:tu-TP7}, divided by \(C(1+G^S(x,x'))\), and replace only the boundary-variable factors
\(G^S(a,x),G^S(a,x')\) by \(\mathscr G^B(a_\alpha,x)\) and
\(\mathscr G^B(a_\alpha,x')\).  Only the dependence on the entrance angle is compared with
Brownian motion. The short-distance lattice coefficients \(G^S(x,x')\) are retained,
including on the diagonal, so the comparison does not have to approximate a lattice
singularity.

After scaling by \(M\),
\begin{equation}
 g_{B(0,e)}^B(z,\xi)=\log\left|\frac{e^2-z\bar\xi}{e(z-\xi)}\right|,
       \qquad |z|=1,\quad|\xi|\le\tfrac12,               \label{eq:tu-TP8}
\end{equation}
where the logarithmic Green function is normalized as in the preceding
display. The denominators stay uniformly
away from zero, and symmetry of \(G^S\) bounds all retained normalized
coefficients.  Hence
\begin{equation}
                  \sup_f\|\varphi_f\|_{C^4(\mathbb T)}\le C.          \label{eq:tu-TP9}
\end{equation}

We use the Green-function comparison of Kozdron--Lawler
\cite[Corollary~3.5, equation~(30)]{KozdronLawler2005}.
For a simply connected lattice domain \(A\) of inradius in \([n,2n]\),
let \(\widetilde A\) be its union-of-squares domain. If
\(u\in A_n^*:=\{z:g_{\widetilde A}(0,z)\ge n^{-1/16}\}\), the
comparison, away from the diagonal, is
\begin{equation}
 G_A(u,z)=\frac{2}{\pi}g_{\widetilde A}(u,z)+k_{z-u}
                 +O(n^{-7/24}\log n),                    \label{eq:tu-TP10}
\end{equation}
where \(a\) is the lattice potential kernel and
\(k_w=k_0+(2/\pi)\log|w|-a(w)\) for \(w\ne0\).
Apply this with the core pole in \(D(y,M/2)\). This pole is a fixed
fraction of the radius from the boundary and belongs to \(A_n^*\).
The boundary-variable point is at distance at least \(M/2-O(1)\) from
the pole, so \(k_{a-x}=O(M^{-2})\). Sandwiching the union-of-squares
disk between disks whose radii differ by \(O(1)\), and projecting
radially to the continuum circle, each costs \(O(M^{-1})\).
Equations
\eqref{eq:tu-TP6}--\eqref{eq:tu-TP10} therefore give, with
\(U_AF(a)=F(\arg(a-y))\),
\begin{equation}
 \|\mathcal{H}^Sf-U_A\varphi_f\|_\infty
       \le CM^{-7/24}\log M.                           \label{eq:tu-TP11}
\end{equation}

For an exit edge put \(U_EF(e)=F(\arg(\operatorname{out}(e)-y))\).
Lemma~\ref{lem:smooth-interface-discretization}, with the same tubular
continuation for a disk having only its exit boundary, gives for every
smooth angular test \(F\)
\begin{equation}
 \|H^SU_EF-U_A\bar HF\|_\infty
       +|\lambda_A^SU_AF-mF|
       \le \frac{C}{M}\|F\|_{C^4}.                         \label{eq:tu-TP12}
\end{equation}
For the second term, solve the disk Dirichlet problem with boundary data
\(F\), start at its center, and apply the tubular continuation argument
of \eqref{eq:ct-smooth-39e}--\eqref{eq:ct-smooth-39f}. For the first term, solve the exit-disk problem and
start on the inner circle. This proves the comparison for the digital
circles directly.

\smallskip\noindent
\underline{\textit{Step 2.}}\quad Normalize each complete return word.
A prescribed return word may have very small probability. An absolute error in its
probability would therefore be insufficient after conditioning. We first multiply the
relative estimates for its elementary letters, then normalize the complete word. Write its
elementary kernels as
\[
 T_{i,l}^S(z,dz')=p_{i,l}^S(z)K_{i,l}^S(z,dz'),\qquad
 \bar T_{i,l}=\bar p_{i,l}\bar K_{i,l},\qquad1\le l\le q_i,
\]
and let \(Q_i^S=K_{i,1}^S\cdots K_{i,q_i}^S\).  Under this normalized
digital chain put
\[
 W_i=\prod_{l=1}^{q_i}\frac{p_{i,l}^S(Z_{l-1})}{\bar p_{i,l}}.
\]
By \eqref{eq:ct-smooth-39c}, if \(\eta_i=C\sum_lR_{i,l}^{-1}\le Cq_i/M\), then
\(e^{-\eta_i}\le W_i\le e^{\eta_i}\).  With
\(\bar s_i=\prod_l\bar p_{i,l}\), the identities
\begin{equation}
 \frac{R_i^S1(e)}{\bar s_i}=E_{Q_{i,e}^S}W_i,\qquad
 J_i^SF(e)=\frac{E_{Q_{i,e}^S}[W_iF(Z_{q_i})]}{E_{Q_{i,e}^S}W_i}                  \label{eq:tu-TP13}
\end{equation}
are exact.  Hence
\begin{equation}
             \|J_i^SF-Q_i^SF\|_\infty
             \le C\eta_i\|F\|_\infty.                    \label{eq:tu-TP14}
\end{equation}

Apply the normalized smooth-test estimate following \eqref{eq:ct-smooth-39c} to the
\(K_{i,l}^S\) and telescope from the right.  If
\(\Phi_{l,F}=\bar K_{i,l+1}\cdots\bar K_{i,q_i}F\), convolution gives
\(\|\Phi_{l,F}\|_{C^4}\le\|F\|_{C^4}\). Let $U_{i,l}$ pull an
angular test back to the state after letter $l$, so that
$U_{i,0}=U_E$ and $U_{i,q_i}=U_A$. The indexed telescoping identity is
\[
 Q_i^SU_AF-U_E\bar J_iF
 =\sum_{l=1}^{q_i}K_{i,1}^S\cdots K_{i,l-1}^S
 \bigl(K_{i,l}^SU_{i,l}\Phi_{l,F}
       -U_{i,l-1}\bar K_{i,l}\Phi_{l,F}\bigr).
\]
Each Markov prefix contracts the sup norm, and the normalized
smooth-test estimate bounds the $l$th bracket by
$CR_{i,l}^{-1}\|F\|_{C^4}$. Hence
\[
 \|Q_i^SU_AF-U_E\bar J_iF\|_\infty
       \le C\eta_i\|F\|_{C^4}.
\]
Together with \eqref{eq:tu-TP14},
\begin{equation}
 \|J_i^SU_AF-U_E\bar J_iF\|_\infty
       \le C\eta_i\|F\|_{C^4}.                            \label{eq:tu-TP15}
\end{equation}
The weight in \eqref{eq:tu-TP13} contains the row masses of every letter of the fixed
word, including letters after the state currently being compared.

\smallskip\noindent
\underline{\textit{Step 3.}}\quad Compare the complete product.\nopagebreak[4]

Write \eqref{eq:tu-TP3} as alternating operators
\(H^S,J_r^S,H^S,\ldots,J_s^S\), with terminal test
\(g_f^S=\mathcal{H}^Sf\).  Let \(L_j^S,\bar L_j\) be the corresponding
discrete and Brownian operators. Write \(U_j\) for the angular pullback
on the state space after the \(j\)-th operator, and put
\(\Phi_{j,f}=\bar L_{j+1}\cdots\bar L_N\varphi_f\).  The operator identity, with every
pullback on its corresponding state
space, is
\begin{equation}
\begin{split}
 L_1^S\cdots L_N^Sg_f^S-U_0\bar L_1\cdots\bar L_N\varphi_f
 &=L_1^S\cdots L_N^S(g_f^S-U_N\varphi_f)\\
 &\quad+\sum_{j=1}^NL_1^S\cdots L_{j-1}^S
 [L_j^SU_j\Phi_{j,f}-U_{j-1}\bar L_j\Phi_{j,f}].          \end{split}
\label{eq:tu-TP16}
\end{equation}
All \(\Phi_{j,f}\) have uniformly bounded \(C^4\)-norm by \eqref{eq:tu-TP9} and
convolution contraction. The terminal mismatch in the first line of \eqref{eq:tu-TP16}
costs \(CM^{-7/24}\log M\) by \eqref{eq:tu-TP11}. Each exit operator costs \(C/M\) by
\eqref{eq:tu-TP12}, and each return word costs \(Cq_i/M\) by \eqref{eq:tu-TP15}. Sup-norm
contraction of the discrete prefixes therefore bounds the whole product by the right side
of \eqref{eq:tu-TP2}.  In the continuum the alternating
product preserves Haar measure, so it has integral \(m\varphi_f\).  A
separate zero-length use of \eqref{eq:tu-TP11}--\eqref{eq:tu-TP12} gives
\(|\Lambda^Sf-m\varphi_f|\le C(M^{-7/24}\log M+M^{-1})\).
Subtracting these two comparisons proves \eqref{eq:tu-TP2}.

For a lower conformal block the same proof uses its one common
\(\chi_y\)-angle.  Each occurrence of \(H^S\) has angular conjugacy error
\(O(M^{-1}+e^{-J+h})\).  Since \(2h\le J\),
\(e^{-J+h}\le M^{-1}\), and paying this error once per occurrence is
already contained in \(M^{-1}\sum_i(q_i+1)\). A decision depending on
an angular endpoint can change Haar measure. Such decisions are therefore
included in the reset density constructed below, at the boundary between
centered blocks.
\end{proof}

\subsection{Occupation of completed terminal excursions}
We now apply the endpoint comparison to completed terminal excursions. Fix a center \(y\),
and omit the superscript \(S\) from the lattice kernels in this subsection. Let
\[
\begin{aligned}
 D_y&=\{z\in\mathbb Z^2:\|z-y\|<eM\},\\
 A_y&=\partial_{\rm in}\{z:\|z-y\|<M\},\\
 V_y&=\{z:\|z-y\|<M/2\},
\end{aligned}
\]
where \(\partial_{\rm in}D=\{a\in D:\exists a'\notin D,\ a'\sim a\}\),
and let \(E_y=\{(u,v):u\in D_y,v\notin D_y,u\sim v\}\) be the directed
exit edges.  A completed
terminal piece begins at the first lattice vertex \(a\) after an inward
crossing of radius \(M\), and is killed on the directed edge \(e\in E_y\)
that first crosses radius \(eM\).  Erasing the interiors of all such
outward pieces gives exactly the intrinsic sigma-field \(\mathcal{R}_y\) of
Lemma~\ref{lem:buffered-transfer}.  Conditional on their endpoint pairs
\(\omega_i=(a_i,e_i)\), their occupation vectors \(X_i=(X_i(x):x\in V_y)\) are independent
killed lattice bridges. Write \(G=G_{D_y}\). Thus the endpoint observables in
\eqref{eq:tu-47g}--\eqref{eq:tu-47h} below satisfy \(m_x(a,e)=E^{a,e}X(x)\) and
\(q_{x,x'}(a,e)=E^{a,e}[X(x)X(x')]\).

An \emph{admissible centered block word} \(w\) is a positive-probability
radial-only cylinder.  It has \(b=O(J^2)\) completed pieces, at most
\(Q\le J^3\) adjacent-shell decisions, and a fixed
number \(G_0\) of blocks.  Within each block every decision is between
circles centered at \(y\), or, in the lower spherical transfer, between successive level
sets of the single conformal coordinate \(\chi_y\).  In either case the
normalized Brownian kernels are rotation convolutions in one common
angular coordinate; this is what ``centered block'' means here.

Between two lower blocks the safe connector contributes no core occupation and its
normalized angular kernel is treated only as an arbitrary reset.  Its
scalar prescribed-side row mass is retained in the exact word factorization. We use no invariant law for this connector.

Before factorization, retain only source intervals containing
at least one completed terminal piece as blocks.  Fold any initial empty
intervals and connectors into the first chronological law, every
intervening string of empty intervals and connectors into the preceding
reset, and every terminal such string into the final reset.  Hence
\(b_g\ge1\), and in the lower application \(G_0\le m_0\); the
inter-source connectors and empty intervals contribute no core
occupation.  In the upper application \(G_0=1\) when \(b>0\), after the
centered extension \eqref{eq:ct-transfer-39k}.  The case \(b=0\) is trivial and is henceforth
excluded.  The reset construction below assigns every initial/final
suffix and connector exactly once, so there is no unrecorded future weight.

We separate a subkernel into its row mass and its normalized transition. The row masses
will retain the probability of the complete word; the normalized transitions will provide
contraction of endpoint observables. Put
\[
 H(a,e)=P_a\big((S_{\tau_{D_y^c}-1},S_{\tau_{D_y^c}})=e\big).
\]
Write \(b_g\) for the number of completed pieces in block \(g\), so
\(\sum_gb_g=b\).  For \(i<b_g\), let
\(R_{g,i}^w(e,da')\) be the sub-Markov kernel of the prescribed exterior
return word, started at \(\operatorname{out}(e_{g,i})\), from
\(e_{g,i}=e\) to the next entrance
\(a_{g,i+1}=a'\).  The pair subkernel factors exactly as
\begin{equation}
 Q_{g,i}^w((a,e),d(a',e'))=
       R_{g,i}^w(e,da')H(a',de').                           \label{eq:tu-47c}
\end{equation}
Write
\begin{equation}
 \sigma_{g,i}(e)=R_{g,i}^w1(e),\qquad
 J_{g,i}^w=\frac{R_{g,i}^w}{\sigma_{g,i}},
 \qquad\widetilde K_{g,i}^w=J_{g,i}^wH.                    \label{eq:tu-47d}
\end{equation}
For \(g<G_0\), let
\begin{equation}
 C_g^w(e,d\zeta,d\omega')                                  \label{eq:tu-47d-prime}
\end{equation}
be the genuine sub-Markov reset kernel which, after the last endpoint
of block \(g\), contains the prescribed final no-more-piece suffix, the
safe connector and its data \(\zeta\), and the prefix of block \(g+1\)
through its first endpoint pair \(\omega'\).  For \(g=G_0\), the same
notation denotes the final suffix to a cemetery state.  Put
\begin{equation}
 \sigma_{g,b_g}(e)=C_g^w1(e),\qquad
 J_{g,b_g}^w=C_g^w/\sigma_{g,b_g}.                          \label{eq:tu-47d-doubleprime}
\end{equation}
In a centered suffix every adjacent-shell letter is included in \(Q\).
A lower inter-source connector is not declared centered; its normalized
kernel \(J_{g,b_g}^w\) is used as an arbitrary reset.

Let \(\mu_{1,w}\) be the law of the first endpoint pair conditioned only on the word
prefix through that piece; this prefix has positive probability by admissibility. Define
\(\widetilde P_w\) to be the
joint law of all endpoint and reset variables that starts with
\(\mu_{1,w}\), uses \(\widetilde K_{g,i}^w\) internally, and uses the
normalized reset kernels \(J_{g,b_g}^w\) between blocks and at the final
cemetery transition.  Thus the first law of every later block is
generated chronologically by the preceding reset, not conditioned on
its future output.  Write \(P_w\) for the true endpoint-and-reset law
conditioned on the complete word \(w\). It is obtained from \(\widetilde P_w\) by
weighting endpoint sequences by the product of their subsequent row masses.
Formula~\eqref{eq:tu-48d} will express this weighting exactly. All estimates are uniform
over the arbitrary normalized reset kernels, which are marginalized at the end.

Let \(\lambda_A\) be the law of the first hit of \(A_y\) by a walk started
at \(y\), and set
\begin{equation}
                 \Lambda_M(da,de)=\lambda_A(da)H(a,de).     \label{eq:tu-47e}
\end{equation}
For a pair observable \(f\), write
\begin{equation}
                 (\mathcal{H}f)(a)=\sum_eH(a,e)f(a,e).         \label{eq:tu-47f}
\end{equation}
For \(x,x'\in V_y\), define
\begin{equation}
 m_x(a,e)=\frac{G(a,x)H(x,e)}{H(a,e)},                       \label{eq:tu-47g}
\end{equation}
\begin{equation}
\begin{aligned}
q_{x,x'}(a,e)=\frac{1}{H(a,e)}\big(&G(a,x)G(x,x')H(x',e)\\
&+G(a,x')G(x',x)H(x,e)\\
&-{\bf1}_{\{x=x'\}}G(a,x)H(x,e)\big).
\end{aligned}                                             \label{eq:tu-47h}
\end{equation}
Uniformly,
\begin{equation}
 0\le m_x\le C,\qquad0\le q_{x,x'}\le C(1+G(x,x')),       \label{eq:tu-47h-prime}
\end{equation}
and the exit-edge averages are exactly
\[
 \mathcal{H}m_x(a)=G(a,x),
\]
\begin{equation}
 \mathcal{H}q_{x,x'}(a)=G(a,x)G(x,x')+G(a,x')G(x',x)
             -{\bf1}_{\{x=x'\}}G(a,x).                    \label{eq:tu-47h-doubleprime}
\end{equation}
The finite normalized observable family is
\begin{equation}
 \mathscr{F}_M=\{m_x/C:x\in V_y\}\cup
 \left\{\frac{q_{x,x'}}{C(1+G(x,x'))}:x,x'\in V_y\right\}; \label{eq:tu-47i}
\end{equation}
it has at most \(CM^4\) members.  Put
\begin{equation}
 \varepsilon_M=CM^{-7/24}\log M,
 \qquad
 \eta_w^*:=CQ/M+CG_{\rm nc},                                \label{eq:tu-48a}
\end{equation}
where \(G_{\rm nc}\le G_0\le m_0\) counts noncentered whole resets; each
is factored once through the separator \eqref{eq:tu-59a0} below.  Thus
\(G_{\rm nc}=0\) in the upper application and is fixed in the lower one.
The reference expectation of an observable is \(c_f=\Lambda_Mf\). We use the same notation
for the unnormalized observables \(m_x\) and \(q_{x,x'}\); their reference expectations
satisfy
\begin{equation}
 c_{m_x}=g+O(\varepsilon_M),                                \label{eq:tu-48b}
\end{equation}
\begin{equation}
 c_{q_{x,x'}}=gG(x,x')+gG(x',x)-{\bf1}_{\{x=x'\}}g
       +O(\varepsilon_M(1+G(x,x'))).                        \label{eq:tu-48c}
\end{equation}
\begin{lemma}\label{lem:terminal-feynman-kac}
Let \(w\) be an admissible word with \(b>0\) completed pieces as above. The following
estimates compare its endpoint law, concentrate its first two bridge moments, and control
its occupation.

The exact density of the complete word is
\begin{equation}
 \frac{dP_w}{d\widetilde P_w}
 =\frac{\displaystyle\prod_{g=1}^{G_0}\prod_{i=1}^{b_g}
          \sigma_{g,i}(e_{g,i})}{\displaystyle E_{\widetilde P_w}
       \prod_{g=1}^{G_0}\prod_{i=1}^{b_g}
          \sigma_{g,i}(e_{g,i})},
\qquad
 e^{-2\eta_w^*}\le
 \frac{dP_w}{d\widetilde P_w}
 \le e^{2\eta_w^*}.                                        \label{eq:tu-48d}
\end{equation}
The product includes the final no-more-piece suffix and every connector likelihood. The
endpoint averages concentrate about their reference expectations: for every \(t>0\),
\begin{equation}
\begin{split}
P_w\Bigg(&\max_{f\in\mathscr{F}_M}\left|
 b^{-1}\sum_{i\le b}f(\omega_i)-c_f\right|\\
&>t+C\{G_0/b+\varepsilon_M+Q/M\}\Bigg)
 \le2|\mathscr{F}_M|\exp\{2\eta_w^*-cbt^2\}.                   \end{split}
\label{eq:tu-49}
\end{equation}

For \(x\in V_y\), \(G=G_{D_y}\), and
\begin{equation}
 r_\theta(x):=
 \frac{e^\theta-1}
 {1-(G(x,x)-1)(e^\theta-1)},                                 \label{eq:tu-39}
\end{equation}
the logarithmic occupation moment satisfies, uniformly for \(0\le r_\theta\le c/h\), \(h=\log M\),
\begin{equation}
 \log E\left[\exp\left\{\theta\sum_{i=1}^bX_i(x)\right\}
             \,\middle|\,w\right]
       =bg\,r_\theta+O\left(br_\theta^2+
       r_\theta\{G_0+b\varepsilon_M+bQ/M\}
                    +\eta_w^*\right).                       \label{eq:tu-50}
\end{equation}
The leading term is the number of pieces times the reference mean \(g\), expressed in the
tilt parameter \(r_\theta\). The errors record the quadratic expansion, the initial laws
of the \(G_0\) blocks, the Green and return-word comparisons, and the full-word
likelihood. The estimate is uniform in \(x,w,b\) and concerns completed pieces. In both
applications below every visit to \(V_y\) lies in a completed piece, as verified at the
end of the proof.

For the upper-bound choice from Lemma~\ref{lem:buffered-transfer},
\[
 h=(C_h\log J)^4,\qquad L=J-h+O(1),\qquad
 U=u_{J,c},\quad c>2,
\]
put \(Y=\sqrt{2b}\). On a radial word satisfying the coefficient-two coarse barrier below,
the upper occupation tail satisfies
\begin{equation}
\begin{split}
 P\left(\max_{x\in V_y}\sum_iX_i(x)\ge U\mid w,b\right)
 &\le C e^{-2L}J^c e^{b/L}\\
 &\quad{}\times
 \exp\left\{-\kappa\min\left(
 \frac{(p-p_*)^2}{h},\frac{J^2}{h}\right)\right\},            \end{split}
\label{eq:tu-51}
\end{equation}
in the central endpoint range \(\epsilon L\le Y\le B_L+1\), for one fixed small \(\epsilon>0\). Here
\[
 p=B_L+1-Y,\qquad B_L=\rho_JL+z_0+h^{1/4},\qquad
 p_*=O(\log J).
\]
The gap \(p\) measures the distance of the endpoint below the barrier, and \(p_*\) is the
gap at the preferred endpoint of the terminal tilt. The coefficient-two barrier is
\begin{equation}
 \sqrt{2T^S_{y,j}}\le
 B_j:=\rho_Jj+z_0+(j\wedge(J-j))^{1/4}
 \quad(k_y<j\le L),                                         \label{eq:tu-52}
\end{equation}
after the fixed \(O(1)\) relaxation of Lemma~\ref{lem:buffered-transfer}. For \(Y<\epsilon
L\), \eqref{eq:tu-51} holds with its last factor
replaced by \(\exp(-\kappa J^2/h)\).
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:terminal-feynman-kac}]
The bridge formula reduces the occupation moment to \(\prod_i(1+r_\theta m_x(\omega_i))\).
We first identify the reference expectations and contract the centered endpoint
transitions. This gives concentration and the logarithmic moment under \(\widetilde P_w\).
We then compare this law with \(P_w\), retaining the last suffix and every reset in the
likelihood. Finally we optimize the tilt to obtain the tail bound \eqref{eq:tu-51}.

\smallskip\noindent
\underline{\textit{Step 1.}}\quad Compute bridge moments and their centers.
Let
\[
 H(a,e)=P_a\big((S_{\tau-1},S_\tau)=e\big),\qquad
 \tau=\tau_{D_y^c}.
\]
For the bridge from \(a\) to \(e\), write \(X(x)\) for its occupation of
\(x\).  Splitting at the first visit to \(x\), and then summing the
geometric number of returns to \(x\), gives the exact rank-one identity
\begin{equation}
\begin{split}
 H_\theta(a,e)
 &:=E_a[e^{\theta X(x)};(S_{\tau-1},S_\tau)=e]\\
 &=H(a,e)+r_\theta G(a,x)H(x,e).                              \end{split}
\label{eq:tu-42}
\end{equation}
Thus
\begin{equation}
       \frac{H_\theta(a,e)}{H(a,e)}
       =1+r_\theta m_x(a,e),\qquad
       m_x(a,e):=\frac{G(a,x)H(x,e)}{H(a,e)}.                 \label{eq:tu-43}
\end{equation}
A Harnack chain inside the fixed-ratio disk gives \(0\le m_x\le C\),
uniformly in \(x\in V_y\). Although \(m_x(a,e)\) is indexed by the
rough digital exit edges, the transition \eqref{eq:tu-47c} first averages over that
edge. From \eqref{eq:tu-43},
\begin{equation}
 (\mathcal{H}m_x)(a)=\sum_eH(a,e)m_x(a,e)=G(a,x).               \label{eq:tu-43a}
\end{equation}
More generally, if \(q_{x,x'}(a,e)=E^{a,e}[X(x)X(x')]\), the
two ordered visit-time decompositions give
\begin{equation}
\begin{split}
 (\mathcal{H}q_{x,x'})(a)
 &=G(a,x)G(x,x')+G(a,x')G(x',x)\\
 &\quad-{\bf1}_{\{x=x'\}}G(a,x).                            \end{split}
\label{eq:tu-43b}
\end{equation}
Thus the only functions subsequently fed into a return-word kernel are
Green functions with their singularities a distance at least \(M/2\)
from \(A_y\).

We next identify the common center and the only observables that require
comparison.  With \(\lambda_A\) defined as the first-hit law of the
inner vertex boundary, the strong Markov property gives
\begin{equation}
 d_x:=\sum_a\lambda_A(a)G_{D_y}(a,x)
 =G_{D(y,eM)}(y,x)-G_{D(y,M)}(y,x)
                  +O(M^{-1}\log M).                         \label{eq:tu-44}
\end{equation}
Indeed the one-edge collar can return from \(A_y\) to \(D(y,M/2)\)
before exiting \(D(y,M)\) with probability \(O(M^{-1})\), while the
Green function is at most \(C\log M\).  This remainder is
\(o(\varepsilon_M)\).

Apply the Green comparison \eqref{eq:tu-TP10} to both disks in \eqref{eq:tu-44}. For distinct
arguments, their inradii are comparable to $M$, so it reads
\begin{equation}
 G_A(u,z)=\frac{2}{\pi}g_A(u,z)+k_{z-u}
                  +O(M^{-7/24}\log M),\label{eq:tu-45}
\end{equation}
with \(k_w=k_0+(2/\pi)\log|w|-a(w)\) for \(w\ne0\).
The lattice correction is identical in the two domains and cancels.
When \(x=y\), use instead the diagonal formula in
\cite[Theorem~1.2]{KozdronLawler2005}; its additive potential-kernel
constant also cancels. The core points lie a fixed fraction of the radius
from both boundaries, and the union-of-squares domains are between disks
whose radii differ by \(O(1)\). The Brownian Green-function difference
for the concentric disks is exactly \(\log e=1\). Consequently, uniformly
in \(x\in V_y\),
\begin{equation}
                     d_x=g+O(\varepsilon_M),
 \qquad \varepsilon_M=CM^{-7/24}\log M.                    \label{eq:tu-46}
\end{equation}
The identities \eqref{eq:tu-43a}--\eqref{eq:tu-43b} now give the centers \eqref{eq:tu-48b}--\eqref{eq:tu-48c}.

\smallskip\noindent
\underline{\textit{Step 2.}}\quad Compare and contract centered transitions.
The state of
\(R_{g,i}^w\) is the preceding directed exit edge, and the walk restarts at
its head; its target is the next inward directed edge.  A word is called
admissible only when its cylinder has positive probability, so every row
normalization below is defined.  Brownian row masses of its elementary
letters are scalar, while Lemma~\ref{lem:smooth-interface-discretization} gives
their relative lattice comparison.  The exact whole-word weighting formula
\eqref{eq:tu-TP13} therefore yields, for a scalar \(s_{g,i}>0\),
\begin{equation}
 \sup_e\left|\frac{\sigma_{g,i}(e)}{s_{g,i}}-1\right|
       \le \frac{Cq_i}{M}.                                  \label{eq:tu-58c}
\end{equation}
This estimate holds for the complete word, since \eqref{eq:tu-TP13} retains the row
masses of all its letters.

In the common logarithmic conformal coordinate, every normalized Brownian
letter is the rotation convolution \eqref{eq:tu-TP5}, and the terminal disk exit is
\eqref{eq:tu-TP4}.  Apply Lemma~\ref{lem:typed-centered-endpoint-product} to the exact
exit-edge averages \eqref{eq:tu-43a}--\eqref{eq:tu-43b}.  For consecutive internal transitions
\(r\le s\) in one block and every \(f\in\mathscr{F}_M\), it gives
\begin{equation}
 \left|\Lambda_M
   \widetilde K_{g,r}^w\widetilde K_{g,r+1}^w\cdots
   \widetilde K_{g,s}^wf-c_f\right|
 \le C\left\{\varepsilon_M+
       \frac{1}{M}\sum_{i=r}^s(q_i+1)\right\}.              \label{eq:tu-58e}
\end{equation}
The two terms are compared separately with the same Haar integral of the
disk-Green traces \eqref{eq:tu-TP6}--\eqref{eq:tu-TP9}. The estimate therefore controls complete
prefixes even though \(\Lambda_M\) need not be invariant for a single
discrete transition. In a lower source interval the common coordinate is
\(\chi_y\); its terminal chart error is included in the displayed sum.
An inter-source connector ends this comparison.

To remove dependence on the initial law of each block, we also need a
uniform contraction in total variation. The elliptic Harnack inequality
\cite[Theorem~1.1]{AthreyaEtAl2022} states that for every \(d\ge1\)
there is \(C_d\) such that a nonnegative function harmonic in
\(B(x_0,R)\) satisfies
\begin{equation}
       \max_{B(x_0,R/2)}u\le C_d\min_{B(x_0,R/2)}u.           \label{eq:tu-58a}
\end{equation}
Starting one step inside the outer boundary is too close to use \eqref{eq:tu-58a}
directly.  Insert instead the deterministic intermediate circle
\[
                 C_M=\partial D(y,e^{1/2}M),
\]
which every successful outer-to-inner crossing must hit.  For a target
atom \(a\in A_y\), put
\[
 h_a(z)=P_z(S_{H_{A_y}}=a,\ H_{A_y}<\tau_{D(y,eM)}),
 \qquad s(z)=\sum_{a\in A_y}h_a(z),\qquad z\in C_M.
\]
A bounded chain of lattice balls of radius \(cM\), all a fixed positive
fraction from both boundary components, applies \eqref{eq:tu-58a} to \(h_a\) and
\(s\).  Uniformly in \(a,z,z_0\in C_M\),
\[
 ch_a(z_0)\le h_a(z)\le Ch_a(z_0),\qquad
 cs(z_0)\le s(z)\le Cs(z_0).
\]
After division by the total successful-leg probability this gives
\begin{equation}
       J_{\rm in}(z,\cdot)\ge\alpha
                     J_{\rm in}(z_0,\cdot)                  \label{eq:tu-58b}
\end{equation}
where \(J_{\rm in}(z,\cdot)=h_{\cdot}(z)/s(z)\) is the entrance
law conditional on reaching the inner boundary, and \(\alpha>0\) is
uniform in \(M,z,z_0\). Precomposition by all earlier
within-block word factors and postcomposition by \(H\) preserve this row-independent
minorization. Writing \(\operatorname{osc}(f)=\sup f-\inf f\), we obtain
\(\operatorname {osc}(\widetilde K_{g,i}^wf)\le(1-\alpha)
\operatorname {osc}(f)\) for every bounded \(f\) at every within-block
transition.  Write \(\rho=1-\alpha<1\).  A reset transition is used
exactly and has Dobrushin coefficient at most one; there are only
\(G_0-1\) of them.

\smallskip\noindent
\underline{\textit{Step 3.}}\quad Retain the full likelihood at resets.
A connector can have an arbitrary normalized angular kernel. What is
needed is a bound on the oscillation of its row mass, uniform even when
the prescribed future event is rare. To obtain it, factor each reset
through a deterministic separator. Fix
\begin{equation}
        \lambda_*=e^{3/2}\in(e,e^2),\qquad
        \Sigma_y=\partial D(y,\lambda_*M).                \label{eq:tu-59a0}
\end{equation}
The next active outer interface after the terminal \(eM\)-circle has scale
\(e^2M\).  The fixed-gap geometry and \eqref{eq:tu-47c} put \(\Sigma_y\) strictly
between them and keep \(D(y,\lambda_*M)\) inside the applicable source
interval and global killing domain.

Let \(e=(u,v)\in E_y\) be the last exit edge of a nonempty block, so the
exterior kernel starts at \(v=\operatorname{out}(e)\) and
\(|v-y|=eM+O(1)\).  Put
\[
 \theta_-=H_{D(y,M)},\qquad
 \theta_+=\tau_{D(y,\lambda_*M)},
\]
and on \(\{\theta_+<\theta_-\}\) let \(F_+\) be the directed outward
edge at \(\theta_+\).  For \(g<G_0\), let
\(B_g^w(f,d\zeta,d\omega')\) be the genuine post-separator subkernel
which realizes the rest of the no-more-piece suffix, all folded empty
source intervals and safe connector signs, and the next nonempty block
prefix through its first endpoint pair.  For \(g=G_0\) it instead contains
the remaining suffix and final cemetery transition.  Durations, parities,
angles, and already visible edge data are outputs of this kernel, never
extra scalar conditions.  Set \(r_g^w(f)=B_g^w(f,\hbox{all outputs})\).
The strong Markov property gives the exact factorization
\begin{equation}
 C_g^w(e,d\gamma)=\sum_f
 P_v(\theta_+<\theta_-,F_+=f)B_g^w(f,d\gamma).              \label{eq:tu-59a1}
\end{equation}
Indeed, a return to \(D(y,M)\) before \(\Sigma_y\) after the alleged
last completed piece would, on the subsequent trip to the block's outer
endpoint, force another exit of \(D_y\), hence another completed terminal
piece.  Conversely, no reset restriction other than avoiding the inner
circle is tested before \(\Sigma_y\); all remaining restrictions occur in
\(B_g^w\).

Define on the digital annulus
\[
 \Omega_y=D(y,\lambda_*M)\setminus D(y,M)
\]
\begin{equation}
 h_g^w(z)=E_z[r_g^w(F_+);\theta_+<\theta_-].                \label{eq:tu-59a2}
\end{equation}
This is a nonnegative discrete harmonic function at every interior vertex,
with exact Dirichlet value zero on the inner boundary and the possibly rough
edge data \(r_g^w\) on the outer boundary.  Global killing and the entire
later connector/prefix occur only in that outer boundary datum.  Moreover,
\begin{equation}
                  \sigma_{g,b_g}(e)=C_g^w1(e)=h_g^w(v).     \label{eq:tu-59a3}
\end{equation}
All such \(v\)'s lie in the band
\(\bigl|\|v-y\|-eM\bigr|\le2\), a distance
comparable to \(M\) from both components of \(\partial\Omega_y\).
A fixed number of overlapping lattice balls of radius \(cM\), whose doubled
balls remain in \(\Omega_y\), connects any two points of this band.
Applying \eqref{eq:tu-58a} along this chain gives
\begin{equation}
       \sup_e\sigma_{g,b_g}(e)
              \le C_H\inf_e\sigma_{g,b_g}(e).              \label{eq:tu-59a}
\end{equation}
If \(h_g^w\) vanishes at one interior start, the mean-value property and
connectedness make it identically zero, and the complete word cylinder has
zero mass and is discarded.  Otherwise every row is positive and the
normalization \(J_{g,b_g}^w=C_g^w/\sigma_{g,b_g}\) is defined.  This proves
\eqref{eq:tu-59a} independently of how rare or rough the later event is.

Start the first block with its actual chronological law through the first
endpoint.  Use every normalized internal kernel and every normalized reset
in chronological order, including the final cemetery output, to define
\(\widetilde P_w\).  Direct disintegration of the unnormalized cylinder
measure gives
\begin{equation}
 \frac{dP_w}{d\widetilde P_w}
 =\frac{\displaystyle\prod_{g=1}^{G_0}\prod_{i=1}^{b_g}
          \sigma_{g,i}(e_{g,i})}{\displaystyle E_{\widetilde P_w}
       \prod_{g=1}^{G_0}\prod_{i=1}^{b_g}
          \sigma_{g,i}(e_{g,i})}.                           \label{eq:tu-60a}
\end{equation}
The initial prefix is absorbed into \(\mu_{1,w}\), and the product
includes the final suffix. Equation \eqref{eq:tu-58c}, applied also to a centered final suffix, bounds the
logarithmic row oscillation of centered factors by \(Cq_i/M\); \eqref{eq:tu-59a} costs
\(\log C_H\) once per genuinely noncentered reset.  Thus in the upper
centered extension \(G_{\rm nc}=0\), while in the lower construction
\(G_{\rm nc}\le G_0\le m_0\).  Scalar
constants cancel between numerator and denominator, so, after absorbing
\(\log C_H\) into \(C\),
\begin{equation}
 \left|\log\frac{dP_w}{d\widetilde P_w}\right|
 \le2\{CQ/M+CG_{\rm nc}\}=2\eta_w^*.                       \label{eq:tu-60b}
\end{equation}
\smallskip\noindent
\underline{\textit{Step 4.}}\quad Concentrate the endpoint averages.
Fix \(w\) and a normalized
\(f\in\mathscr{F}_M\), expose the sequential joint chain under
\(\widetilde P_w\), and use the Doob martingale of
the whole sum \(\sum_{i\le b}f(\omega_i)\).  Changing \(\omega_i\) changes the
conditional expectation of the future sum by at most
\[
       2G_0\sum_{j\ge0}\rho^j\le \frac{2G_0}{1-\rho};
\]
the factor \(G_0\) accounts for the possibility that a reset preserves
all the remaining variation.
Azuma--Hoeffding consequently gives
\begin{equation}
 \widetilde P_w\left(\left|\sum_{i\le b}f(\omega_i)
       -E_{\widetilde P_w}\sum_{i\le b}f(\omega_i)\right|>bt\right)
 \le2e^{-cbt^2}.                                             \label{eq:tu-61}
\end{equation}
To center this concentration bound at \(bc_f\), let \(\mu\) be the law of the first
endpoint of a block, and consider its \(k\)-th endpoint. Comparing the same transition
product started from \(\mu\) and from \(\Lambda_M\) costs \(2\rho^{k-1}\) by contraction.
The reference product is controlled by \eqref{eq:tu-58e}, so
\begin{equation}
\begin{split}
\left|\mu\widetilde K_{g,1}^w\cdots
 \widetilde K_{g,k-1}^wf-c_f\right|
 &\le2\rho^{k-1}\\
 &\quad+C\left\{\varepsilon_M+
 \frac{1}{M}\sum_{j<k}(q_j+1)\right\}.                      \end{split}
\label{eq:tu-61a0}
\end{equation}
For \(k=1\) this just uses \(\|f\|_\infty\le1\).
Summing \eqref{eq:tu-61a0} over all endpoints and blocks, and using
\(\sum_j(q_j+1)\le C Q\), gives
\begin{equation}
 \left|E_{\widetilde P_w}\sum_{i\le b}f(\omega_i)-bc_f\right|
 \le C\{G_0+b\varepsilon_M+bQ/M\}.                         \label{eq:tu-61a}
\end{equation}
A union bound under \(\widetilde P_w\), followed by \eqref{eq:tu-48d}, proves
\eqref{eq:tu-49}.

\smallskip\noindent
\underline{\textit{Step 5.}}\quad Bound the exponential occupation moment.
Conditional on the endpoints, \eqref{eq:tu-42}--\eqref{eq:tu-43} makes the exponential moment
\(\prod_i(1+rm_x(\omega_i))\).  Under \(\widetilde P_w\), put
\begin{equation}
                 \psi_i=\log(1+rm_x(\omega_i)).              \label{eq:tu-62}
\end{equation}
Since \(0\le m_x\le C\),
\(\psi_i=rm_x(\omega_i)+O(r^2)\) and
\(\operatorname {osc}(\psi_i)\le Cr\).  The same influence calculation
as for \eqref{eq:tu-61} shows that every Doob martingale difference for
\(\sum_i\psi_i\) is at most \(CG_0r/(1-\rho)\).  Conditional Hoeffding and
Jensen therefore give
\begin{equation}
 0\le\log E_{\widetilde P_w}e^{\sum_i\psi_i}
       -E_{\widetilde P_w}\sum_i\psi_i\le Cbr^2.             \label{eq:tu-62a}
\end{equation}
The exact exit-edge average and its Taylor remainder are
\begin{equation}
 \sum_eH(a,e)\log(1+rm_x(a,e))=rG(a,x)+O(r^2),             \label{eq:tu-62b}
\end{equation}
because \(m_x\le C\) and \(\sum_eH(a,e)m_x(a,e)=G(a,x)\le C\).
The endpoint mean estimate \eqref{eq:tu-61a}, applied to \(m_x/C\), and the reference mean \eqref{eq:tu-46} give
\begin{equation}
 \sum_{i\le b}E_{\widetilde P_w}m_x(\omega_i)
       =bg+O\{G_0+b\varepsilon_M+bQ/M\}.                    \label{eq:tu-62c}
\end{equation}
Combining \eqref{eq:tu-62}--\eqref{eq:tu-62c} proves the completed-piece version of \eqref{eq:tu-50} under
\(\widetilde P_w\).  Finally,
\eqref{eq:tu-48d} puts the exact full-word density \eqref{eq:tu-60a} between
\(e^{-2\eta_w^*}\) and \(e^{2\eta_w^*}\).  Multiplying the nonnegative
exponential by this global density and taking logarithms changes the
answer by at most \(2\eta_w^*\), exactly the last error in \eqref{eq:tu-50}.
This proves \eqref{eq:tu-50} under \(P_w\).

\smallskip\noindent
\underline{\textit{Step 6.}}\quad Optimize the terminal upper tail.
The first choice of tilt will cancel the endpoint Gaussian cost. A further
adjustment supplies decay in the distance from the preferred endpoint,
which is needed when summing all endpoint bands. The inverse of \eqref{eq:tu-39} is
\begin{equation}
       \theta(r)=
       \log\frac{1+G(x,x)r}{1+(G(x,x)-1)r}.                   \label{eq:tu-49-2}
\end{equation}
Take \(r_0=(gL)^{-1}\).  Since
\(G(x,x)=gh+O(1)\) and \(h^2/J=o(1)\),
\begin{equation}
 \theta(r_0)=\frac1{gJ}+O(J^{-2}+h^2J^{-3}),\qquad
 \theta(r_0)U=2J-c\log J+O(1),\qquad bg r_0=b/L.              \label{eq:tu-50-2}
\end{equation}
Since \(G_0=1\), \(b=O(J^2)\), \(Q\le J^3\), and
\(M=e^{(C_h\log J)^4}\), every error term in \eqref{eq:tu-50}
is \(O(1)\) at \(r_0\), uniformly in the word.
Write \(\theta_x(r_0)\) for \eqref{eq:tu-49-2} at site \(x\).
Since \(r_0=O(J^{-1})\le c/h\), \eqref{eq:tu-50} applies; also
\(\lvert V_y\rvert\le Ce^{2h}\) and \eqref{eq:tu-50-2} is uniform over
\(x\in V_y\). Thus Chernoff's inequality gives
\[
\begin{aligned}
 P\left(\max_{x\in V_y}\sum_{i=1}^bX_i(x)\ge U\,\middle|\,w\right)
 &\le\sum_{x\in V_y}e^{-\theta_x(r_0)U}
   E\left[e^{\theta_x(r_0)\sum_{i=1}^bX_i(x)}\,\middle|\,w\right]\\
 &\le Ce^{2h}e^{-2J+c\log J+b/L}
   =Ce^{-2L}J^c e^{b/L}.
\end{aligned}
\]
This is the first line of \eqref{eq:tu-51}.

The first tilt's factor \(e^{b/L}\) will cancel the traversal endpoint cost. We need
additional decay in the endpoint gap to sum the ballot factor \(1+p\) over all endpoint
bands. Choose \(C_0\) to dominate the quadratic error \(O(br^2)\) in \eqref{eq:tu-50}, and
set
\[
       F_b(r)=\theta(r)U-bgr-C_0br^2.
\]
The remaining moment errors are \(O(1)\) uniformly on each fixed interval \(0\le r\le
a/h\) allowed by \eqref{eq:tu-50}. Hence Chernoff's inequality and the union over sites
give a bound of \(C\exp\{2h-F_b(r)\}\). An increase in \(F_b\) beyond \(F_b(r_0)\)
therefore improves the preceding tail estimate by the corresponding exponential factor. We
now quantify that increase.  Uniformly on every fixed
interval \(0\le r\le a/h\),
\[
 \theta'(r)=\frac1{(1+G(x,x)r)(1+(G(x,x)-1)r)},
\]
\[
 -\theta''(r)=\theta'(r)
 \left\{\frac{G(x,x)}{1+G(x,x)r}+\frac{G(x,x)-1}{1+(G(x,x)-1)r}\right\}.
\]
Thus \(c_a\le\theta'(r)\le C_a\),
\(c_ah\le-\theta''(r)\le C_ah\), and
\(|\theta'''(r)|\le C_ah^2\).  Since \(b=O(J^2)\), after increasing
\(J\),
\begin{equation}
       -C_1J^2h\le F_b''(r)\le-c_1J^2h.                     \label{eq:tu-51a}
\end{equation}
Also
\begin{equation}
 \theta'(r_0)=1-\frac{2h}{L}
                  +O(L^{-1}+h^2L^{-2}).                     \label{eq:tu-51b}
\end{equation}
Define \(b_*\) by \(F_{b_*}'(r_0)=0\).  Since
\[
       b_*=\frac{U\theta'(r_0)}{g+2C_0r_0},
\]
the relations \(J=L+h+O(1)\) and \(h^2=o(J)\) give
\[
 b_*=2L^2-cL\log J+O(L+h^2+h\log J)
     =2L^2-cL\log J+O(L).
\]
Consequently
\begin{equation}
       Y_*=\sqrt{2b_*}
          =2L-\frac c2\log J+O(1),                            \label{eq:tu-51-2}
\end{equation}
The preferred gap is therefore \(B_L+1-Y_*=O(\log J)\). More exactly,
\begin{equation}
 F_b'(r_0)=(g+2C_0r_0)(b_*-b)
          =(g+o(1))\frac{(Y_*-Y)(Y_*+Y)}{2}.                  \label{eq:tu-51c}
\end{equation}

Fix a sufficiently small constant \(\delta>0\).  If
\(\epsilon L\le Y\le B_L+1\) and \(|Y-Y_*|\le\delta J\), Taylor's
formula, \eqref{eq:tu-51a}, and the displacement
\[
       s=\frac{F_b'(r_0)}{C_1J^2h}
\]
(with \(C_1\) enlarged once) give
\begin{equation}
 \sup_rF_b(r)-F_b(r_0)
 \ge\kappa\frac{(Y-Y_*)^2}{h}.                              \label{eq:tu-51d}
\end{equation}
This displacement is feasible.  If it is negative, the barrier and
\(h^{1/4}=O(\log J)\) imply \(Y-Y_*=O(\log J)\), whence
\(|s|=O(\log J/(Jh))=o(r_0)\).  If it is positive, choosing \(\delta\)
small ensures \(s<a/(2h)\).  When
\(\epsilon L\le Y\le Y_*-\delta J\), choose instead a fixed
\(s=a_0/h>0\), with \(a_0\) small compared with \(\delta/C_1\).
Equations \eqref{eq:tu-51a}--\eqref{eq:tu-51c} then give
\begin{equation}
       F_b(r_0+s)-F_b(r_0)\ge\kappa J^2/h.                  \label{eq:tu-51e}
\end{equation}
There is no range \(Y\ge Y_*+\delta J\) because the upper barrier permits
only an \(O(\log J)\) overshoot above \(Y_*\).

Finally, if \(Y<\epsilon L\), take \(r=a_0/h\) directly.  The integral
formula \(\theta(r)=\int_0^r\theta'(t)\,dt\) gives
\(\theta(a_0/h)\ge c_aa_0/h\).  First choosing \(\epsilon\) and then
\(a_0\) small yields
\begin{equation}
       F_b(a_0/h)\ge\kappa_0J^2/h,
       \qquad F_b(r_0)=O(J)=o(J^2/h).                        \label{eq:tu-51f}
\end{equation}
Equations \eqref{eq:tu-51d}--\eqref{eq:tu-51f} supply the gain beyond the first tilt.
Since \(p-(B_L+1-Y_*)=Y_*-Y\), this is the decay claimed in \eqref{eq:tu-51}. The
expansion \eqref{eq:tu-51-2} is uniform in \(x\), so a common choice
\[
 p_*=B_L+1-2L+\frac c2\log J
\]
differs from each site's preferred gap by \(O(1)\). The inequality \((u-v)^2\ge
u^2/2-v^2\) absorbs this bounded shift by changing \(C,\kappa\). Thus the union over sites
retains the same decay factor, proving both endpoint alternatives in \eqref{eq:tu-51}.

\smallskip\noindent
\underline{\textit{Step 7.}}\quad Account for the initial and final portions.
In the applications, all core occupation belongs to completed pieces.  A lower source
block begins and ends on interfaces outside
\(D_y\).  An upper block with \(k\le C_0\log J\) starts at the origin,
which is outside \(D_y\), and ends at \(\sigma_y\), also outside
\(D_y\).  Before the first inward crossing of radius \(M\) the path
cannot visit \(V_y\).  After any visit to \(V_y\), reaching the block's
outer endpoint forces a later crossing of radius \(eM\), so that inward
crossing and all intervening core occupation form a completed piece.
Thus the initial and final incomplete portions contribute exactly zero
to every \(X(x)\) used here.  Upper cells with \(k>C_0\log J\), including
the cells near the walk's starting point, are treated separately by the
one-site Green estimate in \eqref{eq:tu-62-2}.
\end{proof}

\subsection{A local upper bound for the maximum}
\begin{proposition}\label{prop:localized-disk-upper}
For every fixed \(\beta>0,c>2\) and \(A<\infty\),
\begin{equation}
\begin{split}
 P\left(\max_{\lVert x\rVert\le e^JJ^{-\beta}}
             L_{\tau_{e^J}}(x)\ge u_{J,c}\right)
 \le J^{-2\beta+c-2+o(1)}+O(J^{-A}).                         \end{split}
\label{eq:tu-53}
\end{equation}
The \(o(1)\) is uniform when \(\beta,c\) range over compact subsets of
\((0,\infty)\) and \((2,\infty)\), respectively.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:localized-disk-upper}]
We work with one terminal cell at a time and extend the walk to a disk
centered at that cell. This puts the source law, traversal barrier, and
terminal word in the same centered geometry. The traversal estimate and
the terminal exponential moment then have opposite Gaussian factors;
after their cancellation, the ballot prefactor supplies the required
power \(J^{-2}\).

\smallskip\noindent
\underline{\textit{Step 1.}}\quad Choose cells and exclude barrier crossings.
Use the upper buffer
\[
       h=(C_h\log J)^4,\qquad M=e^h,\qquad L=J-h,
\]
with \(C_h\) fixed large.  Cover the target disk by original \(M\)-cells
obtained from the dilated image of Rosen's predetermined net \(F_L\),
rounding each image center to its nearest lattice point.  The chart has
uniformly bounded distortion on the relevant compact patch, so these
centers are \(cM\)-separated and form a \(CM\)-cover.  After altering the
fixed core and terminal radius factors, every lattice point lies in a
core, the overlap multiplicity is bounded, and Lemmas
\ref{lem:buffered-transfer} and \ref{lem:terminal-feynman-kac}
apply to the same cells.  We continue to denote their radii by \(M/2\) and \(eM\).
For a cell center with \(\|y\|>M\), use the exact index from \eqref{eq:ct-transfer-45a0},
\begin{equation}
 u_y=\log \frac{3e^J}{\|y\|},\qquad
 k=k(y)=\lceil u_y\rceil,\qquad m=k+1.                     \label{eq:tu-54a}
\end{equation}
Cells with \(\|y\|\le M\) are assigned to the final sitewise range
\(k>C_0\log J\).  Uniform distortion of the fixed chart makes \eqref{eq:tu-54a}
equal to the spherical source index \eqref{eq:ct-external-24} up to a bounded additive error,
which is absorbed by the barrier slack.
Every target cell has
\begin{equation}
       k\ge s:=\beta\log J+O(1).                              \label{eq:tu-54}
\end{equation}
For this fixed cell continue the walk from \(\tau_{e^J}\) to
\(\sigma_y=\tau_{D(y,3e^J)}\).  By \eqref{eq:ct-transfer-39l}, a high local time in the cell
before \(\tau_{e^J}\) is also high before \(\sigma_y\).  All counts,
words, terminal bridges, and the source index below refer to this single
\(y\)-centered extended path.  This domination is applied separately to
each cell before the final union bound.

First exclude a crossing of the fixed positive-intercept
coefficient-two barrier \eqref{eq:tu-52} at or before level \(L\).  Since
\(h>(4\log J)^4\) after choosing \(C_h\) large, all these levels lie in
the range of \eqref{eq:ct-transfer-45d}--\eqref{eq:ct-transfer-45e}.  Restricting the source shells to \(k\ge s\)
and using \eqref{eq:ct-transfer-40} gives
\begin{equation}
\begin{split}
 P(\hbox{some bad prefix in the target})
 &\le C\sum_{k\ge s}\sum_{l=k+1}^{L}
 e^{2(l-k)+\frac12(l\wedge(J-l))^{1/4}}
 e^{-2l-(l\wedge(J-l))^{1/4}}\\
 &\le J^{-2\beta+o(1)}.                                          \end{split}
\label{eq:tu-55}
\end{equation}
The direct lattice estimates \eqref{eq:ct-transfer-45a}--\eqref{eq:ct-transfer-45e}, for both the representative
count and the probability of a crossing at one center, apply through the
source-shell range \(k\le C_0\log J\).

\smallskip\noindent
\underline{\textit{Step 2.}}\quad Use the source-inclusive endpoint estimate.
Fix an original cell with \(s\le k\le C_0\log J\), where its source index
is \(k=k(y)\) in \eqref{eq:tu-54a}. The extension to \(\sigma_y\) makes
all its radial interfaces centered at \(y\), as required by
Lemma~\ref{lem:buffered-transfer}; our choice of \(h\) satisfies
\(h/\log J\to\infty\) and \(h=o(J)\). On the complement of the crossing
event in Step 1, its prefix satisfies the barrier \eqref{eq:tu-52} and
hence the no-crossing event in \eqref{eq:ct-transfer-41}.
Put \(Y=\sqrt{2T^S_{y,L}}\), and use the same small cutoff
\(\epsilon_0=\epsilon\) as in Lemma~\ref{lem:terminal-feynman-kac}. Take
\(\epsilon_0L\le q\le B_L+1\). With \(p=B_L+1-q\), the bound
\eqref{eq:ct-transfer-41} gives
\begin{equation}
 P(\hbox{prefix good},\,Y\in I_q)
 \le C(k+1)^C(1+p)L^{-2}\exp\{-q^2/(2L)\}.                  \label{eq:tu-58}
\end{equation}
Here \(I_q=[q,q+1]\), and \(B_L=B_L^J\) in that lemma because
\(L=J-h\). The estimate already includes the source population and its
last death decision; no conditioning on a source height is needed.

\smallskip\noindent
\underline{\textit{Step 3.}}\quad Combine the traversal and terminal costs.
The complementary endpoint range is controlled directly by the terminal
tilt.  If
\(Y<\epsilon_0L\), then \(b\le\epsilon_0^2L^2/2+O(L)\), and the saturated
line of \eqref{eq:tu-51}, uniformly in the radial word, gives
\begin{equation}
 P(\hbox{terminal mark}\mid w)
 \le C e^{-2L}J^c
       \exp\{\epsilon_0^2L/2-\kappa J^2/h+O(1)\}.            \label{eq:tu-58a-2}
\end{equation}
After summing this over at most \(Ce^{2L}\) original cells, the result is
\(o(J^{-A})\) for every fixed \(A\), because \(h=o(J)\), after fixing
\(\epsilon_0\) sufficiently small.  This is why neither \eqref{eq:ct-external-29} nor \eqref{eq:ct-transfer-41}
was claimed in the extinction range.

For the number \(b=T_L+O(1)\) of completed outward pieces in the band
\(I_q\),
\[
       b=q^2/2+O(L).
\]
Since $q\ge\epsilon_0L$, uniformly in this band the actual terminal
gap satisfies $B_L+1-\sqrt{2b}=p+O(1)$. The bounded shift is absorbed
by the same quadratic inequality used to choose a common $p_*$ above.
Conditional on the radial word, Lemma~\ref{lem:terminal-feynman-kac} applies;
the start/end observation at the end of that lemma shows that all visits
to \(V_y\) belong to its completed pieces.  Multiply
\eqref{eq:tu-58} by \eqref{eq:tu-51}.  Since \(b=q^2/2+O(L)\), the combined endpoint cost is
\[
 \exp\left\{-\frac{q^2}{2L}+\frac bL\right\}=e^{O(1)}.
\]
Thus the cancellation is uniform throughout the central range. The remaining ballot factor
\(1+p\) is summable because of the additional terminal decay:
\begin{equation}
 \sum_{0\le p\le B_L+1}(1+p)
 \exp\left\{-\kappa\min\left(
          \frac{(p-p_*)^2}{h},\frac{J^2}{h}\right)\right\}
       =J^{o(1)}.                                             \label{eq:tu-59}
\end{equation}
Indeed the nonsaturated Gaussian sum is
\[
 O\bigl((1+|p_*|)\sqrt h+h\bigr)=J^{o(1)},
\]
while its saturated complement contributes
\(O(J^2)e^{-\kappa J^2/h}=o(1)\).  The small-\(Y\) part has the
saturated factor in \eqref{eq:tu-51}.  Thus, uniformly
over all endpoint bands and all radial words,
\begin{equation}
 P(\hbox{this original cell is good and marked})
       \le (k+1)^Ce^{-2L}J^{c-2+o(1)}.                        \label{eq:tu-60}
\end{equation}
The terminal maximum has already included all sites of the original
cell, so the remaining union bound is over the original cells.

There are \(O(e^{2(L-k)})\) original cells in shell \(k\).  Summing \eqref{eq:tu-60}
and using \eqref{eq:tu-54} yields
\begin{equation}
 \sum_{k=s}^{C_0\log J}e^{2(L-k)}
       (k+1)^Ce^{-2L}J^{c-2+o(1)}
       \le J^{-2\beta+c-2+o(1)}.                              \label{eq:tu-61-2}
\end{equation}

\smallskip\noindent
\underline{\textit{Step 4.}}\quad Treat cells near the starting point.
It remains to treat \(k>C_0\log J\). For a lattice site in shell \(k\),
Green-function identities and Lemma~\ref{lem:elementary-walk-estimates} give
\[
 P_0(H_x<\sigma_y)\le C(k+1)/J
\]
and, conditionally on the hit,
\[
 P_x(L_{\sigma_y}(x)\ge u_{J,c})
       \le Ce^{-2J}J^c.
\]
There are \(O(e^{2J-2k})\) sites in that shell.  Their total contribution
is
\begin{equation}
       J^{c-1-2C_0+o(1)}.                                    \label{eq:tu-62-2}
\end{equation}
Choose \(C_0\) after \(A,c\) to make \eqref{eq:tu-62-2} \(O(J^{-A})\). The
barrier-crossing bound \eqref{eq:tu-55} is absorbed by \eqref{eq:tu-61-2} because \(c>2\).
These two estimates and the sitewise remainder therefore give \eqref{eq:tu-53}.  The
word-cap and digital row errors are superpolynomial by
Lemma~\ref{lem:buffered-transfer} and are included in \(O(J^{-A})\).
\end{proof}

\section{The terminal maximum and the lower bound}
\label{sec:terminal-lower}

The coarse construction stops at depth $L=J-h$ and produces a cell
with $b=2L^2-2L\log L+O(L)$ completed terminal pieces.  Their mean
occupation, about $gb$, misses a contribution of order $Jh$ from the
last $h$ logarithmic scales.  Maximizing over the terminal disk recovers
this contribution: after conditioning on the entrance and exit pairs,
the pieces are independent, and their normalized centered occupation field has
covariance close to $2g$ times the killed Green function.  A Gaussian
approximation and the discrete Gaussian free field maximum then give a
gain of $2\sqrt2\,g\sqrt b\,h$, which restores the missing depth.

We prove this estimate for one fixed cell before combining it with
coarse-root existence.  Uniform conditional failure bounds allow us to
sum over the candidates and obtain a disk maximum with positive
probability.  Independent walk segments then yield the almost-sure
lower bound at deterministic times.

\subsection{Conditional occupation in one terminal disk}

Recall that $D_y=D(y,eM)$ is the killing disk,
$V_y=D(y,M/2)$ is its core, and $X_i(x)$ is the occupation of $x$
by the $i$th completed bridge.  Write $G=G_{D_y}$ and retain the
conditional moments from Section~\ref{sec:terminal-upper}:
\[
 m_x(\omega)=E^\omega X(x),\qquad
 q_{x,x'}(\omega)=E^\omega[X(x)X(x')],\qquad \omega=(a,e).
\]
Here $a$ is the entrance vertex, $e$ is the directed exit edge, and
$\Lambda_M(a,e)=\lambda_A(a)H(a,e)$ is the reference endpoint law.
As before, $\Lambda_M f=\sum_{a,e}\Lambda_M(a,e)f(a,e)$ denotes
its average.  We need the empirical means and second moments to be
close to these reference averages for every site and pair of sites.
The terminal scale below is chosen so that this simultaneous control
and the final error both fit within the $J\log J$ margin.

\begin{lemma}[The terminal maximum]
\label{lem:terminal-maximum-lower}
Fix $1<\xi<2$ and put
\[
 h=(\log J)^\xi,\qquad M=e^h,\qquad L=J-h.
\]
Suppose an admissible centered block word has $G_0\le m_0$ blocks and
$b$ completed terminal pieces, where
\begin{equation}
 b=2L^2-2L\log L+O(L)
 \label{eq:terminal-piece-count}
\end{equation}
with a uniform remainder constant. Put $t_J=\log J/(J\log\log J)$.
Call the endpoint realization
\emph{moment regular} if, for every $x,x'\in V_y$,
\begin{equation}
 \begin{split}
 \left|\frac1b\sum_{i\le b}m_x(\omega_i)-\Lambda_M m_x\right|
 &\le 2t_J,\\
 \left|\frac1b\sum_{i\le b}q_{x,x'}(\omega_i)
                    -\Lambda_Mq_{x,x'}\right|
 &\le 2t_J\bigl(1+G(x,x')\bigr).
 \end{split}
 \label{eq:terminal-moment-regularity}
\end{equation}
Uniformly over these words,
\begin{equation}
 P(\text{moment regularity fails}\mid w)
 \le CM^4e^{-cbt_J^2}=o(J^{-A})
 \label{eq:terminal-moment-failure}
\end{equation}
for every fixed $A>0$.

Condition on the intrinsic sigma-field $\mathcal R_y$ defined in
Section~\ref{sec:continuum-transfer}. It records the exterior pieces,
the word, and every entrance and directed-exit pair, while erasing the
completed bridges and their durations.
For every moment-regular realization, under the conditional law given
$\mathcal R_y$,
\begin{equation}
 \max_{x\in V_y}\sum_{i\le b}X_i(x)
 =gb+2\sqrt2\,g\sqrt b\,h
 +O_P\left(J\sqrt h+\frac{J\log J}{\log\log J}\right).
 \label{eq:terminal-maximum-expansion}
\end{equation}
The remainder is uniform over such realizations.  In particular, for
every fixed $\eta>0$, the conditional probability that this maximum
is at least $u_{J,2+\eta}$ tends to one uniformly.
\end{lemma}

\begin{proof}
All probabilities, moments, and covariances of bridge interiors in
this proof are conditional on $\mathcal R_y$.  We will show that the
normalized centered field has maximum
$2\sqrt2\,gh+O_P(\sqrt h)$.  Multiplication by $\sqrt b$ and
restoration of the means then give
\eqref{eq:terminal-maximum-expansion}; the final calculation checks
that its deterministic part reaches the required level.

\smallskip\noindent
\underline{\textit{Step 1.}}\quad Conditional moments and their common center.
Fix the entrance and directed-exit pairs $(a_i,e_i)_{i\le b}$.
The erased occupation vectors are independent killed bridges under
the conditional law.  With $H(a,e)$ denoting the exit-edge probability
from $a$, the one-visit and two-visit decompositions give
\begin{equation}
 E^{a,e}X(x)=\frac{G(a,x)H(x,e)}{H(a,e)}
 \label{eq:terminal-exact-mean}
\end{equation}
and
\begin{equation}
 \begin{split}
 E_a[X(x)X(x');E=e]
 &=G(a,x)G(x,x')H(x',e)\\
 &\quad+G(a,x')G(x',x)H(x,e)
 -\mathbf1_{\{x=x'\}}G(a,x)H(x,e).
 \end{split}
 \label{eq:terminal-exact-second-moment}
\end{equation}
The subtraction accounts for the visit counted in both orders when
$x=x'$.  Dividing \eqref{eq:terminal-exact-second-moment} by $H(a,e)$
gives $q_{x,x'}(a,e)$.

To apply the endpoint concentration estimate, first normalize the
two moment functions.  The fixed-ratio Harnack estimates yield
\begin{equation}
 \|m_x/C\|_\infty\le1,\qquad
 \left\|\frac{q_{x,x'}}{C(1+G(x,x'))}\right\|_\infty\le1
 \label{eq:terminal-normalized-moments}
\end{equation}
uniformly in $x,x'\in V_y$.  These are exactly the functions in
the finite Green class \eqref{eq:tu-47i}, whose exit-edge averages are
\eqref{eq:tu-43a}--\eqref{eq:tu-43b}.  Thus the word concentration
estimate \eqref{eq:tu-49} applies to at most $CM^4$ functions.
Its deterministic bias and likelihood correction are small enough:
admissibility gives $G_0\le m_0$ and $Q\le J^3$, while the
choice $h=(\log J)^\xi$ with $\xi>1$ makes $M=e^h$ grow faster
than every power of $J$.  Hence
\begin{equation}
 G_0/b+\varepsilon_M+Q/M=o(t_J),\qquad \eta_w^*=O(1).
 \label{eq:terminal-screen-errors}
\end{equation}
Apply \eqref{eq:tu-49} with $t=t_J/C_1$, where $C_1$ is a sufficiently large fixed
multiple of the normalization constant in \eqref{eq:tu-47i}.  After restoring
the normalizations in \eqref{eq:terminal-normalized-moments}, the
tolerances are those in \eqref{eq:terminal-moment-regularity}.  Thus
\begin{equation}
 \begin{split}
 P(\text{\eqref{eq:terminal-moment-regularity} fails}\mid w)
 &\le CM^4\exp\left\{-c\frac{\log^2J}{(\log\log J)^2}\right\}\\
 &=o(J^{-A})
 \end{split}
 \label{eq:terminal-screen-union-bound}
\end{equation}
for every fixed $A>0$.  Indeed, $\log M^4=4h$, whereas
$bt_J^2\asymp\log^2J/(\log\log J)^2$; the latter dominates
both $h$ and $\log J$ because $\xi<2$.  The estimate is uniform
over the normalized reset kernels, which are integrated out in the
conditional endpoint law.  This proves
\eqref{eq:terminal-moment-failure}.  The smaller terminal scale is
needed here because all pairs of sites are screened simultaneously;
the upper bound used the one-point exponential estimate
\eqref{eq:tu-50} before its spatial union bound.

We next identify the reference averages, which determine the mean
and covariance of the occupation field.  Multiplying each conditional
moment by $\Lambda_M(a,e)=\lambda_A(a)H(a,e)$ cancels its
denominator $H(a,e)$.  Summing over $e$ uses
$\sum_eH(x,e)=1$; averaging the remaining entrance factor gives
$d_x=\sum_a\lambda_A(a)G(a,x)$ from \eqref{eq:tu-44}.
The Green comparison \eqref{eq:tu-45}--\eqref{eq:tu-46} therefore yields
\begin{equation}
 \begin{split}
 \Lambda_M m_x&=d_x,\\
 \Lambda_Mq_{x,x'}
 &=d_xG(x,x')+d_{x'}G(x',x)-\mathbf1_{\{x=x'\}}d_x,\\
 \sup_{x\in V_y}|d_x-g|&\le C\varepsilon_M.
 \end{split}
 \label{eq:terminal-common-moments}
\end{equation}
In particular, a moment-regular realization satisfies
\begin{equation}
 \max_{x\in V_y}
 \left|\frac1b\sum_{i\le b}E^{\omega_i}X_i(x)-g\right|
 \le Ct_J+O(\varepsilon_M).
 \label{eq:terminal-conditional-mean}
\end{equation}
Center each bridge and normalize the sum:
\[
 \widetilde X_i(x)=X_i(x)-m_x(\omega_i),\qquad
 U_x=b^{-1/2}\sum_{i\le b}\widetilde X_i(x).
\]
Conditional independence gives the covariance explicitly as
\[
 \operatorname{Cov}(U_x,U_{x'})
 =\frac1b\sum_{i\le b}
   \bigl(q_{x,x'}(\omega_i)-m_x(\omega_i)m_{x'}(\omega_i)\bigr).
\]
The moment screen replaces the average of $q_{x,x'}$ by its
reference value with error $O(t_J(1+h))=o(1)$, since
$\sup_{x,x'}G(x,x')\le Ch$.  In
\eqref{eq:terminal-common-moments}, replacing $d_x,d_{x'}$ by
$g$ costs $O(\varepsilon_Mh)=o(1)$, and symmetry gives
$gG(x,x')+gG(x',x)=2gG(x,x')$.  The diagonal correction and
the average of $m_x(\omega_i)m_{x'}(\omega_i)$ are bounded by
\eqref{eq:terminal-normalized-moments}.  Consequently
\begin{equation}
 \max_{x,x'\in V_y}
 \left|\operatorname{Cov}(U_x,U_{x'})-2gG_{D_y}(x,x')\right|
 \le C.
 \label{eq:terminal-covariance-comparison}
\end{equation}
Thus the reference averages give a nearly constant mean $g$ and
a covariance equal to $2gG$ up to a bounded error.  These are the
two inputs needed for the Gaussian approximation and comparison.

\smallskip\noindent
\underline{\textit{Step 2.}}\quad Approximation of the maximum by a Gaussian maximum.
The number of coordinates is $P=|V_y|=e^{2h+O(1)}$, whereas there
are only $b\asymp J^2$ independent vectors.  We therefore need an
approximation whose dimension dependence is logarithmic.

Let $Y_i=(Y_i(x):x\in V_y)$ be independent centered Gaussian
vectors with the respective conditional covariances of
$\widetilde X_i$, and set
\[
 \Gamma_x=b^{-1/2}\sum_{i\le b}Y_i(x).
\]
Then $\Gamma$ has the conditional covariance of $U$.
Chernozhukov--Chetverikov--Kato \cite[Theorem~3.1]{CCK2016},
applied under the conditional bridge law, gives, for every Borel set
$A\subset\mathbb R$ and $\delta>0$,
\begin{equation}
 \begin{split}
 P\bigl(\max_{x\in V_y}U_x\in A\bigr)
 &\le P\bigl(\max_{x\in V_y}\Gamma_x\in A^{C_7\delta}\bigr)\\
 &\quad+\frac{C_8\log^2P}{\delta^3\sqrt b}
   \{L_b+M_{b,X}(\delta)+M_{b,Y}(\delta)\}.
 \end{split}
 \label{eq:terminal-cck}
\end{equation}
Here $A^r=\{s:\operatorname{dist}(s,A)\le r\}$, the constants
are universal, and the error depends on the following third moments:
\[
 \begin{split}
 L_b&=\max_{x\in V_y}\frac1b\sum_{i\le b}
                         E^{\omega_i}|\widetilde X_i(x)|^3,\\
 M_{b,X}(\delta)
 &=\frac1b\sum_{i\le b}E^{\omega_i}\left[
   \max_{x\in V_y}|\widetilde X_i(x)|^3;
   \max_{x\in V_y}|\widetilde X_i(x)|>
                     \frac{\delta\sqrt b}{\log P}\right].
 \end{split}
\]
The definition of $M_{b,Y}$ is the same with $Y_i$ in place of
$\widetilde X_i$ and expectation under its Gaussian law.
We will use $\delta=1$, so it remains to bound these moments
and the maximum of $\Gamma$.

A bridge reaches a fixed core site with probability of order at
most $h^{-1}$; conditional on reaching it, its number of visits has
an exponential tail on scale $h$.  Retaining both factors makes the
third-moment error small enough.  The rank-one identity
\eqref{eq:tu-42} gives this tail estimate directly.  Indeed, at $\theta=c_0/h$, with $c_0>0$ fixed
and sufficiently small, \eqref{eq:tu-39} gives $r_\theta\le C/h$, and hence
\[
 E^\omega(e^{\theta X(x)}-1)
 =r_\theta m_x(\omega)\le C/h.
\]
For $s\ge h$, exponential Markov's inequality gives
$P^\omega(X(x)>s)\le Ch^{-1}e^{-cs/h}$.  To see the same scale
for smaller $s$, the generating function in \eqref{eq:tu-42} identifies
$X(x)$ as zero with probability $1-m_x(\omega)/G(x,x)$ and,
otherwise, as a geometric random variable of mean $G(x,x)$.
Since $G(x,x)\asymp h$ on $V_y$, we obtain, uniformly in the
endpoint pair,
\begin{equation}
 P^\omega(X(x)>s)\le Ch^{-1}e^{-cs/h},\qquad
 E^\omega|X(x)-E^\omega X(x)|^3\le Ch^2.
 \label{eq:terminal-bridge-tails}
\end{equation}
Here and below $s\ge0$.  Integrating the tail proves the moment
bound, and therefore $L_b=O(h^2)$.

For $\delta=1$, the truncation threshold is
\[
 T=\frac{\sqrt b}{\log P}\asymp\frac Jh.
\]
A union bound over $P$ coordinates, followed by integration of
\eqref{eq:terminal-bridge-tails}, gives the truncated third moment. To
make the truncation explicit, put
$V_i=\max_{x\in V_y}|\widetilde X_i(x)|$. Since $P\le Ce^{2h}$ and
$T\asymp J/h\to\infty$, \eqref{eq:terminal-bridge-tails} implies
$P(V_i>t)\le CP h^{-1}e^{-ct/h}$ for $t\ge T$. Therefore
\[
\begin{aligned}
 E[V_i^3;V_i>T]
 &=T^3P(V_i>T)+3\int_T^\infty t^2P(V_i>t)\,dt\\
 &\le CP h^{-1}(T^3+hT^2+h^2T+h^3)e^{-cT/h}.
\end{aligned}
\]
Here $T/h\asymp J/h^2$ and $\log P=O(h)$, which gives
\begin{equation}
 \frac1b\sum_{i\le b}E^{\omega_i}\left[
   \max_{x\in V_y}|\widetilde X_i(x)|^3;
   \max_{x\in V_y}|\widetilde X_i(x)|>T\right]
 \le \exp\{-cJ/h^2+Ch\}.
 \label{eq:terminal-truncated-third-moment}
\end{equation}
The polynomial factors are absorbed by the negative exponent,
since $J/h^2$ dominates $h$ and $\log J$.
The matching Gaussian vectors have coordinate variances at most
$Ch$, by the second derivative of \eqref{eq:tu-42}.  Their
truncated third-moment contribution is bounded by
$\exp\{-cJ^2/h^3+Ch\}$ after the same union bound.  Finally,
$\log^2P/\sqrt b=O(h^2/J)$ and $L_b=O(h^2)$, so the
error in \eqref{eq:terminal-cck} is at most
\begin{equation}
 O(h^4/J)+\exp\{-cJ/h^2+Ch\}=o(1).
 \label{eq:terminal-cck-error}
\end{equation}
All estimates depend on the endpoint data only through the uniform
bounds already established.

\smallskip\noindent
\underline{\textit{Step 3.}}\quad The Gaussian maximum.
We now compare the Gaussian field $\Gamma$ from Step~2 with
$\sqrt{2g}\,\phi$, where $\phi$ is the zero-boundary discrete
Gaussian free field in $D_y$:

\[
 E[\phi_x\phi_{x'}]=G_{D_y}(x,x').
\]
The extremal-process result of Biskup--Louidor
\cite[(1.2), (1.6), and Theorem~2.1]{BiskupLouidor2018}, together
with its stated consequence for maxima on open subsets following
(1.8), gives tightness of the maximum on a fixed inner subdisk after
centering by
\[
 m_M=2\sqrt g\log M-\frac34\sqrt g\log\log M.
\]
The digital disks here approximate a disk, and $V_y$ is a fixed
nonempty subdisk strictly inside it.  In particular,
\begin{equation}
 \max_{x\in V_y}\phi_x=2\sqrt g\,h+O_P(\log h).
 \label{eq:terminal-dgff-maximum}
\end{equation}
Only this localization, rather than the full limiting point process,
is used below.

To pass to expectations, convergence in distribution alone is
insufficient.  The tightness just stated places every median of the
maximum at $m_M+O(1)$.  Its maximal coordinate variance is $O(h)$,
so Gaussian concentration places the mean within $O(\sqrt h)$ of
a median.  Therefore
\begin{equation}
 E\max_{x\in V_y}\phi_x=2\sqrt g\,h+O(\sqrt h).
 \label{eq:terminal-dgff-mean}
\end{equation}

The covariance error in \eqref{eq:terminal-covariance-comparison}
has no sign, so we compare expected maxima by Gaussian interpolation.
The following smooth approximation to the maximum makes a uniform
entrywise covariance error sufficient.  For $\lambda>0$, define
\[
 F_\lambda(z)=\lambda^{-1}\log\sum_{x\in V_y}e^{\lambda z_x}.
\]
If $p_x=e^{\lambda z_x}/\sum_{x'}e^{\lambda z_{x'}}$, then
\[
 \partial_{xx'}F_\lambda
 =\lambda(p_x\mathbf1_{\{x=x'\}}-p_xp_{x'}),\qquad
 \sum_{x,x'}|\partial_{xx'}F_\lambda|\le2\lambda.
\]
Gaussian interpolation between $\Gamma$ and $\sqrt{2g}\,\phi$
therefore gives
\[
 \begin{aligned}
 &\left|EF_\lambda(\Gamma)-EF_\lambda(\sqrt{2g}\,\phi)\right|\\
 &\quad\le\frac12\max_{x,x'}\left|
   \operatorname{Cov}(\Gamma_x,\Gamma_{x'})-2gG(x,x')\right|
       \sup_z\sum_{x,x'}|\partial_{xx'}F_\lambda(z)|\\
 &\quad\le C\lambda.
 \end{aligned}
\]
Since
\[
 0\le F_\lambda(z)-\max_xz_x\le\frac{\log P}{\lambda},
\]
the difference of the two expected maxima is bounded by
$C\lambda+2\log P/\lambda$.  Balancing these errors with
$\lambda\asymp\sqrt{\log P}$ yields
\begin{equation}
 \left|E\max_x\Gamma_x-E\max_x\sqrt{2g}\,\phi_x\right|
 \le C\sqrt{\log P}.
 \label{eq:terminal-gaussian-mean-comparison}
\end{equation}
Both fields have maximal coordinate variance $O(h)$.  Combining
Gaussian concentration with
\eqref{eq:terminal-dgff-mean}--\eqref{eq:terminal-gaussian-mean-comparison}
gives
\begin{equation}
 \max_x\Gamma_x=2\sqrt2\,g h+O_P(\sqrt h+\log h)
             =2\sqrt2\,g h+O_P(\sqrt h).
 \label{eq:terminal-gaussian-maximum}
\end{equation}

Apply \eqref{eq:terminal-cck} to each of the two half-lines.  For
any $K>0$, the probability that $\max_xU_x$ is below
$2\sqrt2\,gh-K\sqrt h$ is bounded by the corresponding Gaussian
lower-tail probability with its threshold increased by $C_7$, plus
the error in \eqref{eq:terminal-cck-error}.  The upper tail is bounded
by the Gaussian upper tail with its threshold decreased by $C_7$,
plus the same error.  Equation~\eqref{eq:terminal-gaussian-maximum}
thus transfers to $\max_xU_x$, uniformly in the regular endpoint
data.  This argument compares distributions; it requires no
pathwise coupling of the maxima.

\smallskip\noindent
\underline{\textit{Step 4.}}\quad Restoring the means and the terminal depth.
The conditional means are not exactly constant in $x$, but
\eqref{eq:terminal-conditional-mean} gives
\[
 \sup_{x\in V_y}\left|\sum_{i\le b}m_x(\omega_i)-gb\right|
 \le Cb(t_J+\varepsilon_M)
 =O\left(\frac{J\log J}{\log\log J}\right).
\]
Using $\sum_iX_i(x)=\sum_im_x(\omega_i)+\sqrt b\,U_x$, we have
\[
 \left|\max_{x\in V_y}\sum_{i\le b}X_i(x)
       -gb-\sqrt b\max_{x\in V_y}U_x\right|
 \le\sup_{x\in V_y}\left|\sum_{i\le b}m_x(\omega_i)-gb\right|.
\]
The centered maximum estimate from Step~3 and $\sqrt b=O(J)$
now prove \eqref{eq:terminal-maximum-expansion}.

Finally, \eqref{eq:terminal-piece-count} gives
\begin{equation}
 \begin{split}
 gb+2\sqrt2\,g\sqrt b\,h
 &=2gJ^2-2gJ\log J+O(h^2+h\log J+J).
 \end{split}
 \label{eq:terminal-restored-depth}
\end{equation}
Indeed, \eqref{eq:terminal-piece-count} implies
$\sqrt b=\sqrt2L-(\log L)/\sqrt2+O(1+(\log L)^2/L)$.
Thus the terminal gain is $4gLh+O(h\log L+h)$, while
$gb=2gL^2-2gL\log L+O(L)$.  Substituting $L=J-h$
uses
\[
 2gL^2+4gLh=2gJ^2-2gh^2,\qquad
 L\log L=J\log J+O(h\log J),
\]
which gives \eqref{eq:terminal-restored-depth}.  This is how
the terminal maximum restores the contribution lost by stopping the
coarse construction at $L$.
Since $\xi<2$,
\[
 J\sqrt h+\frac{J\log J}{\log\log J}
 +h^2+h\log J+J=o(J\log J).
\]
The level in \eqref{eq:terminal-restored-depth} exceeds
$u_{J,2+\eta}$ by $\eta gJ\log J+o(J\log J)$, which proves
the final assertion.
\end{proof}

\subsection{A positive probability of a large disk maximum}
\label{sec:disk-lower}

The terminal estimate applies to one fixed cell under its own
coarse conditioning.  We cannot simply select a coarse root and then
apply it: the selection may reveal bridge interiors of other cells.
Instead, we sum the failure probabilities over all candidate roots.
The bounded expected number of roots makes this sum tend to zero,
even though their terminal disks may overlap.

\begin{proposition}[The disk maximum]
\label{prop:disk-maximum-lower}
For every fixed $\eta>0$, there is $p_\eta>0$ such that, for all
sufficiently large $J$,
\begin{equation}
 P\left(M_{\tau_{e^J}}\ge u_{J,2+\eta}\right)\ge p_\eta.
 \label{eq:disk-maximum-positive-probability}
\end{equation}
\end{proposition}

\begin{proof}
Take $h=(\log J)^\xi$, $1<\xi<2$, and $L=J-h$.  Apply the lower-root
construction \eqref{eq:ct-external-32}--\eqref{eq:ct-external-38} at depth $L$, with terminal physical radius
$M=e^h$.  Restrict the centers to a fixed compact subdisk so that
their enlarged terminal domains are contained in $D(0,e^J)$.
This keeps a fixed positive fraction of the available area, and the
estimates are uniform on the restricted set.  The endpoint band in
\eqref{eq:ct-external-37}, with $\rho_L=2-(\log L)/L$, is
\[
 \sqrt{2T_L}\in[2L-\log L+z_0,\,2L-\log L+z_0+C_*].
\]
Squaring gives the completed-piece count
$b=2L^2-2L\log L+O(L)$ in
\eqref{eq:terminal-piece-count}.

Lemma~\ref{lem:buffered-transfer} transfers the probability of
existence of a coarse root directly from Brownian motion; the pair
estimate is used on the Brownian side.  At each root, the terminal
pieces are ordered separately within the $m_0$ source intervals.
The inter-source connectors are exposed and omitted from the
occupation sums.  Their occupation is nonnegative, so omitting it
preserves a lower bound for the full-walk maximum.
For the lattice coarse-root count $Z_L^S$, the count assertion of
that lemma gives
\begin{equation}
 P(Z_L^S>0)\ge p_0,\qquad EZ_L^S\le C.
 \label{eq:disk-root-count}
\end{equation}

We first check that imposing moment regularity loses only $o(1)$
in the probability of root existence.  Recall that the lattice event
$I_y^{S,\circ}$ retains only the radial barrier and terminal band;
the Brownian angular screens were dropped in its definition.
Thus it is determined by the complete radial words.  The scalar
radial-word comparison \eqref{eq:ct-smooth-39d} and Rosen's
Appendix Theorem~9.1(a), as used in
\eqref{eq:ct-transfer-47cprime}, give
\begin{equation}
 P(I_y^{S,\circ})\le Ce^{-2L},\qquad
 \sum_yP(I_y^{S,\circ})=EZ_L^S\le C,
 \label{eq:disk-unscreened-count}
\end{equation}
where the sum is over the deterministic net of $O(e^{2L})$ centers.
For every complete radial word realizing $I_y^{S,\circ}$,
\eqref{eq:terminal-moment-failure} bounds failure of moment
regularity by the same $\epsilon_J=o(J^{-A})$.  Consequently,
\begin{equation}
 \begin{split}
 &E\sum_y\mathbf1_{I_y^{S,\circ}}
       \mathbf1_{\{\text{moment regularity fails at }y\}}\\
 &\quad=\sum_y\sum_{w:\,w\text{ realizes }I_y^{S,\circ}}
       P(w)P(\text{failure at }y\mid w)\\
 &\quad\le\epsilon_J\sum_yP(I_y^{S,\circ})
 =\epsilon_JEZ_L^S=o(1).
 \end{split}
 \label{eq:disk-irregular-roots}
\end{equation}
The radial nature of $I_y^{S,\circ}$ is needed for this averaging:
the endpoint failure estimate is conditional on $w$, so its bound
must be weighted by $P(w)$.  Equations
\eqref{eq:disk-root-count} and \eqref{eq:disk-irregular-roots}
therefore show that a moment-regular lattice root exists with
probability at least $p_0-o(1)$.

For a fixed root $y$, use its intrinsic erasure sigma-field $\mathcal R_y$.
The event $\mathcal G_y$ that $y$ is a moment-regular
coarse root is $\mathcal R_y$-measurable.  Given this sigma-field,
the erased pieces have the independent killed bridge laws used in
Lemma~\ref{lem:terminal-maximum-lower}.  Let
\[
 \mathcal A_y=\left\{\max_{x\in V_y}\sum_{i\le b}X_i(x)
                       \ge u_{J,2+\eta}\right\}.
\]
The uniform conclusion of that lemma gives a deterministic
$\widetilde\epsilon_J\downarrow0$ such that
\begin{equation}
 P(\mathcal G_y\cap \mathcal A_y^c)
 =E[\mathbf1_{\mathcal G_y}P(\mathcal A_y^c\mid\mathcal R_y)]
 \le\widetilde\epsilon_JP(\mathcal G_y).
 \label{eq:disk-fixed-root-failure}
\end{equation}
Consequently
\begin{equation}
 \begin{split}
 P(\exists y:\mathcal G_y\cap \mathcal A_y)
 &\ge P(\exists y:\mathcal G_y)-\sum_yP(\mathcal G_y\cap \mathcal A_y^c)\\
 &\ge p_0-o(1)-\widetilde\epsilon_J EZ_L^S
 \ge p_0/2
 \end{split}
 \label{eq:disk-successful-root}
\end{equation}
for all sufficiently large $J$.  Each summand uses the intrinsic
bridge disintegration for its own cell; the union bound does not
require disjoint terminal disks.  On the event in
\eqref{eq:disk-successful-root}, the full local-time maximum is at
least the terminal maximum of a successful cell.  This proves
\eqref{eq:disk-maximum-positive-probability}.
\end{proof}

\subsection{An almost-sure lower bound at deterministic times}
\label{sec:deterministic-lower}

The disk estimate gives one attempt with probability bounded away
from zero.  We make $(\log N)^a$ independent attempts within the
first $N$ increments.  Each attempt has a smaller time budget, so its
logarithmic radius decreases by about $(a/2)\log\log N$.
Choosing $a$ small keeps the resulting loss below the available
$J\log J$ margin, while the probability that all attempts fail is
summable.

\begin{proposition}[The deterministic-time maximum]
\label{prop:deterministic-maximum-lower}
Let $N_j=\lfloor e^{2j}\rfloor$.  For every $\eta>0$, almost surely,
\[
 M_{N_j}\ge u_{j,2+\eta}
\]
for all sufficiently large $j$.
\end{proposition}

\begin{proof}
Reserve part of the target margin for shortening the independent
blocks: first fix $0<\delta<\eta$, and then choose $a>0$ with
$\delta+2a<\eta$.  Proposition~\ref{prop:disk-maximum-lower}
gives a disk-success probability $p_\delta>0$.  By
Lemma~\ref{lem:elementary-walk-estimates}, choose a fixed $C$
large enough that
\[
 \sup_R P_0(\tau_R>CR^2)\le p_\delta/2.
\]
For the walk started at the center of a radius-$R$ disk,
\[
 P\left(M_{\tau_R}\ge u_{\log R,2+\delta},\ \tau_R\le CR^2\right)
 \ge p_\delta-P(\tau_R>CR^2)\ge p_\delta/2.
\]
Translation invariance therefore gives the same success probability
$p=p_\delta/2$ for a segment of length $CR^2$ from any starting
site, uniformly for sufficiently large $R$.

Partition the first $N_j$ increments into
\[
 q_j=\lfloor(\log N_j)^a\rfloor
\]
disjoint blocks of length $m_j=\lfloor N_j/q_j\rfloor$, ignoring
the remainder.  Use the sites immediately after the increments in
each block to define its within-block local times.  The translated
block paths depend on disjoint increment sets and are independent.
Their local times count disjoint sets of observation times, so each
block maximum is bounded by $M_{N_j}$.  Changing the endpoint
convention changes a local time by at most a bounded amount, which
the strict margin $\delta+2a<\eta$ absorbs.
Choose $R_j$ by
\[
 \log R_j=\frac12\log(m_j/C)
         =j-\frac a2\log j+O(1).
\]
The loss in logarithmic radius is therefore $(a/2)\log j+O(1)$.
Substituting this into the quadratic leading term gives
\[
 2g(\log R_j)^2
 =2gj^2-2agj\log j+O(j+(\log j)^2),
\]
while
$g(\log R_j)\log\log R_j=gj\log j+O(j+(\log j)^2)$.
Hence
\begin{equation}
 u_{\log R_j,2+\delta}
 =u_{j,\,2+\delta+2a+o(1)}
 \ge u_{j,2+\eta}
 \label{eq:deterministic-block-level}
\end{equation}
for all sufficiently large $j$.  The coefficient $2a$ is the
cost of splitting the time budget into $q_j$ blocks.  Each block
therefore succeeds at the target level with probability at least
$p$, and independence implies
\begin{equation}
 P(M_{N_j}<u_{j,2+\eta})
 \le(1-p)^{q_j}\le e^{-cj^a}.
 \label{eq:deterministic-failure-summable}
\end{equation}
The right-hand side is summable, so Borel--Cantelli proves the
assertion.
\end{proof}

\section{Escape below the critical scale}\label{sec:escape}
The localized disk estimate must exclude a favorite at every time in a block,
not just at its endpoints. Monotonicity of local times makes this possible:
use the global maximum at the left endpoint and the local time in the target
disk at the right endpoint.

\begin{proposition}[Escape below the critical scale]\label{prop:supercritical-escape}
For every \(\gamma>\tfrac12\), almost surely,
\begin{equation}
\liminf_{n\to\infty}
       \frac{R_n^-}{\sqrt n/(\log n)^\gamma}=\infty.          \label{eq:escape-80}
\end{equation}
\end{proposition}

\begin{proof}
Fix \(\gamma>1/2\) and a positive integer spatial multiplier \(A_0\).
Choose
\[
       0<\delta<\frac{2\gamma-1}{4}.
\]
Set \(N_j=\lfloor e^{2j}\rfloor\).
Proposition~\ref{prop:deterministic-maximum-lower} gives, for all
sufficiently large \(j\),
\begin{equation}
M_{N_j}\ge u_{j,2+\delta}.                             \label{eq:escape-81}
\end{equation}

Consider any \(n\in[N_j,N_{j+1}]\cap\mathbb N\). If
\(x\in\mathcal F_n\) lies in
\[
       B\left(0,A_0\frac{\sqrt n}{(\log n)^\gamma}\right),
\]
then monotonicity of local times and \eqref{eq:escape-81} give
\[
 L_{N_{j+1}}(x)\ge L_n(x)=M_n\ge M_{N_j}
       \ge u_{j,2+\delta}.
\]
Since \(n\le N_{j+1}\) and \(\log n\ge\log N_j\), the same site lies in
\begin{equation}
B\left(0,C_{A_0}e^{j+1}j^{-\gamma}\right)             \label{eq:escape-82}
\end{equation}
throughout the block.

Take
\[
       K_j=C_*e^{j+1}\sqrt{\log j},\qquad J'_j=\log K_j.
\]
By the maximal inequality in Lemma~\ref{lem:elementary-walk-estimates}, \(C_*\)
can be chosen so that
\begin{equation}
\sum_jP(\tau_{K_j}\le N_{j+1})<\infty.                 \label{eq:escape-83}
\end{equation}
For large \(j\), the ball \eqref{eq:escape-82} is contained in
\[
       B(0,K_j(J'_j)^{-\gamma}).
\]
Moreover \(J'_j=j+O(\log\log j)\), and the fixed extra coefficient
\(\delta\) gives
\begin{equation}
u_{j,2+\delta}\ge u_{J'_j,2+2\delta}                  \label{eq:escape-84}
\end{equation}
for all large \(j\), because
\[
 u_{j,2+\delta}-u_{J'_j,2+2\delta}
 =\delta g j\log j+O(j\log\log j)>0.
\]
Thus the extra coefficient $\delta$ absorbs the enlargement of the
stopping disk.

Choose independently an upper-error exponent \(A_{\rm err}>2\).
If \eqref{eq:escape-81} holds and the early exit in
\eqref{eq:escape-83} does not occur, any such favorite forces
\[
 \max_{x\in B(0,K_j(J'_j)^{-\gamma})}
       L_{\tau_{K_j}}(x)\ge u_{J'_j,2+2\delta}.
\]
Proposition~\ref{prop:localized-disk-upper}, with \(\beta=\gamma\)
and \(c=2+2\delta\), bounds the probability of this last event by
\begin{equation}
(J'_j)^{-2\gamma+2\delta+o(1)}+O(j^{-A_{\rm err}}).     \label{eq:escape-85}
\end{equation}
Our choice of \(\delta\) makes the power in \eqref{eq:escape-85} strictly smaller than
\(-1\). Hence \eqref{eq:escape-85} is summable. The lower bound
\eqref{eq:escape-81} holds eventually almost surely, and
Borel--Cantelli excludes both upper events and early exits eventually.
The block implication therefore proves that eventually
no favorite in the \(j\)-th block lies in the ball with multiplier \(A_0\).
Intersecting over \(A_0\in\mathbb N\) proves \eqref{eq:escape-80}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:precise-escape-rate}]
Propositions~\ref{prop:critical-recurrence} and
\ref{prop:supercritical-escape} give the two assertions for each fixed
exponent. Intersect the probability-one events for rational
$\gamma>1/2$ and for the single critical exponent $1/2$.
If $\gamma>1/2$ is real, choose a rational $q\in(1/2,\gamma)$; then
\[
 \frac{R_n^-}{a_\gamma(n)}
 =\frac{R_n^-}{a_q(n)}(\log n)^{\gamma-q}\longrightarrow\infty.
\]
For $\gamma\le1/2$, the inequality
$R_n^+/a_\gamma(n)\le R_n^+/a_{1/2}(n)$ gives the other assertion on the
same event. This proves the simultaneous formulation.
\end{proof}

\clearpage
\appendix
\section{Notation guide}\label{sec:notation}

We use $n$ for physical time and $L=J-h$ for the retained traversal
depth; $J$ and $h$ are the outer and terminal logarithmic radii.
The table collects notation used across subsections.

\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.18\textwidth}
 >{\raggedright\arraybackslash}p{.55\textwidth}
 >{\raggedright\arraybackslash}p{.23\textwidth}@{}}
\toprule
Symbol & Meaning & Where used \\
\midrule
\endhead
$L_n(x),M_n$ & Site local time and its spatial maximum. & Section~\ref{sec:introduction} \\
$\mathcal F_n,R_n^-,R_n^+$ & Favorite set and its nearest and farthest distances from the origin. & Section~\ref{sec:introduction} \\
$a_\gamma(n)$ & $\sqrt n/(\log n)^\gamma$. & Theorem~\ref{main:precise-escape-rate} \\
$g,u_{J,c}$ & $g=2/\pi$ and $u_{J,c}=2gJ^2-cgJ\log J$. & Both disk estimates \\
$D(x,r),\tau_r$ & Lattice disk and exit time from $D(0,r)$. & Section~\ref{sec:elementary} \\
$G_D$ & Green function for the walk killed on leaving $D$. & Sections~\ref{sec:elementary} and \ref{sec:terminal-upper} \\
$z,N,K$ & Geometric weight, $N=(1-z)^{-1}$ and clock with $P(K=n)=(1-z)z^n$. & Section~\ref{sec:recurrence} \\
$X_K^*,U_x$ & Priority-selected favorite and independent site priorities. & Lemma~\ref{lem:plateau-bijection} \\
$\sigma,\ell$ & First and last visits to the selected favorite. & Lemma~\ref{lem:plateau-bijection} \\
$\mathcal B,\tau_c$ & Exposed excursion/suffix tuple and terminal-arm killing time. & Lemma~\ref{lem:plateau-bijection} \\
$J,h,M,L$ & Outer logarithmic radius, terminal logarithmic radius, $M=e^h$, and retained traversal depth $L=J-h$. & Sections~\ref{sec:continuum-transfer}--\ref{sec:terminal-lower} \\
$r_j,\vartheta_j$ & Conformal radius $r_0e^{-j}$ and geodesic radius $2\arctan(r_j/2)$. & Section~\ref{sec:continuum-transfer} \\
$\rho_L,\alpha_{z,\pm}$ & Barrier slope $2-(\log L)/L$ and its upper/lower curved barriers. & Section~\ref{sec:continuum-transfer} \\
$F_L,k_y$ & Deterministic net of centers and a center's source shell. & Section~\ref{sec:continuum-transfer} \\
$T_{y,j}^{1,m_0}$ & Traversal count within the first $m_0$ complete source excursions. & Section~\ref{sec:continuum-transfer} \\
$I_y^\circ,S_y$ & Truncated Brownian root event and connector safety event. & Section~\ref{sec:continuum-transfer} \\
$\chi_y,\Psi_J$ & Centered conformal coordinate and dilated stereographic chart. & Section~\ref{sec:continuum-transfer} \\
$w,Q,G_0$ & Complete radial word, number of shell decisions, and number of nonempty source blocks. & Section~\ref{sec:terminal-upper} \\
$D_y,A_y,V_y,E_y$ & Terminal killing disk, entrance interface, core, and directed exit edges. & Section~\ref{sec:terminal-upper} \\
$\omega_i,X_i(x)$ & Entrance/exit pair and occupation at $x$ of its killed bridge. & Section~\ref{sec:terminal-upper} \\
$m_x,q_{x,x'}$ & First and second occupation moments under the bridge with prescribed endpoints. & Sections~\ref{sec:terminal-upper}--\ref{sec:terminal-lower} \\
$P_w,\widetilde P_w$ & True complete-word endpoint law and its sequentially normalized comparison law. & Section~\ref{sec:terminal-upper} \\
$\Lambda_M$ & Reference entrance/exit measure obtained from harmonic measure at the center. & Section~\ref{sec:terminal-upper} \\
$\mathcal R_y$ & Intrinsic information exposing exterior paths and bridge endpoints while erasing bridge interiors. & Sections~\ref{sec:continuum-transfer} and \ref{sec:terminal-lower} \\
$Z_L^S$ & Number of lattice centers satisfying the radial lower barrier and terminal endpoint band. & Sections~\ref{sec:continuum-transfer} and \ref{sec:terminal-lower} \\
\bottomrule
\end{longtable}
\normalsize


\end{document}